\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Ernst Lindelöf, Papers on Successive Approximations, the Phragmén–Lindelöf Principle and the Growth of ζ(s), 1894–1908. Original text with an AI translation into English},
pdfsubject={Three papers by Ernst Lindelöf: successive approximations for ordinary differential equations (1894), the extension of the maximum principle, with Edvard Phragmén (1908), and the growth of the Riemann zeta function in the critical strip (1908), where the Lindelöf hypothesis comes from, in French with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Ernst Lindelöf},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Lindelof-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Lindelöf}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Lindelöf}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Approximations successives}
\UnitName{or}{2}{2\enspace Extension d’un principe classique}
\UnitName{or}{3}{3\enspace Croissance de \(\zeta(s)\)}
\UnitName{en}{1}{1\enspace Successive approximations}
\UnitName{en}{2}{2\enspace Extension of a classical principle}
\UnitName{en}{3}{3\enspace Growth of \(\zeta(s)\)}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Ernst Lindel\"of}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1894 and 1908}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Ernst Lindel\"of}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Three Papers on Differential Equations and the Growth of Analytic Functions\par}
\vskip 3.5mm
\noindent{\large\color{Ink}the second with Edvard Phragm\'en\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Under Lipschitz's condition a differential equation has one solution with given initial values and no other: Lindel\"of's short proof of 1894. An analytic function that is bounded on the sides of an angle is bounded inside, or it grows very fast: the principle of Phragm\'en and Lindel\"of, 1908. And how fast does the zeta function grow? The question of the third paper is known as Lindel\"of's hypothesis.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{French}
\ReadingChoice{en-1}{English translation}{AI translation of all three papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{Successive approximations (1894)}\par\smallskip
\Go{en-2}{With Phragm\'en: extension of a classical principle (1908)}\par\smallskip
\Go{en-3}{The growth of the zeta function (1908)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Sur l'application des méthodes d'approximations successives à l'étude des intégrales réelles des équations différentielles ordinaires}{On the Application of the Methods of Successive Approximations to the Study of Real Solutions of Ordinary Differential Equations}{\emph{J.\ Math.\ Pures Appl.} (4) 10 (1894), pp.~117--128}
\URow{2}{2}{Sur une extension d'un principe classique de l'Analyse}{On an Extension of a Classical Principle of Analysis and on Some Properties of Monogenic Functions in the Neighborhood of a Singular Point}{\emph{Acta Math.} 31 (1908), pp.~381--406}
\URow{3}{3}{Quelques remarques sur la croissance de la fonction \(\zeta(s)\)}{Some Remarks on the Growth of the Function \(\zeta(s)\)}{\emph{Bull.\ Sci.\ Math.} (2) 32 (1908), pp.~341--356}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Lindelof-or-1,level=0]{AI-transcribed original text}
% Ernst Lindelöf, three papers, 1894 to 1908 (no. 2 with Edvard Phragmén). Original text in French.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs by Claude Opus 5.6 at effort medium; assembled and checked by Claude Opus 5.6 at effort max, 29 December 2026. CC0 1.0.
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Approximations successives (1894)}
\Source{\emph{J.\ Math.\ Pures Appl.} (4) 10 (1894), pp.~117--128}
\PaperTitle{\NFolio{LI94}{117}Sur l'application des méthodes d'approximations successives à l'étude des intégrales réelles des équations différentielles ordinaires;}
\Center{Par M. Ernest LINDELÖF.}
La présente étude a pour but de donner une exposition succincte de la méthode d'approximations successives de M. Picard en tant qu'elle s'applique aux équations différentielles ordinaires \Fn{E. \Name{Picard}, \emph{Mémoire sur la théorie des équations aux dérivées partielles et la méthode des approximations successives}, Chap. V (\emph{Journal de Mathématiques} et \emph{Journal de l'École Polytechnique}, 1890). \NPar \emph{Sur l'application des méthodes d'approximations successives à l'étude de certaines équations différentielles ordinaires}, Chap. I (\emph{Journal de Mathématiques}, 1893).}. Je commence par démontrer, d'une manière très simple, qu'il ne peut y avoir qu'un seul système d'intégrales de nos équations prenant des valeurs initiales données. Les conditions dans lesquelles je me place sont assez générales; ainsi je ne suppose pas l'existence des dérivées des fonctions qui figurent dans les seconds membres (les équations étant réduites à la forme normale). Puis j'expose la méthode de M. Picard avec la modification que j'y ai apportée dans une Note que j'ai eu l'honneur de présenter à l'Académie des Sciences (séance du 26 février 1894). A la fin j'applique la méthode exposée à la démonstration d'un théorème connu de M. Poincaré concernant les équations différentielles dépendant d'un paramètre arbitraire.

\NFolio{LI94}{118}\textbf{1.} Considérons le système des équations différentielles
\[\EqKey{or-eq-2-1}\left\{\begin{aligned} &\frac{dy_1}{dx}=f_1(x, y_1, y_2, \ldots, y_n),\\ &\frac{dy_2}{dx}=f_2(x, y_1, y_2, \ldots, y_n),\\ &\ldots,\\ &\frac{dy_n}{dx}=f_n(x, y_1, y_2, \ldots, y_n). \end{aligned}\right. \tag{1}\]

Nous supposons que les fonctions \(f_1\), \(f_2\), \(\ldots\), \(f_n\) soient finies et continues pour les valeurs \emph{réelles} de \(x\), \(y_1\), \(y_2\), \(\ldots\), \(y_n\) comprises dans les intervalles
\[\EqKey{or-eq-3-2}x_0\leqq x\leqq x_0+a;\quad |y_i-y_i^0|\leqq b\quad (i=1, 2, \ldots, n), \tag{2}\]
\(a\) et \(b\) étant deux nombres positifs. De plus, on aura, pour
\[|y_i'-y_i^0|<b,\]
\(x\), \(y_1\), \(y_2\), \(\ldots\), \(y_n\) restant dans les mêmes intervalles,
\[\EqKey{or-eq-3-3}\left\{\begin{gathered} |f_i(x, y_1', y_2', \ldots, y_n')-f_i(x, y_1, y_2, \ldots, y_n)|\\ <k_1|y_1'-y_1|+k_2|y_2'-y_2|+\ldots+k_n|y_n'-y_n|\\ (i=1, 2, \ldots, n), \end{gathered}\right. \tag{3}\]
\(k_1\), \(k_2\), \(\ldots\), \(k_n\) étant des nombres positifs.

Nous allons d'abord démontrer qu'il ne peut exister qu'un système d'intégrales des équations \Go{or-eq-2-1}{(1)}, continues dans un intervalle
\[x_0\text{---}x_0+\rho\quad (\rho\leqq a),\]
et prenant les valeurs \(y_1^0\), \(y_2^0\), \(\ldots\), \(y_n^0\) pour \(x=x_0\).

Supposons, en effet, qu'il existe deux tels systèmes d'intégrales
\[Y_1,\quad Y_2,\quad \ldots,\quad Y_n\text{ et }Z_1,\quad Z_2,\quad \ldots,\quad Z_n.\]

\NFolio{LI94}{119}Posons
\[\begin{aligned} \frac{dY_i}{dx}&=f_i(x, Y_1, Y_2, \ldots, Y_n)=\varphi_i(x),\\ \frac{dZ_i}{dx}&=f_i(x, Z_1, Z_2, \ldots, Z_n)=\psi_i(x),\quad (i=1, 2, \ldots, n).\\ &\varphi_i(x)-\psi_i(x)=\Phi_i(x). \end{aligned}\]

Les fonctions \(\Phi_i(x)\) seront continues dans un certain intervalle \(x_0\text{---}x_0+\rho_1(\rho_1\leqq\rho)\), et s'annuleront pour \(x=x_0\). Il en sera de même de la fonction
\[\Psi(x)=|\Phi_1(x)|+|\Phi_2(x)|+\ldots+|\Phi_n(x)|.\]

Or, considérons le quotient
\[Q(x)=\frac{\Sigma_i|f_i(x, Y_1, \ldots, Y_n)-f_i(x, Z_1, \ldots, Z_n)|}{|Y_1-Z_1|+|Y_2-Z_2|+\ldots+|Y_n-Z_n|}.\]

On aura, d'après les inégalités \Go{or-eq-3-3}{(3)},
\[Q(x)<n\frac{k_1|Y_1-Z_1|+k_2|Y_2-Z_2|+\ldots+k_n|Y_n-Z_n|}{|Y_1-Z_1|+|Y_2-Z_2|+\ldots+|Y_n-Z_n|},\]
ou encore, en désignant par \(K\) le produit par \(n\) du plus grand des nombres \(k_i\),
\[Q(x)<K,\]
inégalité qui aura lieu pour \(x_0<x<x_0+\rho_2(\rho_2\leqq\rho_1)\).

D'autre part nous aurons, d'après la notation adoptée,
\[\begin{aligned} Q(x)&=\frac{|\Phi_1(x)|+\ldots+|\Phi_n(x)|}{\left|\int_{x_0}^{x}\Phi_1(x)dx\right|+\ldots+\left|\int_{x_0}^{x}\Phi_n(x)dx\right|}\\ &\geqq\frac{|\Phi_1(x)|+\ldots+|\Phi_n(x)|}{\int_{x_0}^{x}[|\Phi_1(x)|+\ldots+|\Phi_n(x)|]dx}, \end{aligned}\]
ou bien
\[Q(x)\geqq\frac{\Psi(x)}{\int_{x_0}^{x}\Psi(x)dx}.\]

\NFolio{LI94}{120}Soit \(\Delta\) une quantité positive plus petite que \(\frac{1}{K}\) et \(\rho_2\), \(\varepsilon\) la plus grande valeur de la fonction \(\Psi(x)\) dans l'intervalle \((x_0, x_0+\Delta)\) et \(x_0+\Delta_1(\Delta_1\leqq\Delta)\) la valeur de \(x\) correspondant à ce maximum. On aura
\[Q(x_0+\Delta_1)\geqq\frac{\varepsilon}{\int_{x_0}^{x_0+\Delta_1}\Psi(x)dx}>\frac{\varepsilon}{\varepsilon\Delta_1}\geqq\frac{1}{\Delta},\]
ou encore
\[Q(x_0+\Delta_1)>K,\]
\emph{ce qui est en contradiction avec le résultat obtenu plus haut.} Donc il ne peut exister qu'un seul système d'intégrales de \Go{or-eq-2-1}{(1)} satisfaisant aux conditions posées. \Name{c. q. f. d.}

\textbf{2.} Considérons toujours le système \Go{or-eq-2-1}{(1)}, en faisant sur les fonctions \(f_1\), \(f_2\), \(\ldots\), \(f_n\) les mêmes hypothèses qu'au début du numéro précédent. Pour former effectivement les intégrales de ce système qui se réduisent à \(y_1^0\), \(y_2^0\), \(\ldots\), \(y_n^0\) pour \(x=x_0\), on aura, d'après la méthode de M. Picard, à former \(n\) suites de fonctions
\[y_i^1,\quad y_i^2,\quad \ldots,\quad y_i^k,\quad \ldots\quad (i=1, 2, \ldots, n),\]
définies par les formules
\[\begin{aligned} &\frac{dy_i^1}{dx}=f_i(x, y_1^0, y_2^0, \ldots, y_n^0),\\ &\frac{dy_i^2}{dx}=f_i(x, y_1^1, y_2^1, \ldots, y_n^1),\\ &\ldots,\\ &\frac{dy_i^k}{dx}=f_i(x, y_1^{k-1}, y_2^{k-1}, \ldots, y_n^{k-1}),\\ &\ldots, \end{aligned}\]
les constantes d'intégration étant déterminées en sorte qu'on ait, \NFolio{LI94}{121}pour \(x=x_0\),
\[y_i^k=y_i^0\quad (i=1, 2, \ldots n; k=1, 2, \ldots, \infty).\]

Posons, d'une manière générale,
\[u_i^k=y_i^k-y_i^{k-1}=\int_{x_0}^{x}[f\Sic{1}(x, y_1^{k-1}, \ldots, y_n^{k-1})-f\Sic{2}(x, y_1^{k-2}, \ldots, y_n^{k-2})]dx,\]
et considérons les séries
\[\EqKey{or-eq-13-4}Y_i=y_i^0+u_i^1+u_i^2+\ldots+u_i^k+\ldots\quad (i=1, 2, \ldots, n). \tag{4}\]

On aura successivement, en désignant par \(M_0\) la plus grande valeur absolue des fonctions \(f_i(x,\penalty300  y_1^0,\penalty300  y_2^0,\penalty300  \ldots,\penalty300  y_n^0)\) pour \(x_0\leqq x\leqq x_0+a\),
\[\EqKey{or-eq-14-5}\left\{\begin{aligned} |u_i^1|&=\left|\int_{x_0}^{x}f_i(x, y_1^0, y_2^0, \ldots, y_n^0)dx\right|\\ &<M_0(x-x_0),\\ |u_i^2|&<\int_{x_0}^{x}[k_1|u_1^1|+k_2|u_2^1|+\ldots+k_n|u_n^1|]dx\\ &<M_0(k_1+k_2+\ldots+k_n)\frac{(x-x_0)^2}{2!},\\ &\ldots,\\ |u_i^k|&<\int_{x_0}^{x}[k_1|u_1^{k-1}|+k_2|u_2^{k-1}|+\ldots+k_n|u_n^{k-1}|]dx\\ &<M_0(k_1+k_2+\ldots+k_n)^{k-1}\frac{(x-x_0)^k}{k!},\\ &\ldots, \end{aligned}\right. \tag{5}\]

Ces inégalités subsisteront tant que les courbes \(y_i^k\) resteront comprises dans les intervalles \Go{or-eq-3-2}{(2)}, soit pour \(x_0\leqq x\leqq x_0+\rho(\rho\leqq a)\). Pour ces valeurs de \(x\) les séries \Go{or-eq-13-4}{(4)} seront uniformément convergentes, leurs termes successifs étant plus petits que ceux de la série exponentielle
\[\frac{M_0}{k_1+k_2+\ldots+k_n}\sum\frac{[(k_1+k_2+\ldots+k_n)(x-x_0)]^i}{1.2\ldots i}.\]

Il s'ensuit que, dans ledit intervalle de \(x\), ces séries représentent \NFolio{LI94}{122}les intégrales cherchées du système \Go{or-eq-2-1}{(1)}. On aura, en effet, à partir d'une certaine valeur \(K\) de \(k\),
\[|Y_i-y_i^k|<\varepsilon\quad (i=1, 2, \ldots, n),\]
d'où
\[\begin{gathered} \left|\int_{x_0}^{x}\{f_i(x, Y_1, \ldots, Y_n)-f_i(x, y_1^k, \ldots, y_n^k)\}dx\right|\\ <\varepsilon(k_1+k_2+\ldots+k_n)(x-x_0), \end{gathered}\]
\(\varepsilon\) étant une quantité positive si petite qu'on voudra. De l'identité
\[y_i^{k+1}-y_i^0=\int_{x_0}^{x}f_i(x, y_1^k, \ldots, y_n^k)dx\]
on pourra donc tirer l'inégalité suivante
\[\left|Y_i-y_i^0-\int_{x_0}^{x}f_i(x, Y_1, \ldots, Y_n)dx\right|<\varepsilon[1+(k_1+k_2+\ldots+k_n)\rho],\]
qui aura lieu dans l'intervalle \((x_0, x_0+\rho)\) de \(x\) et pour \(k>K\). Le premier membre étant indépendant de \(K\) et pouvant d'autre part, pour des valeurs assez grandes de \(K\), être rendu plus petit qu'une quantité positive quelconque, quelque petite qu'elle soit, il s'ensuit qu'on aura identiquement
\[Y_i=y_i^0+\int_{x_0}^{x}f_i(x, Y_1, Y_2, \ldots, Y_n)dx,\]
d'où
\[\frac{dY_i}{dx}=f_i(x, Y_1, Y_2, \ldots, Y_n)\quad (i=1, 2, \ldots, n).\]

Les fonctions \(Y_1\), \(Y_2\), \(\ldots\), \(Y_n\) représentent donc bien les intégrales cherchées du système \Go{or-eq-2-1}{(1)} lorsque \(x\) reste dans l'intervalle \((x_0, x_0+\rho)\).

\Right{(\Name{c. q. f. d.}).}
\textbf{3.} Occupons-nous maintenant du domaine de convergence des séries que nous venons de former. Il s'agit de trouver une expression pour la quantité désignée plus haut par \(\rho\).

\NFolio{LI94}{123}On voit d'abord immédiatement qu'on pourra mettre \(\rho=\rho_1\), \(\rho_1\) étant la plus petite des deux quantités
\[a\text{ et }\frac{b}{M},\]
où \(M\) désigne la valeur absolue maxima des fonctions \(f_1\), \(f_2\), \(\ldots\), \(f_n\) dans les intervalles \Go{or-eq-3-2}{(2)}. On aura en effet, pour \(x_0\leqq x\leqq x_0+\rho_1\),
\[|y_i^k-y_i^0|\leqq M\rho_1\leqq b\quad (i=1, 2, \ldots, n; k=1, 2, \ldots, \infty).\]

On peut encore choisir \(\rho=\rho_2\), en désignant par \(\rho_2\) la plus petite des deux quantités
\[a\text{ et }\frac{1}{k_1+k_2+\ldots+k_n}\log\left[1+\frac{(k_1+k_2+\ldots+k_n)b}{M_0}\right].\]

Il suit, en effet, des inégalités \Go{or-eq-14-5}{(5)} qu'on aura
\[|y_i^k-y_i^0|<b\quad (i=1, 2, \ldots, n),\]
tant que la quantité
\[\begin{aligned} &M_0(x-x_0)+M_0K\frac{(x-x_0)^2}{2!}+M_0K^2\frac{(x-x_0)^3}{3!}+\ldots\\ &\quad =\frac{M_0}{K}[e^{K(x-x_0)}-1]\quad (K=k_1+k_2+\ldots+k_n) \end{aligned}\]
restera inférieure ou égale à \(b\), ce qui a certainement lieu pour
\[x_0\leqq x\leqq x_0+\rho_2.\]

Il est bien évident que \(\rho_2\) est, dans certains cas, plus grand que \(\rho_1\).

\emph{Remarque.} --- Au lieu de choisir, comme première approximation, les valeurs initiales \(y_1^0\), \(y_2^0\), \(\ldots\), \(y_n^0\), on pourra partir de \(n\) courbes continues quelconques
\[\overline{y}_1^0,\quad \overline{y}_2^0,\quad \ldots,\quad \overline{y}_n^0,\]
pourvu que, pour \(x_0\leqq x\leqq x_0+a\), elles soient comprises tout entières dans le domaine \Go{or-eq-3-2}{(2)}, et que les fonctions
\[f_i(x, \overline{y}_1^0, \overline{y}_2^0, \ldots, \overline{y}_n^0)\quad (i=1, 2, \ldots, n),\] \NFolio{LI94}{124}soient intégrables dans le même intervalle de \(x\). Les deux expressions que nous venons de trouver pour le domaine de convergence des séries \Go{or-eq-13-4}{(4)} seront encore valables pour les nouvelles séries, à cette différence près qu'on aura à remplacer \(M_0\) par la valeur absolue maxima des fonctions
\[f_i(x, \overline{y}_1^0, \overline{y}_2^0, \ldots, \overline{y}_n^0)\]
pour les valeurs de \(x\) comprises dans l'intervalle \((x_0, x_0+a)\).

\textbf{4.} On peut indiquer des cas étendus où le domaine de convergence des séries \Go{or-eq-13-4}{(4)} est encore plus large. Ainsi, considérons l'équation
\[\frac{dy}{dx}=f(x, y),\]
la fonction \(f(x, y)\) étant finie, continue et positive pour \(x_0\leqq x<x_1\), \(y\) ayant une valeur finie quelconque; de plus, dans les mêmes intervalles, \(f(x, y)\) va toujours en décroissant lorsque \(y\) croît; enfin, à tout domaine fini compris entre les droites \(x=x_0\) et \(x=x_1-\varepsilon\), \(\varepsilon\) étant une quantité positive si petite qu'on voudra, il correspond un nombre positif \(k\) tel qu'on ait
\[|f(x, y')-f(x, y)|<k|y'-y|,\]
les points \((x, y')\) et \((x, y)\) restant intérieurs à ce domaine.

Ces conditions supposées remplies, \emph{la série}
\[y_0+(y_1-y_0)+\ldots+(y_k-y_{k-1})+\ldots,\]
\emph{fournie par la méthode des approximations successives, sera uniformément convergente dans l'intervalle \((x_0\text{---}x_1-\varepsilon)\), quelque petite que soit la quantité positive \(\varepsilon\).}

En effet, on aperçoit facilement que, dans l'intervalle \((x_0\text{---}x_1-\varepsilon)\), les courbes \(y_2\), \(y_3\), \(\ldots\) seront tout entières comprises entre les deux courbes \(y_0\) et \(y_1\), finies et continues elles-mêmes dans ledit intervalle. Il existe donc un nombre \(k\) valable pour toutes ces valeurs de \(x\); c'est le nombre \(k\) relatif à l'aire comprise entre \(y_0\), \(y_1\) et la droite \(x=x_1-\varepsilon\). La démonstration s'achève comme dans le n\(^{\text{o}}\) \textbf{2}.

\NFolio{LI94}{125}Il en est de même si la fonction \(f(x, y)\), au lieu de décroître, va toujours en croissant lorsque \(y\) croît, pourvu que l'intégrale dont il s'agit soit finie et continue dans l'intervalle \((x_0\text{---}x_1-\varepsilon)\), \(\varepsilon\) étant une quantité positive si petite qu'on voudra.

\textbf{5.} Pour terminer, je vais appliquer la méthode des approximations successives à la démonstration d'un théorème de M. Poincaré \Fn{\emph{Les Méthodes nouvelles de la Mécanique céleste}, t. I, p. 58-61.}. Cette application a déjà été faite par M. Picard \Fn{\emph{Comptes rendus de l'Académie des Sciences}, séance du 9 avril 1894.}. Seulement, en faisant usage de la seconde limite de convergence que j'ai introduite dans le n\(^{\text{o}}\) \textbf{3}, je pourrai éviter une transformation dont se sert M. Picard pour se débarrasser des termes du premier ordre.

\Name{Théorème.} --- \emph{Considérons le système des équations différentielles}
\[\EqKey{or-eq-30-6}\frac{dx_i}{dt}=f_i(x_1, x_2, \ldots, x_n, \mu, t)\quad (i=1, 2, \ldots, n), \tag{6}\]
\emph{où \(\mu\) désigne un paramètre arbitraire, et soient}
\[x_1=\theta_1(t),\quad x_2=\theta_2(t),\quad \ldots,\quad x_n=\theta_n(t)\]
\emph{les intégrales s'annulant avec \(t\) de ce système, lorsqu'on y fait \(\mu=0\). Nous supposons que les fonctions \(\theta_i(t)\) soient finies et continues lorsque \(t\) reste dans l'intervalle}
\[\EqKey{or-eq-30-7}0\leqq t\leqq t_0, \tag{7}\]
\emph{et que, pour les mêmes valeurs de \(t\), les \(f_i\) soient développables en séries suivant les puissances entières et positives de}
\[\mu,\quad x_1-\theta_1(t),\quad x_2-\theta_2(t),\quad \ldots,\quad x_n-\theta_n(t).\]

Admettons que, pour \(t=t_1\), ces séries sont convergentes lorsque
\[|\mu|<P(t_1),\quad |x_i-\theta_i(t)|<Q(t_1)\quad (i=1, 2, \ldots, n).\]

\NFolio{LI94}{126}Il nous faut supposer encore que, lorsque \(t_1\) varie depuis zéro jusqu'à \(t_0\), \(P(t_1)\) et \(Q(t_1)\) aient des limites inférieures, \(\rho\) et \(r\), différentes de zéro \Fn{Il est facile de former des fonctions \(f_i\) pour lesquelles cette dernière condition n'est pas remplie. Ainsi, par exemple, la fonction \[(t_0-2t)\left(1-\frac{\mu+x_1+x_2+\ldots+x_n}{t_0-2t}\right)^{\frac{1}{2}}\] est bien développable suivant les puissances de \(\mu\), \(x_1\), \(x_2\), \(\ldots\), \(x_n\), \(t\) ayant une valeur quelconque dans l'intervalle \Go{or-eq-30-7}{(7)}, mais le domaine où converge cette série tend vers zéro lorsque \(t\) tend vers \(\frac{t_0}{2}\).}.

Ces conditions supposées remplies, \emph{les intégrales de} \Go{or-eq-30-6}{(6)} \emph{s'annulant pour \(t=0\) seront développables en séries suivant les puissances entières et positives de \(\mu\), ces séries étant convergentes lorsque \(|\mu|\) reste au-dessous d'une certaine limite, \(t\) ayant une valeur quelconque dans l'intervalle} \Go{or-eq-30-7}{(7)}.

Effectuons un changement de fonctions, en posant
\[x_i'=x_i-\theta_i(t)\quad (i=1, 2, \ldots, n).\]

Les \(x_i'\) satisferont aux équations différentielles
\[\begin{aligned} \frac{dx_i'}{dt}&=f_i[x_1'+\theta_1(t), \ldots, x_n'+\theta_n(t), \mu, t]-f_i[\theta_1(t), \ldots, \theta_n(t), 0, t]\\ &=\overline{f}_i(x_1', x_2', \ldots, x_n', \mu, t)\quad (i=1, 2, \ldots, n); \end{aligned}\]
les \(\overline{f}_i\) seront développables en séries suivant les puissances entières et positives de \(\mu\), \(x_1'\), \(x_2'\), \(\ldots\), \(x_n'\), ces séries étant convergentes pour
\[|\mu|<\rho,\quad |x_i'|<r\quad (i=1, 2, \ldots, n),\]
\(t\) ayant une valeur quelconque dans l'intervalle \Go{or-eq-30-7}{(7)}; d'ailleurs les fonctions \(\overline{f}_i\) s'annuleront identiquement lorsqu'on y fait
\[\mu=x_1'=x_2'=\ldots=x_n'=0.\]

Soient \(\rho_1\) et \(r_1\) deux nombres positifs plus petits respectivement \NFolio{LI94}{127}que \(\rho\) et \(r\), et désignons par \(M(\rho')\) la valeur absolue maxima des fonctions
\[\overline{f}_i(0, 0, \ldots, 0, \mu, t)\quad (i=1, 2, \ldots, n)\]
pour
\[|\mu|\leqq\rho'(\leqq\rho_1),\quad 0\leqq t\leqq t_0,\]
et par \(k_i\) la valeur absolue maxima des dérivées
\[\frac{\partial}{\partial x_i'}\overline{f}_j(x_1', x_2', \ldots, x_n', \mu, t)\quad (j=1, 2, \ldots, n),\]
pour les valeurs des variables comprises dans les intervalles
\[|x_i'|\leqq r_1,\quad |\mu|\leqq\rho_1,\quad 0\leqq t\leqq t_0.\]

On aura alors les inégalités
\[\begin{aligned} &|\overline{f}_i(\overline{x}_1', \ldots, \overline{x}_n', \mu, t)-\overline{f}_i(x_1', \ldots, x_n', \mu, t)|\\ &\quad \leqq k_1|\overline{x}_1'-x_1'|+\ldots+k_n|\overline{x}_n'-x_n'|\quad (i=1, 2, \ldots, n), \end{aligned}\]
les variables restant dans les intervalles considérés.

Cela posé, appliquons la méthode des approximations successives à la recherche des intégrales du système
\[\frac{dx_i'}{dt}=\overline{f}_i(x_1', x_2', \ldots, x_n', \mu, t)\quad (i=1, 2, \ldots, n),\]
qui s'annulent avec \(t\). On aura à poser
\[\begin{gathered} x_i^k=\int_{0}^{t}\overline{f}_i(x_1^{k-1}, x_2^{k-1}, \ldots, x_n^{k-1}, \mu, t)\Sic{3}\\ (i=1, 2, \ldots, n; k=1, 2, \ldots, \infty), \end{gathered}\]
en observant que \(x_1^0=x_2^0=\ldots=x_n^0=0\).

Alors, d'après le n\(^{\text{o}}\) \textbf{3}, les séries
\[\begin{gathered} \varphi_i(\mu, t)=x_i^1+(x_i^2-x_i^1)+\ldots+(x_i^k-x_i^{k-1})+\ldots\\ (i=1, 2, \ldots, n) \end{gathered}\] \NFolio{LI94}{128}seront uniformément convergentes et représenteront les intégrales cherchées pour les valeurs de \(\mu\) et de \(t\) comprises dans les intervalles
\[|\mu|<\rho'(\leqq\rho_1),\quad 0\leqq t\leqq t',\]
\(t'\) désignant la plus petite des deux quantités
\[\EqKey{or-eq-39-8}t_0\text{ et }\frac{1}{k_1+k_2+\ldots+k_n}\log\left[1+\frac{(k_1+k_2+\ldots+k_n)r_1}{M(\rho')}\right]. \tag{8}\]

Or, \(M(\rho')\) tendra évidemment vers zéro en même temps que \(\rho'\). Dès lors, il existe un nombre \(\rho_2\) tel que, pour \(\rho'<\rho_2\), la seconde des limites \Go{or-eq-39-8}{(8)} sera plus grande que la première et, par suite, on pourra affirmer que les séries \(\varphi_i(\mu, t)\) convergent uniformément dans tout l'intervalle \(0\text{---}t_0\), pourvu qu'on ait \(|\mu|<\rho_2\). Les termes de ces séries étant d'ailleurs des fonctions holomorphes de \(\mu\) pour \(|\mu|<\rho\Sic{4}\), on en conclut, en se reportant à un théorème bien connu de M. Weierstrass \Fn{\emph{Abhandlungen aus der Funktionenlehre} (Berlin, 1886), p. 73.}, que les fonctions \(\varphi_i(\mu, t)\) et, par suite, les intégrales cherchées du système \Go{or-eq-30-6}{(6)}, sont développables en séries suivant les puissances entières et positives de \(\mu\), ces séries étant convergentes pour \(|\mu|<\rho_2\), la variable \(t\) ayant une valeur quelconque dans l'intervalle \((0\text{---}t_0)\). \Name{c. q. f. d.}

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{2}{No. 2}{2. Extension d’un principe classique (1908)}
\Source{\emph{Acta Math.} 31 (1908), pp.~381--406}
\PaperTitle{\NFolio{LI08a}{381}SUR UNE EXTENSION D'UN PRINCIPE CLASSIQUE DE L'ANALYSE ET SUR QUELQUES PROPRIÉTÉS DES FONCTIONS MONOGÈNES DANS LE VOISINAGE D'UN POINT SINGULIER.}
\Center{PAR}
\Center{E. PHRAGMÉN ET ERNST LINDELÖF}
\Center{à STOCKHOLM \quad à HELSINGFORS.}
Les résultats que l'un de nous a fait connaître dans ce journal\Fn{E. \Name{Phragmén}, \emph{Sur une extension d'un théorème classique de la théorie des fonctions}, Acta mathematica t. 28, p. 351--368.} sont susceptibles d'être notablement étendus et précisés, en même temps qu'on peut les rattacher aux principes élémentaires de l'Analyse. On arrive ainsi à certains théorèmes nouveaux d'un caractère assez général, qui semblent appelés à jouer un rôle dans l'étude des fonctions monogènes dans le voisinage de leurs points singuliers.

\Head{\HeadMark{2-h45}{I. Principe général}I. Principe général.}
\textbf{1.} On connaît le rôle que joue dans l'Analyse le principe suivant:

\emph{Soient dans le plan de la variable complexe \(x\) un domaine connexe, \(T\), et une fonction monogène, \(f(x)\), régulière à l'intérieur de ce domaine. Supposons que le module \(|f(x)|\) est uniforme dans le domaine \(T\) et vérifie pour tout point \(\xi\) de son contour cette condition:}

(A) \emph{Quelque petit qu'on se donne le nombre positif \(\varepsilon\), l'inégalité}
\[|f(x)|<C+\varepsilon,\]
\emph{où \(C\) désigne une constante, est vérifiée dès que \(x\), restant à l'intérieur de \(T\), est suffisamment rapproché du point \(\xi\).}

\emph{Dans ces conditions on aura, pour tout point pris dans l'intérieur de \(T\),}
\[\EqKey{or-eq-49-1}|f(x)|\leqq C, \tag{1}\]
\emph{l'égalité étant d'ailleurs exclue si la fonction ne se réduit pas à une constante.}

\NFolio{LI08a}{382}Voici maintenant la généralisation de ce principe que nous avons annoncée, et dont nous développerons quelques conséquences dans la suite de ce travail:

\textbf{Principe général.} \emph{Admettons que le module de la fonction monogène \(f(x)\), qui est supposée régulière à l'intérieur du domaine \(T\), soit uniforme dans ce domaine et vérifie la condition} (A) \emph{sur son contour, en exceptant les points d'un certain ensemble \(E\).}

\emph{Admettons d'autre part qu'il existe une fonction monogène.\Sic{5} \(\omega(x)\), régulière et différente de zéro dans \(T\) et jouissant en outre des propriétés suivantes:}

(a) \emph{A l'intérieur de \(T\) le module \(|\omega(x)|\) est uniforme et vérifie la condition}
\[|\omega(x)|\leqq 1.\]

(b) \emph{En désignant par \(\sigma\), \(\varepsilon\) des nombres positifs aussi petits qu'on voudra et par \(\xi\) un point quelconque de l'ensemble \(E\), on aura}
\[|\omega^{\sigma}(x)f(x)|<C+\varepsilon,\]
\emph{dès que \(x\), restant à l'intérieur de \(T\), sera suffisamment rapproché du point \(\xi\).}

\emph{Dans ces conditions, la conclusion} \Go{or-eq-49-1}{(1)} \emph{reste valable pour tout point \(x\) intérieur au domaine \(T\).}

Considérons en effet la fonction
\[F(x)=\omega^{\sigma}(x)f(x).\]
Elle est d'abord régulière et son module uniforme dans le domaine \(T\). En vertu de l'hypothèse (a) on a, d'autre part, \(|F(x)|\leqq|f(x)|\) dans le même domaine, d'où il résulte que \(F(x)\) vérifie la condition (A) pour les points de son contour qui ne figurent pas dans l'ensemble \(\mathrm{E}\Sic{6}\). Mais, en vertu de l'hypothèse (b), la condition (A) a lieu aussi pour les points de cet ensemble, et le principe rappelé ci-dessus nous apprend donc que \(|F(x)|\leqq C\), ou bien
\[|f(x)|\leqq C|\omega(x)|^{-\sigma},\]
pour tout point à l'intérieur de \(T\). Comme cette conclusion subsiste quelque petit qu'on ait choisi le nombre \(\sigma\), nous arrivons bien au résultat voulu.

\textbf{2.} Il est possible de présenter les hypothèses admises ci-dessus sous une forme plus générale, qui nous sera utile dans la suite. Nous allons en effet démontrer cette proposition:

\emph{Les autres conditions restant les mêmes qu'au n\(^{\text{o}}\) 1, admettons qu'on puisse diviser l'ensemble \(E\) en un nombre dénombrable d'ensembles partiels}
\[E_1, E_2, \ldots, E_{\nu}, \ldots\]
\emph{de telle manière que, à chaque ensemble \(E_{\nu}\), corresponde une fonction monogène \(\omega_{\nu}(x)\), régulière et différente de zéro dans \(T\) et jouissant en outre des propriétés suivantes:}

\NFolio{LI08a}{383}(a)\('\) \emph{A l'intériur\Sic{7} de \(T\) le module \(|\omega_{\nu}(x)|\) est uniforme et vérifie la condition}
\[|\omega_{\nu}(x)|\leqq 1.\]

(b)\('\) \emph{\(\sigma\), \(\varepsilon\) désignant des nombres positifs aussi petits qu'on voudra et \(\xi_{\nu}\) un point quelconque de l'ensemble \(E_{\nu}\), l'inégalité}
\[|\omega_{\nu}^{\sigma}(x)f(x)|<C+\varepsilon\]
\emph{est vérifiée dès que \(x\), restant à l'intérieur de \(T\), est suffisamment rapproché de \(\xi_{\nu}\).}

\emph{Si ces conditions sont remplies, il existe une fonction \(\omega(x)\) jouissant des propriétés énoncées au n\(^{\text{o}}\) 1, en sorte que l'inégalité} \Go{or-eq-49-1}{(1)} \emph{aura lieu à l'intérieur du domaine \(T\).}

Pour la démonstration, prenons d'abord une suite de nombres positifs décroissants \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_{\nu}\), \(\ldots\) dont la somme est finie, puis une suite de domaines \(T_1\), \(T_2\), \(\ldots\), \(T_{\nu}\), \(\ldots\), tous compris dans \(T\) et tels que tout point donné à l'intérieur de \(T\) appartienne à \(T_{\nu}\) dès que \(\nu\) est suffisamment grand.

Comme \(\omega_{\nu}(x)\) ne s'annule pas dans \(T\), on pourra choisir le nombre positif \(\sigma_{\nu}\) de telle sorte qu'on ait
\[1\leqq|\omega_{\nu}^{\sigma_{\nu}}\Sic{8}(x)|\leqq 1+\varepsilon_{\nu}\]
tant que \(x\) reste dans le domaine \(T_{\nu}\). Les exposants \(\sigma_{\nu}\) étant ainsi fixés, formons le produit
\[|\omega(x)|=|\omega_1^{\sigma_1}(x)|.|\omega_2^{\sigma_2}(x)|\ldots|\omega_{\nu}^{\sigma_{\nu}}(x)|\ldots\]

En vertu de l'inégalité ci-dessus, ce produit converge uniformément dans toute aire comprise dans le domaine \(T\) et n'ayant aucun point commun avec son contour, et représente par conséquent dans ce domaine le module d'une fonction monogène, régulière et différente de zéro.

On voit de suite que cette fonction \(\omega(x)\) vérifie la condition (a) du n\(^{\text{o}}\) 1. D'autre part on a, pour chaque indice \(\nu\),
\[|\omega(x)|\leqq|\omega_{\nu}^{\sigma_{\nu}}(x)|,\]
d'où
\[|\omega^{\sigma}(x)f(x)|\leqq|\omega_{\nu}^{\sigma\sigma_{\nu}}(x).f(x)|,\]
et, en tenant compte de l'hypothèse (b)\('\) ci-dessus, on en conclut que la fonction \(\omega(x)\) vérifie aussi la condition (b) pour les points faisant partie de l'un quelconque des ensembles \(E_{\nu}\), c'est à dire pour tout point de l'ensemble \(E\).

Donc la fonction \(\omega(x)\) jouit de toutes les propriétés énoncées au n\(^{\text{o}}\) 1, ce que nous voulions établir.

\NFolio{LI08a}{384}\Head{\HeadMark{2-h67}{II. Quelques applications du principe général}II. Quelques applications du principe général.}
\textbf{3.} Comme première application du principe établi ci-dessus nous démontrerons la proposition suivante:

\emph{Soient un domaine connexe \(T\) et une fonction monogène \(f(x)\) régulière à l'intérieur de ce domaine. On suppose}

1° \emph{que la condition} (A) \emph{du n\(^{\text{o}}\) 1 est vérifiée pour les points situés sur le contour de \(T\), en exceptant les points faisant partie d'un certain ensemble dénombrable \(E\);}

2° \emph{que, \(x_{\nu}\) étant un point quelconque de \(E\) et \(\varepsilon\) un nombre positif aussi petit qu'on voudra, le produit}
\[(x-x_{\nu})^{\varepsilon}f(x)\]
\emph{tend uniformément vers zéro lorsque \(x\) tend vers \(x_{\nu}\) en restant à l'intérieur de \(T\).}

\emph{Cela étant, on aura}
\[\EqKey{or-eq-72-1}|f(x)|\leqq C \tag{1}\]
\emph{dans tout le domaine \(T\).}

Posons en effet
\[\overline{\omega}_{\nu}(x)=\frac{x-x_{\nu}}{x-a},\]
\(a\) étant un point quelconque situé en dehors du domaine \(T\)\Fn{Si le point \(x_{\nu}\) est à l'infini, on posera \(\overline{\omega}_{\nu}(x)=\frac{1}{x-a}\). Si le domaine \(T\) avec ces\Sic{9} points limites embrasse tout le plan, on choisira pour \(a\) un point régulier de \(f(x)\) situé à l'intérieur de \(T\), et on exclura provisoirement du domaine \(T\) un petit voisinage du point \(a\). Notre démonstration sera alors applicable au domaine ainsi formé et, en désignant par \(C'\) la plus grande valeur de \(|f(x)|\) dans le dit voisinage de \(a\) et par \(C''\) la plus grande des deux constantes \(C\) et \(C'\), on pourra en conclure que \(|f(x)|\leqq C''\) dans tout le domaine \(T\). Or on a nécessairement \(C''=C\), car si on avait \(C''>C\), c'est qu'on aurait \(C'>C\), \(C''=C'\). Dans ce cas \(|f(x)|\) prendrait sa valeur maxima \(C'\) en un point situé à l'intérieur de \(T\) et on devrait avoir \(|f(x)|=C'\) dans tout ce domaine, ce qui est en contradiction avec la condition 1°.}. Cette expression représente une fonction monogène, régulière et différente de zéro à l'intérieur du domaine \(T\), et, comme elle prend une valeur finie pour \(x=\infty\), son module reste dans tout ce domaine inférieur à une certaine quantité positive \(M_{\nu}\). En ayant égard à la condition 2° ci-dessus, on voit donc que la fonction
\[\omega_{\nu}(x)=\frac{\overline{\omega}(x)}{M_{\nu}}\Sic{10}\]
jouit bien des propriétés (a)\('\) et (b)\('\) du n\(^{\text{o}}\) 2, d'où résulte notre proposition.

\textbf{4.} Voici une autre conséquence de notre principe, dont nous indiquerons dans la suite différentes généralisations:

\NFolio{LI08a}{385}\emph{Soit une fonction monogène \(f(x)\) de la variable complexe \(x\equiv re^{i\varphi}\) qui, dans l'angle \(T\) défini par les inégalités}
\[\EqKey{or-eq-75-2}-\frac{\pi}{2\alpha}<\varphi<\frac{\pi}{2\alpha}, \tag{2}\]
\emph{est régulière et jouit des propriétés suivantes:}

1° \emph{la condition} (A) \emph{du n\(^{\text{o}}\) 1 est remplie pour tout point du contour de \(T\) situé à une distance finie de l'origine;}

2° \emph{il existe un nombre positif \(k<\alpha\) tel que le produit}
\[e^{-r^{k}}f(x)\]
\emph{tende uniformément vers zéro à l'intérieur de \(T\) lorsque \(r\) croît indéfiniment.}

\emph{Dans ces conditions, l'inégalité} \Go{or-eq-72-1}{(1)} \emph{est verifiée\Sic{11} à l'intérieur du domaine \(T\).}

La démonstration est immédiate. Posons en effet
\[\omega(x)=e^{-x^{k'}}\quad (k<k'<\alpha),\]
fonction qui est évidemment régulière et différente de zéro dans \(T\). Son module s'écrit
\[|\omega(x)|=e^{-r^{k'}\cos k'\varphi},\]
et l'on aura donc à l'intérieur de \(T\)
\[|\omega(x)|<e^{-\beta r^{k'}},\]
en désignant par \(\beta\) la quantité positive \(\cos\left(\frac{k'}{\alpha}\frac{\pi}{2}\right)\). Il en résulte que \(|\omega(x)|<1\) dans le domaine en question et, d'autre part, que le produit
\[\omega^{\sigma}(x)f(x),\]
quelque petit qu'on se donne le nombre positif \(\sigma\), tend uniformément vers zéro lorsque \(x\), restant à l'intérieur de \(T\), tend vers le point à l'infini (qui est dans ce cas l'unique point de l'ensemble \(E\)). La fonction \(\omega(x)\) vérifie donc les conditions énoncées au n\(^{\text{o}}\) 1 et, par suite, notre proposition est démontrée.

Signalons, en passant, la conclusion suivante, qu'on déduit immédiatement de cette proposition en tenant compte de la remarque faite au début du n\(^{\text{o}}\) 5.

\emph{Si l'on sait que l'ordre d'une fonction entière donnée n'est pas supérieur à un nombre fini \(\varrho\) et que son module reste au-dessous d'une limite finie sur certains rayons, disposés de telle manière que l'angle compris entre deux rayons consécutifs quelconques soit inférieur à \(\frac{\pi}{\varrho}\), on peut affirmer que la fonction se réduit à une constante.}

\textbf{5.} La démonstration donnée au n\(^{\text{o}}\) 4 reste valable dans le cas où \(T\) est un domaine connexe quelconque faisant partie de l'angle \Go{or-eq-75-2}{(2)}. D'une manière générale, il est permis de choisir pour \(T\) tout domaine qui pourra être enfermé \NFolio{LI08a}{386}dans un angle d'ouverture \(\frac{\pi}{\alpha}\), quelle que soit son orientation. En effet, en effectuant un déplacement convenable, représenté analytiquement par une certaine transformation linéaire \(x'=ax+b\), on pourra toujours ramener cet angle dans la position \Go{or-eq-75-2}{(2)}, et la fonction donnée se trouve alors transformée en une fonction de \(x'\) à laquelle s'applique notre raisonnement.\Fn{Le rapport \(\left|\frac{x'}{x}\right|\) tendant vers l'unité lorsque le point \(x\) s'éloigne indéfiniment, on constate immédiatement que la fonction transformée vérifie une condition de même forme que la condition 2° du n\(^{\text{o}}\) 4.}

Mais voici une remarque plus intéressante. Nous montrerons en effet que, dans la proposition du n\(^{\text{o}}\) 4, il est permis de substituer à la condition 2° la suivante qui est plus générale:

\emph{Quelque petit qu'on se donne le nombre positif \(\varepsilon\), le produit}
\[e^{-\varepsilon r^{\alpha}}f(x)\]
\emph{tend uniformément vers zéro dans le domaine} \Go{or-eq-75-2}{(2)} \emph{lorsque \(r\) croît indéfiniment.}

A cet effet, considérons l'expression
\[F(x)=e^{-\eta x^{\alpha}}f(x),\]
\(\eta\) étant un nombre positif arbitrairement petit mais fixe.

Comme \(|e^{-\eta x^{\alpha}}|<1\) dans l'angle \Go{or-eq-75-2}{(2)}, on voit d'abord que \(F(x)\) vérifie la condition (A) aux points \(x\) faisant partie du contour de cet angle et situés à une distance finie de l'origine.

D'après la condition admise ci-dessus nous savons, d'autre part, que \(F(x)\) tend vers zéro lorsque le point \(x\) s'éloigne indéfiniment suivant un rayon quelconque compris dans l'angle \Go{or-eq-75-2}{(2)} et, en particulier, suivant l'axe réel positif. Le module \(|F(x)|\) aura donc une limite supérieure finie \(C'\) sur cet axe.

Soit \(C''\) la plus grande des quantités \(C\) et \(C'\), et désignons par \(T_1\) et \(T_2\) les moitiés de l'angle \Go{or-eq-75-2}{(2)} situées respectivement au-dessus et au-dessous de l'axe réel.

Sur les contours des domaines \(T_1\) et \(T_2\), la fonction \(F(x)\) vérifie, à distance finie, la condition (A) où l'on aura substitué \(C''\) à \(C\), et dans chacun de ces domaines le produit \(e^{-r^{\alpha}}F(x)\) tend uniformément vers zéro en même temps que \(\frac{1}{r}\), d'après l'hypothèse admise ci-dessus. Comme \(T_1\) et \(T_2\) occupent chacun un angle d'ouverture \(\frac{\pi}{2\alpha}\), il résulte dès lors de la proposition du n\(^{\text{o}}\) 4 que
\[\EqKey{or-eq-89-3}|F(x)|\leqq C'' \tag{3}\]
dans chacun de ces domaines et, par suite, dans tout le domaine \Go{or-eq-75-2}{(2)}.

\NFolio{LI08a}{387}Mais on aura nécessairement \(C'\leqq C\) et, par suite, \(C''=C\).

En effet, si l'on avait \(C'>C\), d'où \(C''=C'\), le module \(|F(x)|\) prendrait la valeur \(C'\) en un point de l'axe réel situé \emph{à l'intérieur} du domaine \Go{or-eq-75-2}{(2)}. Comme, d'après \Go{or-eq-89-3}{(3)}, \(|F(x)|\) ne dépasse la valeur \(C'\) en aucun point de ce domaine, on y devrait donc avoir identiquement \(|F(x)|=C'\), ce qui est en contradiction avec la condition 1° du n\(^{\text{o}}\) 4.

Il est donc démontré que \(|F(x)|\leqq C\),\Fn{L'inégalite\Sic{12} \Go{or-eq-89-3}{(3)} une fois établie, cette conclusion pourrait se déduire aussi de la proposition démontrée au n\(^{\text{o}}\) 4 ou de celle du n\(^{\text{o}}\) 3.} ou bien
\[|f(x)|\leqq C|e^{\eta x^{\alpha}}|\]
à l'intérieur de \Go{or-eq-75-2}{(2)}, et comme cette conclusion subsiste quelque petit que soit \(\eta\), il en résulte bien qu'on a dans tout ce domaine \(|f(x)|\leqq C\), c. q. f. d.

La démonstration subit de légères modifications dans le cas où \(T\) est un domaine de forme quelconque faisant partie de l'angle \Go{or-eq-75-2}{(2)}. Il peut alors arriver que ce domaine soit divisé par l'axe réel en plusieurs portions séparées, dont quelques-unes sont finies tandis que d'autres s'étendent à l'infini. Pour les premières l'inégalité \Go{or-eq-89-3}{(3)} découle immédiatement du principe classique rappelé au début, pour les autres elle se démontre comme ci-dessus.

La remarque faite au début de ce numéro permet d'étendre le résultat qui précède à tout domaine qui pourra être enfermé dans un angle d'ouverture \(\frac{\pi}{\alpha}\), et nous avons ainsi établi ce théorème:

\emph{Soit dans le plan de la variable complexe \(x\equiv re^{i\varphi}\) un domaine connexe quelconque \(T\) qu'on puisse entourer d'un angle d'ouverture \(\frac{\pi}{\alpha}\), et soit, d'autre part, \(f(x)\) une fonction monogène qui, à l'intérieur de ce domaine, est régulière et jouit des propriétés suivantes:}

1° \emph{Le module \(|f(x)|\) est uniforme dans \(T\), et la condition} (A) \emph{est vérifiée pour tout point à distance finie situé sur le contour de \(T\).}

2° \emph{Quelque petit qu'on se donne le nombre positif \(\varepsilon\), le produit}
\[e^{-\varepsilon r^{\alpha}}f(x)\]
\emph{tend uniformément vers zéro à l'intérieur de \(T\) lorsque \(r\) croît indéfiniment.}

\emph{Dans ces conditions on aura}
\[|f(x)|\leqq C\]
\emph{pour tout point intérieur au domaine \(T\).}

\NFolio{LI08a}{388}\textbf{6.} En effectuant un changement de variable, on peut modifier de différentes manières ce théorème.

Faisons d'abord \(x'=\log x\); au domaine \Go{or-eq-75-2}{(2)} correspondra, dans le plan de la variable \(x'\), une bande comprise entre deux droites parallèles dont la distance est \(\frac{\pi}{\alpha}\), et l'on en conclut facilement ce résultat:

\emph{Soient un domaine connexe, \(T\), faisant partie d'une bande de largeur \(\frac{\pi}{\alpha}\), et une fonction monogène, \(f(x)\), régulière à l'intérieur de ce domaine, dont le module est uniforme dans \(T\) et vérifie la condition} (A) \emph{sur son contour (à distance finie). On suppose d'ailleurs que le produit}
\[e^{-\varepsilon e^{\alpha r}}f(x),\]
\emph{quelque petit que soit le nombre positif \(\varepsilon\), tend uniformément vers zéro dans le domaine en question lorsque \(r\) croît indéfiniment.}

\emph{Cela étant, on aura \(|f(x)|\leqq C\) pour tout point intérieur à \(T\).}

En posant
\[x'=Cx^{\beta+i}\]
\(C\) et \(\beta\) étant des constantes positives, transformation qui fait correspondre au domaine \Go{or-eq-75-2}{(2)} la portion du plan des \(x'\) comprise entre deux spirales logarithmiques, on établit de même cet autre résultat:

\emph{Supposons que la fonction monogène \(f(x)\) est régulière et son module uniforme dans un domaine connexe \(T\) compris entre les spirales logarithmiques}
\[r=e^{(\varphi-\varphi_0)\cot\omega}\text{ et }r=e^{\left(\varphi-\varphi_0-\frac{\pi}{\alpha}\right)\cot\omega},\]
\emph{qu'elle vérifie la condition} (A) \emph{sur le contour de \(T\) (à distance finie) et que, à l'intérieur de ce domaine, le produit}
\[e^{-\varepsilon r^{\frac{\alpha}{\cos^2\omega}}}f(x)\]
\emph{tend uniformément vers zéro lorsque \(r\) augmente indéfiniment, quelque petit que soit le nombre positif \(\varepsilon\).}

\emph{Dans ces conditions, on aura \(|f(x)|\leqq C\) pour tout point intérieur au domaine \(T\).}

\textbf{7.} Nous indiquerons encore en quelques mots une autre généralisation de la proposition établie au n\(^{\text{o}}\) 4.

Considérons une suite de courbes, \(S_1\), \(S_2\), \(\ldots\), \(S_{\nu}\), \(\ldots\), reliant les deux côtés de l'angle \Go{or-eq-75-2}{(2)} et dont les distances de l'origine augmentent indéfiniment, et désignons par \(M_{\nu}\) la plus grande valeur que prend le module de l'expression \(e^{-r^{k}}f(x)\) sur la courbe \(S_{\nu}\). Nous admettrons qu'\emph{il est possible de choisir les courbes \(S_{\nu}\) de telle manière qu'on ait}
\NFolio{LI08a}{389}\[\lim_{\nu=\infty}M_{\nu}=0.\]

Nous allons voir que la proposition dont il s'agit ne cesse pas d'avoir lieu si, à la condition 2°, on substitue cette dernière condition, qui est évidemment plus générale.

En effet, il résulte de cette condition que, le nombre positif \(\sigma\) étant donné aussi petit qu'on voudra, le module maximum \(\overline{M}_{\nu}\) du produit
\[e^{-\sigma x^{k'}}f(x)\quad (k<k'<\alpha)\]
sur la courbe \(S_{\nu}\) tend vers zéro lorsque \(\nu\) augmente indéfiniment. Si l'on se donne arbitrairement un point \(x\) compris dans le domaine \Go{or-eq-75-2}{(2)}, on pourra donc choisir \(\nu\) de telle sorte que ce point soit intérieur à la courbe \(S_{\nu}\) et que l'on ait en même temps \(\overline{M}_{\nu}<C\). D'après le principe rappelé au n\(^{\text{o}}\) 1, le module du produit ci-dessus est donc inférieur à \(C\) au point considéré, et, comme ce résultat subsiste quelque petit que soit \(\sigma\), on aura bien \(|f(x)|\leqq C\).

En tenant compte de la remarque faite au début du n\(^{\text{o}}\) 5, on arrive ains ià\Sic{13} ce résultat:

\emph{Soit une fonction monogène, \(f(x)\), régulière dans un domaine \(T\) tel qu'il est dit dans le théorème du n\(^{\text{o}}\) 5, et admettons que son module soit uniforme dans \(T\) et vérifie la condition} (A) \emph{sur son contour, en exceptant le point à l'infini.}

\emph{Dans ces conditions, deux cas peuvent se présenter:}

\emph{Ou bien on aura \(|f(x)|\leqq C\) pour tout point pris dans l'intérieur du domaine \(T\).}

\emph{Ou bien, en désignant par \(M(r)\) le maximum de \(|f(x)|\) sur la portion du cercle \(|x|=r\) intérieure à \(T\), l'inégalité}
\[M(r)>e^{r^{\alpha-\varepsilon}}\]
\emph{sera vérifiée dès que \(r\) dépassera une certaine limite, le nombre positif \(\varepsilon\) étant donné aussi petit qu'on voudra.}

A cette dernière inégalité on pourrait d'ailleurs substituer la suivante qui est plus précise:
\[M(r)>e^{V(r)}\]
où \(V\) désigne une expression de la forme\Fn{Pour abréger, nous écrivons \[\log(\log x)=\log^{(2)}x, \log[\log^{(2)}x]=\log^{(3)}x, \ldots\]}
\[V(r)=\frac{r^{\alpha}}{\log r.\log^{(2)}r\ldots\log^{(\nu-1)}r.(\log^{(\nu)}r)^{1+\sigma}},\]
\(\sigma\) étant une quantité positive et \(\nu\) un entier positif quelconque.

\NFolio{LI08a}{390}Il semble même probable qu'il existe toujours, dans cette seconde hypothèse, une constante positive \(\eta\) telle qu'on ait
\[M(r)>e^{\eta r^{\alpha}}\]
pour \(r\) suffisamment grand. Mais il paraît difficile d'en trouver une démonstration.

\textbf{8.} Les résultats des n\(^{\text{os}}\) 4 et 5 nous permettent de préciser comme il suit le théorème établi au n\(^{\text{o}}\) 3:

\emph{Admettons que, d'un point donné \(x_{\nu}\) de l'ensemble \(E\), on puisse tracer deux arcs de cercles n'ayant aucun point à l'intérieur du domaine \(T\), et soit \(A_{\nu}\) l'angle compris entre ces arcs (du côté du domaine \(T\)).}

\emph{Dans ces conditions il est permis de remplacer la condition 2° du n\(^{\text{o}}\) 3, en tant qu'il s'agit du point \(x_{\nu}\) considéré ici, par l'une ou l'autre des conditions suivantes:}

\emph{Si \(A_{\nu}=\frac{\pi}{\alpha}(>0)\), on suppose que le produit}
\[e^{-\frac{\varepsilon}{|x-x_{\nu}|^{\alpha}}}f(x),\]
\emph{quelque petit qu'on se donne le nombre positif \(\varepsilon\), tend uniformément vers zéro lorsque \(x\) tend vers \(x_{\nu}\) en restant à l'intérieur de \(T\).}

\emph{Si \(A_{\nu}=0\), it\Sic{14} suffit d'admettre que la même condition soit remplie pour le produit}
\[e^{-\varepsilon e^{\frac{\alpha}{|x-x_{\nu}|}}}f(x),\]
\emph{le nombre \(\alpha\) étant cette fois égal à \(2\pi\) divisé par la valeur numérique de la différence entre les courbures des arcs envisagés.}

Il résulte d'abord du théorème établi au n\(^{\text{o}}\) 2 que le résultat du n\(^{\text{o}}\) 4 reste encore vrai dans le cas où la condition (A) cesse d'être remplie pour un nombre dénombrable de points situés sur le contour de \(T\), pourvu que la condition 2° du n\(^{\text{o}}\) 3 soit vérifiée en ces mêmes points.

On constate ensuite que le résultat établi au n\(^{\text{o}}\) 5 comporte une généralisation analogue.

Or il est évident que, dans l'une et l'autre des hypothèses envisagées ci-dessus, les points de l'ensemble \(E\), compris dans un certain entourage \(c_{\nu}\) du point \(x_{\nu}\), sont tels que la fonction \(f(x)\) reste finie dans leur voisinage et que, par suite, la condition 2° du n\(^{\text{o}}\) 3 s'applique à chacun de ces points. D'autre part, on voit facilement qu'il existe un changement de variable, \(x=\varphi(x')\), réalisant la représentation conforme d'un certain voisinage \(t_{\nu}\) du point \(x_{\nu}\), pris dans l'intérieur de \(c_{\nu}\), sur une aire \(T_{\nu}\) faisant partie de l'angle \Go{or-eq-75-2}{(2)}, et que la fonction \(\overline{f}(x')\) qui résulte de \(f(x)\) par ce changement est telle que le produit
\NFolio{LI08a}{391}\[e^{-\varepsilon|x'|^{\alpha}}\overline{f}(x')\]
tend uniformément vers zéro lorsque \(x'\) tend vers l'infini en restant à l'intérieur de \(T_{\nu}\), et cela quelque petit que soit \(\varepsilon\). A l'aide du théorème du n\(^{\text{o}}\) 5, généralisé comme il a été dit, on peut en conclure que \(|\overline{f}(x')|\) reste au-dessous d'une limite finie dans \(T_{\nu}\). Il en est donc de même de \(|f(x)|\) dans l'aire \(t_{\nu}\), et, par suite, la fonction \(f(x)\) vérifie la condition 2° du n\(^{\text{o}}\) 3 aussi au point \(x_{\nu}\).

Les hypothèses admises ci-dessus se ramènent donc à celles du n\(^{\text{o}}\) 3.

\Head{\HeadMark{2-h126}{III. Quelques propriétés des fonctions monogènes dans le voisinage d’un point singulier}III. Quelques propriétés des fonctions monogènes dans le voisinage d'un point singulier.}
\textbf{9.} Les propositions que nous venons de démontrer conduisent à certains résultats nouveaux relatifs aux propriétés asymptotiques d'une fonction monogène dans le voisinage d'un point singulier isolé. Pour simplifier le langage, nous admettrons que le point singulier qu'il s'agit d'étudier ait été rejété\Sic{15} à l'infini à l'aide d'un changement de variable. D'ailleurs, nous nous occuperons uniquement des singularités \emph{d'ordre fini}, mais des résultats que nous allons établir on pourrait tirer aussi certaines conséquences relatives à d'autres points singuliers, en s'appuyant sur des considérations du genre de celles exposées au n\(^{\text{o}}\) 6.

Soit donc une fonction monogène \(f(x)\) de la variable complexe \(x\equiv re^{i\varphi}\) qui vérifie les conditions suivantes:

1° \emph{Elle est régulière dans l'angle}
\[\EqKey{or-eq-129-4}a<\varphi<b \tag{4}\]
\emph{dès que \(r\) est supérieur à une certaine limite.}

2° \emph{A l'intérieur de cet angle, \(f(x)\) est d'un ordre fini \(\varrho\), en sorte que, quelque petit qu'on se donne le nombre positif \(\varepsilon\), l'égalité}
\[\limsup_{r=\infty}\frac{\log|f(re^{i\varphi})|}{r^{\varrho+\varepsilon}}=0\]
\emph{a lieu uniformément pour les valeurs \(\varphi\) comprises dans l'intervalle} \Go{or-eq-129-4}{(4)}, \emph{tandis que cette condition n'est remplie pour aucune valeur négative de \(\varepsilon\)}\Fn{En d'autres termes, pour toute valeur positive de \(\varepsilon\), l'inégalité \[|f(x)|<e^{r^{\varrho+\varepsilon}}\] a lieu dans l'angle \Go{or-eq-129-4}{(4)} dès que \(r\) est supérieur à une certaine limite, et l'inégalité \[|f(x)|>e^{-r^{\varrho+\varepsilon}}\] du moins pour une infinité de points \(x\) tendant vers l'infini et intérieurs à ce même angle, tandis que l'une au moins de ces conditions cessera d'être remplie lorsque \(\varepsilon\) est négatif.}.

\NFolio{LI08a}{392}Soit \(V(x)\) une autre fonction monogène jouissant des propriétés suivantes:

1° \emph{Elle est régulière dans l'angle}
\[\EqKey{or-eq-132-5}-\omega<\varphi<\omega \tag{5}\]
\emph{dès que \(r\) est supérieur à une certaine limite, \(\omega\) désignant la plus petite des quantités \(\frac{\pi}{2\varrho}\) et \(\frac{b-a}{2}\).}

2° \emph{Elle prend des valeurs réelles et positives pour les valeurs réelles et positives de \(x\) qui dépassent une limite donnée.}

3° \emph{Lorsque \(r\) augmente indéfiniment, le rapport}
\[\frac{V(r)}{r^{\varrho+\varepsilon}}\]
\emph{tend régulièrement vers zéro, tandis que le rapport}
\[\frac{V(r)}{r^{\varrho-\varepsilon}}\]
\emph{admet l'infini pour limite supérieure, le nombre \(\varepsilon\) étant donné aussi petit que l'on veut.}

4° \emph{\(r\) tendant vers l'infini, l'expression}
\[\frac{V(re^{i\varphi})}{V(r)}\]
\emph{tend uniformément vers \(e^{\varrho\varphi i}\) pour les valeurs \(\varphi\) comprises dans l'intervalle} \Go{or-eq-132-5}{(5)}.

Telle est, par exemple, toute fonction de la forme
\[\EqKey{or-eq-136-6}x^{\varrho}(\log x)^{\alpha_1}(\log\log x)^{\alpha_2}(\log\log\log x)^{\alpha_3}\ldots \tag{6}\]

Cela posé, nous allons étudier la fonction réelle \(h(\varphi)\) de la variable réelle \(\varphi\) définie par l'égalité asymptotique\Fn{Si \(h(\varphi)\) prend une valeur finie pour une valeur donnée de \(\varphi\), on aura, d'après cette définition, quelque petit que soit le nombre positif \(\varepsilon\), \[|f(re^{i\varphi})|<e^{[h(\varphi)+\varepsilon]V(r)}\] dès que \(r\) dépassera une certaine limite, et d'autre part l'inégalité \[|f(re^{i\varphi})|>e^{[h(\varphi)-\varepsilon]V(r)}\] subsistera du moins pour une infinité de valeurs \(r\) tendant vers l'infini.}
\[\EqKey{or-eq-137-7}h(\varphi)=\limsup_{r=\infty}\frac{\log|f(re^{i\varphi})|}{V(r)}. \tag{7}\]
Cette fonction est définie dans l'intervalle \Go{or-eq-129-4}{(4)}, mais parmi ses valeurs possibles figurent aussi les valeurs \(+\infty\) et \(-\infty\).

\NFolio{LI08a}{393}Nous ferons l'étude complète de la fonction \(h(\varphi)\) dans le cas où \(\varrho\) est positif, et nous ajouterons ensuite, au n\(^{\text{o}}\) 18, quelques mots relatifs au cas \(\varrho=0\).

Lorsque \(\varrho>0\), la propriété caractéristique de la fonction \(h(\varphi)\) se démontre de la manière la plus facile en la comparant à une fonction auxiliaire de la forme\Fn{Il est commode, dans ce qui suit, de se représenter les fonctions \(H(\varphi)\) et \(h(\varphi)\) par des courbes, en prenant \(\varphi\) pour abscisse. A la première de ces fonctions correspondra une sinusoide\Sic{16} de période \(\frac{2\pi}{\varrho}\), oscillant autour de l'axe des abscisses. \NPar Dans cette représentation, les propriétés de la fonction \(h(\varphi)\) démontrées aux n\(^{\text{os}}\) 13--17 deviennent à peu près intuitives, dès qu'on s'est bien rendu compte de la signification géométrique des propositions établies au n\(^{\text{o}}\) 12.}
\[\EqKey{or-eq-139-8}H(\varphi)=A\cos\varrho\varphi+B\sin\varrho\varphi, \tag{8}\]
dépendant linéairement des deux paramètres \(A\) et \(B\). Cette fonction \(H(\varphi)\) se trouve parfaitement déterminée si on lui impose les conditions
\[\EqKey{or-eq-139-9}H(\varphi_1)=h_1,\quad H(\varphi_2)=h_2, \tag{9}\]
\(h_1\) et \(h_2\) désignant des quantités réelles et finies, et \(\varphi_1\), \(\varphi_2\) des angles quelconques dont la différence ne soit pas un multiple exact de \(\frac{\pi}{\varrho}\). En effet, on tire immédiatement de ces conditions
\[\begin{aligned} A\sin\varrho(\varphi_2-\varphi_1)&=h_1\sin\varrho\varphi_2-h_2\sin\varrho\varphi_1,\\ B\sin\varrho(\varphi_2-\varphi_1)&=-h_1\cos\varrho\varphi_2+h_2\cos\varrho\varphi_1. \end{aligned}\]

On voit que \(A\) et \(B\) sont fonctions continues de \(h_1\), \(h_2\), \(\varphi_1\), \(\varphi_2\) tant que \(\varphi_1\) et \(\varphi_2\) satisfont à l'inégalité
\[0<|\varphi_1-\varphi_2|<\frac{\pi}{\varrho}.\]
Si \(|\varphi_1-\varphi_2|=\frac{\pi}{\varrho}\), les conditions \Go{or-eq-139-9}{(9)} ne sont compatibles que si l'on a \(h_1+h_2=0\). Dans ce cas, ces conditions se réduisent à une seule, et il existe une infinité de fonctions \(H(\varphi)\) qui les vérifient.

\textbf{10.} Après ces préliminaires, nous allons établir le théorème fondamental qui suit:

\emph{Soient deux fonctions monogènes, \(f(x)\) et \(V(x)\), telles qu'il est dit au n\(^{\text{o}}\) 9, et admettons en outre que les inégalités}
\[\EqKey{or-eq-142-10}\frac{\log|f(re^{i\varphi_1})|}{V(r)}<h_1+\varepsilon,\quad \frac{\log|f(re^{i\varphi_2})|}{V(r)}<h_2+\varepsilon \tag{10}\]
\emph{subsistent dès que \(r\) dépasse une certaine limite, \(\varepsilon\) désignant un nombre positif qu'on} \NFolio{LI08a}{394}\emph{peut choisir arbitrairement petit, \(h_1\) et \(h_2\) des quantités finies quelconques, et \(\varphi_1\), \(\varphi_2\) des valeurs de \(\varphi\) comprises dans l'intervalle} \Go{or-eq-129-4}{(4)} \emph{et vérifiant la condition}
\[|\varphi_1-\varphi_2|<\frac{\pi}{\varrho}.\]

\emph{Cela étant, si l'on désigne par \(H_{1,2}(\varphi)\) la fonction} \Go{or-eq-139-8}{(8)} \emph{que déterminent univoquement les conditions}
\[H_{1,2}(\varphi_1)=h_1,\quad H_{1,2}(\varphi_2)=h_2,\]
\emph{on aura nécessairement, quelque petit que soit \(\varepsilon\),}
\[\EqKey{or-eq-143-11}\frac{\log|f(re^{i\varphi})|}{V(r)}<H_{1,2}(\varphi)+\varepsilon \tag{11}\]
\emph{dès que \(\varphi\) satisfera aux inégalités}
\[\varphi_1\leqq\varphi\leqq\varphi_2\]
\emph{et que \(r\) dépassera une certaine limite finie, indépendante de \(\varphi\).}

Pour la démonstration, nous formerons d'abord la fonction \(H_{1,2}^{(\sigma)}(\varphi)\) de la forme \Go{or-eq-139-8}{(8)} qui vérifie les conditions
\[\EqKey{or-eq-144-12}H_{1,2}^{(\sigma)}(\varphi_1)=h_1+\sigma,\quad H_{1,2}^{(\sigma)}(\varphi_2)=h_2+\sigma, \tag{12}\]
\(\sigma\) désignant une quantité positive arbitraire. Nous écrirons cette fonction sous la forme
\[H_{1,2}^{(\sigma)}(\varphi)=A^{(\sigma)}\cos\varrho(\varphi-\varphi_0)+B^{(\sigma)}\sin\varrho(\varphi-\varphi_0),\]
en posant
\[\varphi_0=\frac{\varphi_1+\varphi_2}{2}.\]
Puis nous formerons l'expression
\[K(x)=e^{-(A^{(\sigma)}-iB^{(\sigma)})V(xe^{-i\varphi_0})}.\]

Cette expression définit évidemment une fonction régulière pour \(\varphi_1\leqq\varphi\leqq\varphi_2\) et pour les valeurs suffisamment grandes de \(r\). D'autre part, d'après les propriétés de \(V(x)\), on aura
\[|K(x)|=e^{-[H_{1,2}^{(\sigma)}(\varphi)+\varepsilon(r, \varphi)]V(r)},\]
\(\varepsilon(r, \varphi)\) tendant uniformément vers zéro pour \(\varphi_1\leqq\varphi\leqq\varphi_2\) lorsque \(r\) augmente indéfiniment. Il en résulte, d'après \Go{or-eq-142-10}{(10)} et \Go{or-eq-144-12}{(12)}, que le module du produit
\[F(x)=K(x).f(x)\]
reste inférieur à l'expression
\[e^{-V(r)[\sigma-\varepsilon+\varepsilon(r, \varphi)]}\] \NFolio{LI08a}{395}pour \(\varphi=\varphi_1\) et pour \(\varphi=\varphi_2\) dès que \(r\) dépasse une certaine limite, et cela quelque petit que soit \(\varepsilon\).

Le module de \(F(x)\) restera donc inférieur à une certaine constante \(C\) sur tout le bord du domaine
\[\varphi_1\leqq\varphi\leqq\varphi_2,\quad r\geqq R,\]
si \(R\) est choisi suffisamment grand, et comme \(F(x)\) est dans ce domaine d'un ordre au plus égal à \(\varrho\), tandis que le domaine fait partie d'un angle plus petit que \(\frac{\pi}{\varrho}\), il résulte des n\(^{\text{os}}\) 4 et 5 qu'on a \(|F(x)|<C\), ou bien
\[|f(x)|<Ce^{[H_{1,2}^{(\sigma)}(\varphi)+\varepsilon(r, \varphi)]V(r)},\]
pour tout point intérieur au domaine en question.

En observant que \(H_{1,2}^{(\sigma)}(\varphi)\) converge uniformément vers \(H_{1,2}(\varphi)\) lorsque \(\sigma\) tend vers zéro, on en conclut bien que l'inégalité \Go{or-eq-143-11}{(11)} a lieu pour \(\varphi_1\leqq\varphi\leqq\varphi_2\) dès que \(r\) est suffisamment grand, c. q. f. d.

\textbf{11.} Avant de poursuivre les conséquences qu'on peut tirer de ce théorème fondamental pour l'étude de la fonction \(h(\varphi)\), nous allons en déduire un résultat dont nous aurons besoin plus loin.

\emph{Si, dans un intervalle \(a'\leqq\varphi\leqq b'\) compris tout entier à l'intérieur de l'intervalle} \Go{or-eq-129-4}{(4)}, \emph{on a constamment}
\[h(\varphi)\leqq A,\]
\emph{\(A\) étant une constante, on aura nécessairement, quelque petit que soit \(\varepsilon\),}
\[\EqKey{or-eq-149-13}|f(x)|<e^{(A+\varepsilon)V(r)} \tag{13}\]
\emph{dès que \(\varphi\) satisfera aux inégalités}
\[a'\leqq\varphi\leqq b'\]
\emph{et que \(r\) dépassera une certaine limite finie, indépendante de \(\varphi\).}

En effet, divisons l'intervalle en question en un nombre fini d'intervalles partiels, chacun inférieur ou égal à \(\frac{2}{\varrho}\operatorname{arc\,cos}\frac{A}{A+\frac{1}{2}\varepsilon}\). Soient \(\varphi_1\) et \(\varphi_2\) les valeurs extrêmes d'un tel intervalle. En faisant \(h_1=h_2=A\) on trouvera
\[H_{1,2}(\varphi)=\frac{A\cos\varrho\left(\varphi-\frac{\varphi_1+\varphi_2}{2}\right)}{\cos\varrho\frac{\varphi_2-\varphi_1}{2}},\] \NFolio{LI08a}{396}et on aura par conséquent
\[H_{1,2}(\varphi)\leqq A+\frac{\varepsilon}{2}.\]

Le théorème du n\(^{\text{o}}\) 10 nous permet donc de conclure qu'on aura
\[|f(x)|<e^{(A+\varepsilon)V(r)}\]
pour \(\varphi_1\leqq\varphi\leqq\varphi_2\), dès que \(r\) dépassera une certaine limite finie. On déterminera de la sorte une limite pour chacun des intervalles en lesquels l'intervalle \(a'\leqq\varphi\leqq b'\) a été divisé; dès que \(r\) sera supérieur à la plus grande de ces limites, l'inégalité \Go{or-eq-149-13}{(13)} sera satisfaite dans tout l'intervalle \(a'\leqq\varphi\leqq b'\).

Tacitement, nous avons supposé ci-dessus la constante \(A\) positive; si elle est négative ou nulle, la démonstration se simplifie.

\textbf{12.} Le théorème du n\(^{\text{o}}\) 10 conduit immédiatement à cette propriété fondamentale de la fonction \(h(\varphi)\), définie par l'égalité \Go{or-eq-137-7}{(7)}:

\emph{Admettons que, pour deux valeurs \(\varphi_1\) et \(\varphi_2\) de \(\varphi\), comprises dans l'intervalle} \Go{or-eq-129-4}{(4)} \emph{et telles que \(|\varphi_1-\varphi_2|<\frac{\pi}{\varrho}\), on ait}
\[h(\varphi_1)\leqq H(\varphi_1),\quad h(\varphi_2)\leqq H(\varphi_2),\]
\emph{\(H(\varphi)\) désignant une fonction déterminée de la forme} \Go{or-eq-139-8}{(8)}; \emph{on aura aussi}
\[h(\varphi)\leqq H(\varphi)\]
\emph{pour toute valeur de \(\varphi\) intermédiaire entre \(\varphi_1\) et \(\varphi_2\).}

Par un raisonnement facile on en conclut cette autre propriété de \(h(\varphi)\):

\emph{Soient \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) trois valeurs de \(\varphi\) telles que \(|\varphi_3-\varphi_1|<\frac{\pi}{\varrho}\) et que \(\varphi_2\) soit intermédiaire entre \(\varphi_1\) et \(\varphi_3\). Si}
\[h(\varphi_1)\leqq H(\varphi_1),\quad h(\varphi_2)\geqq H(\varphi_2),\]
\emph{on aura nécessairement}
\[h(\varphi_3)\geqq H(\varphi_3).\]

En effet, s'il n'en était pas ainsi, on pourrait choisir la quantité positive \(\sigma\) de telle manière qu'on eût \(h(\varphi_3)\leqq H(\varphi_3)-\sigma\). En posant
\[\overline{H}(\varphi)=H(\varphi)-\sigma\frac{\sin\varrho(\varphi-\varphi_1)}{\sin\varrho(\varphi_3-\varphi_1)},\]
ce qui est toujours une fonction de la forme \Go{or-eq-139-8}{(8)}, on aurait alors
\NFolio{LI08a}{397}\[\overline{H}(\varphi_1)=H(\varphi_1),\quad \overline{H}(\varphi_2)<H(\varphi_2),\quad \overline{H}(\varphi_3)=H(\varphi_3)-\sigma,\]
d'où
\[h(\varphi_1)\leqq\overline{H}(\varphi_1),\quad h(\varphi_3)\leqq\overline{H}(\varphi_3).\]

D'après le théorème du n\(^{\text{o}}\) 10, il en résulterait \(h(\varphi_2)\leqq\overline{H}(\varphi_2)\) et, par suite,
\[h(\varphi_2)<H(\varphi_2),\]
ce qui est contraire à l'hypothèse.

En appliquant deux fois de suite la proposition qui précède, on arrive au résultat suivant qui est, à un certain point de vue, plus général:

\emph{Étant données deux valeurs \(\varphi_1\) et \(\varphi_2\) de \(\varphi\), telles que}
\[|\varphi_1-\varphi_2|<\frac{\pi}{\varrho},\]
\emph{admettons que \(h(\varphi_2)\) soit finie et que}
\[h(\varphi_1)\leqq H(\varphi_1),\quad h(\varphi_2)=H(\varphi_2),\]
\emph{\(H(\varphi)\) désignant une fonction déterminée de la forme} \Go{or-eq-139-8}{(8)}; \emph{on aura nécessairement}
\[h(\varphi)\geqq H(\varphi)\]
\emph{tant que \(|\varphi-\varphi_2|<\frac{\pi}{\varrho}\) et que \(\varphi-\varphi_2\) et \(\varphi_1-\varphi_2\) seront de signes différents.}

Supposons par exemple \(\varphi_1<\varphi_2\), et choisissons une valeur \(\varphi_3\) de telle sorte que \(\varphi_2<\varphi_3<\varphi_1+\frac{\pi}{\varrho}\). Une première application de la proposition ci-dessus nous donnera
\[h(\varphi)\geqq H(\varphi)\text{ pour }\varphi_2\leqq\varphi\leqq\varphi_3.\]

Puis, partant des relations
\[h(\varphi_2)=H(\varphi_2),\quad h(\varphi_3)\geqq H(\varphi_3),\]
et appliquant encore une fois la même proposition, nous trouvons
\[h(\varphi)\geqq H(\varphi)\text{ pour }\varphi_3\leqq\varphi<\varphi_2+\frac{\pi}{\varrho}.\]

L'inégalité \(h(\varphi)\geqq H(\varphi)\) subsiste donc pour \(\varphi_2\leqq\varphi<\varphi_2+\frac{\pi}{\varrho}\), c. q. f. d.

\textbf{13.} En resserrant un peu les hypothèses, nous démontrerons maintenant ce résultat assez précis:

\emph{Admettons que}
\[h(\varphi_1)\leqq h_1,\quad h(\varphi_2)=h_2,\quad h(\varphi_3)\leqq h_3,\] \NFolio{LI08a}{398}\emph{\(h_1\), \(h_2\), \(h_3\) désignant des quantités finies quelconques et \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) des valeurs de \(\varphi\) comprises dans l'intervalle} \Go{or-eq-129-4}{(4)} \emph{et satisfaisant aux inégalités}
\[\varphi_1<\varphi_2<\varphi_3,\quad \varphi_2-\varphi_1<\frac{\pi}{\varrho},\quad \varphi_3-\varphi_2<\frac{\pi}{\varrho}.\]

\emph{Cela étant, la fonction \(h(\varphi)\) reste finie et continue pour \(\varphi_1<\varphi<\varphi_3\) et, de plus, le rapport}
\[\EqKey{or-eq-166-14}\frac{h(\varphi+\delta)-h(\varphi)}{\delta} \tag{14}\]
\emph{reste compris entre des limites finies lorsque \(\delta\) tend vers zéro.}

En effet, en désignant par \(H_{1,2}(\varphi)\) la fonction \Go{or-eq-139-8}{(8)} qui prend pour \(\varphi=\varphi_1\) la valeur \(h_1\) et pour \(\varphi=\varphi_2\) la valeur \(h_2\), et, d'une manière analogue, par \(H_{2,3}(\varphi)\) la fonction de la même forme qui prend pour \(\varphi=\varphi_2\) la valeur \(h_2\) et pour \(\varphi=\varphi_3\) la valeur \(h_3\), on aura, d'après les propriétés démontrées au n\(^{\text{o}}\) 12,
\[\begin{aligned} &\text{pour }\varphi_1\leqq\varphi\leqq\varphi_2:\quad H_{2,3}(\varphi)\leqq h(\varphi)\leqq H_{1,2}(\varphi),\\ &\text{pour }\varphi_2\leqq\varphi\leqq\varphi_3:\quad H_{1,2}(\varphi)\leqq h(\varphi)\leqq H_{2,3}(\varphi). \end{aligned}\]

Ces inégalités nous montrent d'abord que la fonction \(h(\varphi)\) reste finie dans l'intervalle de \(\varphi_1\) à \(\varphi_3\). D'autre part, en observant que
\[H_{1,2}(\varphi_2)=H_{2,3}(\varphi_2)=h(\varphi_2),\]
on en conclut
\[\frac{H_{1,2}(\varphi)-H_{1,2}(\varphi_2)}{\varphi-\varphi_2}\leqq\frac{h(\varphi)-h(\varphi_2)}{\varphi-\varphi_2}\leqq\frac{H_{2,3}(\varphi)-H_{2,3}(\varphi_2)}{\varphi-\varphi_2}\]
pour les valeurs de \(\varphi\) comprises entre \(\varphi_1\) et \(\varphi_3\). On voit donc que la fonction \(h(\varphi)\) est continue et que le rapport \Go{or-eq-166-14}{(14)} reste compris entre des limites finies pour la valeur \(\varphi_2\) de \(\varphi\). Pour étendre ces conclusions à toute autre valeur \(\varphi_2'\) située dans l'intervalle de \(\varphi_1\) à \(\varphi_3\), il suffit de choisir dans cet intervalle deux valeurs \(\varphi_1'\) et \(\varphi_3'\) de manière que
\[\varphi_1'<\varphi_2'<\varphi_3',\quad \varphi_2'-\varphi_1'<\frac{\pi}{\varrho},\quad \varphi_3'-\varphi_2'<\frac{\pi}{\varrho},\]
et de répéter le raisonnement ci-dessus, en remplaçant seulement \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) par \(\varphi_1'\), \(\varphi_2'\), \(\varphi_3'\) et \(h_1\), \(h_2\), \(h_3\) par les quantités
\[h_1'=h(\varphi_1'),\quad h_2'=h(\varphi_2'),\quad h_3'=h(\varphi_3').\]

\textbf{14.} En supposant désormais la fonction \(h(\varphi)\) finie dans l'intervalle \Go{or-eq-129-4}{(4)}, nous déduirons encore quelques propriétés caractéristiques de cette fonction.

\NFolio{LI08a}{399}Étant finie, la fonction \(h(\varphi)\) est nécessairement aussi continue, comme nous venons de voir. Si elle est positive pour une valeur donnée de \(\varphi\), elle restera donc positive dans un certain intervalle, limité par des valeurs de \(\varphi\) pour lesquelles la fonction s'annule (ou par l'une, ou toutes les deux, des valeurs \(a\) et \(b\)), et les valeurs \(\varphi\) pour lesquelles \(h(\varphi)\) est négative appartiendront à des intervalles limités de la même manière.

On peut démontrer plusieurs propriétés intéressantes relatives à ces intervalles où \(h(\varphi)\) garde un signe invariable.

\emph{Un intervalle où la fonction \(h(\varphi)\) est négative est limitrophe des deux côtés d'intervalles où elle est positive, à moins qu'il n'aboutisse à l'un des points \(a\) et \(b\).}

Soit \(\varphi_0\) une valeur de \(\varphi\), comprise entre \(a\) et \(b\), pour laquelle \(h(\varphi)\) s'annule et qui limite un intervalle où \(h(\varphi)<0\). Choisissons dans cet intervalle une valeur \(\varphi_1\) telle que \(|\varphi_1-\varphi_0|<\frac{\pi}{\varrho}\), et formons la fonction \(H_{0,1}(\varphi)\) de la forme \Go{or-eq-139-8}{(8)} qui vérifie les conditions
\[H_{0,1}(\varphi_0)=h(\varphi_0)=0,\quad H_{0,1}(\varphi_1)=h(\varphi_1)<0.\]

Cette fonction peut évidemment se mettre sous la forme
\[H_{0,1}(\varphi)=C\sin\varrho(\varphi-\varphi_0),\]
\(C\) désignant une constante. Comme \(H_{0,1}(\varphi_1)<0\), on en conclut immédiatement que \(H_{0,1}(\varphi)>0\) pour les valeurs \(\varphi\) telles que \(|\varphi-\varphi_0|<\frac{\pi}{\varrho}\) et que \(\varphi-\varphi_0\) et \(\varphi_1-\varphi_0\) soient de signes contraires.

Or il résulte de la dernière proposition du n\(^{\text{o}}\) 11\Sic{17} qu'on a pour ces valeurs de \(\varphi\), à condition toutefois qu'on ne sorte pas de l'intervalle \Go{or-eq-129-4}{(4)}, \(h(\varphi)\geqq H_{0,1}(\varphi)\) et, par suite, \(h(\varphi)>0\). L'intervalle considéré, où \(h(\varphi)<0\), est donc contigu au point \(\varphi_0\) à un intervalle où \(h(\varphi)>0\), ce que nous voulions démontrer. Mais notre raisonnement nous a fourni en même temps cette nouvelle propriété de la fonction \(h(\varphi)\).

\emph{Tout intervalle où \(h(\varphi)\) est positive, et qui est limité par des valeurs \(\varphi\) pour lesquelles \(h(\varphi)\) s'annule, est d'une étendue supérieure ou égale à \(\frac{\pi}{\varrho}\).}

Les intervalles où \(h(\varphi)\) est positive seront donc nécessairement en nombre limité, si l'intervalle donnée\Sic{18} \Go{or-eq-129-4}{(4)} est fini. Il en sera évidemment de même des intervalles où \(h(\varphi)\) est négative et aussi de ceux où \(h(\varphi)\) garde constamment la valeur zéro, puisque l'un quelconque de ces intervalles, s'il n'aboutit pas à un des points \(a\) et \(b\), est limitrophe des deux côtés d'intervalles où \(h(\varphi)\) est positive. Donc:

\NFolio{LI08a}{400}\emph{Si l'intervalle} \Go{or-eq-129-4}{(4)} \emph{est fini, on peut le diviser en un nombre limité de sous-intervalles tels que, dans chacun d'eux, la fonction \(h(\varphi)\) ou garde un signe invariable, ou reste constamment nulle.}

Nous démontrerons enfin cette proposition:

\emph{L'étendue d'un intervalle où \(h(\varphi)\) est négative ne saurait être supérieure à \(\frac{\pi}{\varrho}\).}

S'il en était autrement, on pourrait, en effet, trouver une valeur \(\varphi_0\) telle que \(h(\varphi)\) serait négative pour chacune des trois valeurs \(\varphi_0-\frac{\pi}{2\varrho}\), \(\varphi_0\), \(\varphi_0+\frac{\pi}{2\varrho}\). Soit \(C\) une constante inférieure à \(h(\varphi_0)\) et posons
\[H(\varphi)=C\cos\varrho(\varphi-\varphi_0),\]
ce qui est une fonction de la forme \Go{or-eq-139-8}{(8)} s'annulant pour \(\varphi=\varphi_0-\frac{\pi}{2\varrho}\) et pour \(\varphi=\varphi_0+\frac{\pi}{2\varrho}\). En choisissant le nombre positif \(\delta\) suffisamment petit, on aurait alors, à cause de la continuité des fonctions \(h(\varphi)\) et \(H(\varphi)\), \(h(\varphi)<H(\varphi)\) pour chacune des valeurs \(\varphi_0-\frac{\pi}{2\varrho}+\delta\) et \(\varphi_0+\frac{\pi}{2\varrho}-\delta\), dont la différence est inférieure à \(\frac{\pi}{\varrho}\), tandis que \(h(\varphi)>H(\varphi)\) pour la valeur intermédiaire \(\varphi_0\). On se trouverait ainsi en contradiction avec le résultat établi au n\(^{\text{o}}\) 12.

\textbf{15.} On peut de différentes manières déterminer une limite supérieure de la valeur absolue de \(h(\varphi)\) dans un intervalle où cette fonction est négative. Le théorème le plus simple qu'on puisse démontrer dans cet ordre d'idées est le suivant:

\emph{Si \(h(\varphi_0)=0\), on aura}
\[h(\varphi_0+x)+h(\varphi_0-x)\geqq 0\]
\emph{tant que \(0<x<\frac{\pi}{\varrho}\)} [\emph{pourvu qu'on ne sorte pas de l'intervalle} \Go{or-eq-129-4}{(4)}].

Déterminons, en effet, la fonction \Go{or-eq-139-8}{(8)} par les conditions
\[H(\varphi_0)=h(\varphi_0)=0,\quad H(\varphi_0+x)=h(\varphi_0+x),\]
la valeur \(x\) étant comprise entre \(0\) et \(\frac{\pi}{\varrho}\). On aura d'après le n\(^{\text{o}}\) 12
\[h(\varphi)\geqq H(\varphi)\text{ pour }\varphi_0-\frac{\pi}{\varrho}<\varphi<\varphi_0.\]
En faisant \(\varphi=\varphi_0-x\) et en observant qu'on a
\[H(\varphi_0-x)=-H(\varphi_0+x)=-h(\varphi_0+x),\]
on en tire l'inégalité voulue.

Notons la conclusion suivante qui résulte immédiatement de cette inégalité:

\NFolio{LI08a}{401}\emph{Si un intervalle où \(h(\varphi)<0\) est limitrophe des deux côtés d'intervalles où \(h(\varphi)>0\) et aux extrémités desquels \(h(\varphi)=0\), le minimum de \(h(\varphi)\) dans le premier intervalle est, en valeur absolue, au plus égal à son maximum dans l'un des intervalles voisins.}

Le théorème démontré ci-dessus n'est d'ailleurs qu'un cas particulier du suivant, qui exprime sous une forme assez élégante la propriété la plus générale de la fonction \(h(\varphi)\):

\emph{Si \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) sont trois valeurs quelconques de \(\varphi\), comprises dans un intervalle où la fonction \(h(\varphi)\) reste finie et qui vérifient les conditions}
\[\varphi_1<\varphi_2<\varphi_3,\quad \varphi_2-\varphi_1<\frac{\pi}{\varrho},\quad \varphi_3-\varphi_2<\frac{\pi}{\varrho},\]
\emph{on aura}
\[h(\varphi_1)\sin\varrho(\varphi_3-\varphi_2)+h(\varphi_2)\sin\varrho(\varphi_1-\varphi_3)+h(\varphi_3)\sin\varrho(\varphi_2-\varphi_1)\geqq 0.\]

En effet, toute fonction \(H(\varphi)\) satisfait à l'identité
\[H(\varphi_1)\sin\varrho(\varphi_3-\varphi_2)+H(\varphi_2)\sin\varrho(\varphi_1-\varphi_3)+H(\varphi_3)\sin\varrho(\varphi_2-\varphi_1)=0.\]
En spécialisant \(H(\varphi)\) de manière que
\[H(\varphi_1)=h(\varphi_1),\quad H(\varphi_2)=h(\varphi_2),\]
et en observant qu'on a dans ce cas, d'après le n\(^{\text{o}}\) 12,
\[h(\varphi_3)\geqq H(\varphi_3),\]
on obtient précisément l'inégalité ci-dessus.

\textbf{16.} Revenons encore une fois sur la propriété fondamentale de la fonction \(h(\varphi)\) établie au n\(^{\text{o}}\) 12. Si, dans la dernière forme donnée à cette propriété, on fait tendre \(\varphi_1\) et \(\varphi_2\) vers une même valeur \(\varphi_0\), on aura à la limite ce nouveau résultat, dont nous nous proposons de donner ici une démonstration directe et rigoureuse.

\emph{Si la fonction \(h(\varphi)\) a un maximum ou un minimum pour \(\varphi=\varphi_0\), ou, plus généralement, si la fonction est stationnaire pour cette valeur de \(\varphi\), en sorte que la différence \(h(\varphi)-h(\varphi_0)\) ne change pas de signe lorsque \(\varphi\) varie dans un certain entourage de \(\varphi_0\), et si \(H_{0,0}(\varphi)\) désigne la fonction} \Go{or-eq-139-8}{(8)} \emph{qui pour \(\varphi=\varphi_0\) est égale à \(h(\varphi_0)\) et a la dérivée nulle, fonction qui peut évidemment se mettre sous la forme}
\[H_{0,0}(\varphi)=h(\varphi_0)\cos\varrho(\varphi-\varphi_0),\]
\emph{on aura \(h(\varphi)\geqq H_{0,0}(\varphi)\) pour \(\varphi_0-\frac{\pi}{\varrho}<\varphi<\varphi_0+\frac{\pi}{\varrho}\), à condition qu'on ne sorte pas de l'intervalle} \Go{or-eq-129-4}{(4)}.

\NFolio{LI08a}{402}Supposons en effet qu'on ait \(h(\varphi_1)<H_{0,0}(\varphi_1)\) pour une valeur \(\varphi_1\) comprise entre les limites indiquées, et, pour fixer les idées, admettons par exemple que \(\varphi_0-\frac{\pi}{\varrho}<\varphi_1<\varphi_0\). Si nous formons la fonction \(H_{0,1}(\varphi)\) de la forme \Go{or-eq-139-8}{(8)} qui est égale à \(h(\varphi)\) pour \(\varphi=\varphi_0\) et pour \(\varphi=\varphi_1\), la différence
\[H_{0,1}(\varphi)-H_{0,0}(\varphi)\equiv\text{Const. }\sin\varrho(\varphi-\varphi_0),\]
étant négative pour \(\varphi=\varphi_1\), aura nécessairement une dérivée positive pour \(\varphi=\varphi_0\), et comme \(H'_{0,0}(\varphi_0)=0\), il en résulte que \(H'_{0,1}(\varphi_0)>0\). En choisissant le nombre positif \(\delta\) suffisamment petit, on aura donc
\[H_{0,1}(\varphi_0-\delta)<H_{0,1}(\varphi_0)<H_{0,1}(\varphi_0+\delta).\]
Mais \(H_{0,1}(\varphi_0)=h(\varphi_0)\), et d'autre part, d'après le n\(^{\text{o}}\) 12,
\[h(\varphi_0-\delta)\leqq H_{0,1}(\varphi_0-\delta),\quad h(\varphi_0+\delta)\geqq H_{0,1}(\varphi_0+\delta).\]
Par suite, on aura nécessairement
\[h(\varphi_0-\delta)<h(\varphi_0)<h(\varphi_0+\delta),\]
ce qui est contraire à l'hypothèse.

On peut tirer de ce théorème plusieurs conséquences, parmi lesquelles nous signalerons ici les suivantes:

\emph{Si la fonction \(h(\varphi)\), dans un intervalle où elle est positive, est stationnaire pour une certaine valeur \(\varphi_0\) de \(\varphi\), cette valeur divise l'intervalle en deux parties, dont chacune est supérieure ou égale à \(\frac{\pi}{2\varrho}\).}

\emph{Dans un intervalle où \(h(\varphi)\) est négative, il ne peut y avoir qu'une seule valeur \(\varphi=\varphi_0\) pour laquelle cette fonction est stationnaire. Cette valeur \(\varphi_0\) correspond à un vrai minimum de la fonction \(h(\varphi)\), et divise l'intervalle en question en deux parties dont aucune n'est supérieure à \(\frac{\pi}{2\varrho}\).}

Dans les deux cas, on suppose que l'intervalle considéré ne soit limité par aucun des points \(a\) et \(b\).

\textbf{17.} Les théorèmes que nous venons de démontrer sur la fonction \(h(\varphi)\) peuvent tous être complétés dans une certaine direction. On aura d'abord cette proposition générale:

\emph{Si l'égalité}
\[h(\varphi)=H(\varphi),\] \NFolio{LI08a}{403}\emph{où \(H(\varphi)\) désigne une fonction déterminée de la forme} \Go{or-eq-139-8}{(8)}, \emph{a lieu pour trois valeusr\Sic{19} \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) de \(\varphi\), telles que}
\[\varphi_1<\varphi_2<\varphi_3,\quad \varphi_2-\varphi_1<\frac{\pi}{\varrho},\quad \varphi_3-\varphi_2<\frac{\pi}{\varrho},\]
\emph{elle subsiste pour toute valeur de \(\varphi\) comprise entre \(\varphi_1\) et \(\varphi_3\).}

Cette proposition découle immédiatement du n\(^{\text{o}}\) 13, en observant que les fonctions désignées respectivement par \(H_{1,2}(\varphi)\) et \(H_{2,3}(\varphi)\) coïncident actuellement avec \(H(\varphi)\).

On démontre de même:

\emph{Si un intervalle où \(h(\varphi)\) est positive est limité par des valeurs de \(\varphi\) pour lesquelles \(h(\varphi)=0\), et si l'étendue de cet intervalle est précisément égale à \(\frac{\pi}{\varrho}\), la fonction \(h(\varphi)\) s'y réduit à une fonction de la forme} \Go{or-eq-139-8}{(8)}.

\emph{Si un intervalle où \(h(\varphi)\) est négative est précisément d'étendue \(\frac{\pi}{\varrho}\), \(h(\varphi)\) y coïncide avec une fonction de la forme} \Go{or-eq-139-8}{(8)}.

\emph{Si \(h(\varphi)\) est stationnaire pour \(\varphi=\varphi_0\), et si l'égalité}
\[h(\varphi)=H_{0,0}(\varphi)\equiv h(\varphi_0)\cos\varrho(\varphi-\varphi_0)\]
\emph{a lieu pour une valeur \(\varphi_1\) telle que \(|\varphi_1-\varphi_0|<\frac{\pi}{\varrho}\), elle subsiste aussi pour toute valeur de \(\varphi\) comprise entre \(\varphi_0\) et \(\varphi_1\).}

\emph{En particulier, si \(h(\varphi)\) est stationnaire pour \(\varphi=\varphi_0\) et s'annule pour une des valeurs \(\varphi_0\pm\frac{\pi}{2\varrho}\), l'égalité ci-dessus subsiste dans l'intervalle compris entre \(\varphi_0\) et cette valeur.}

Les démonstrations de ces propriétés sont trop faciles à trouver pour que nous ayons besoin de nous y arrêter.

\textbf{18.} Jusqu'ici nous avons supposé constamment \(\varrho>0\). Dans le cas où \(\varrho=0\) on aura, d'après les hypothèses admises au n\(^{\text{o}}\) 9,
\[V(re^{i\varphi})=V(r)[1+\varepsilon(r, \varphi)],\]
où \(\varepsilon(r, \varphi)\) tend uniformément vers zéro pour \(a<\varphi<b\) lorsque \(r\) augmente indéfiniment, et il en résulte que la fonction que nous avions désignée par \(H(\varphi)\) se réduit actuellement à une constante. A cette différence près, le raisonnement donné au n\(^{\text{o}}\) 10 reste encore valable et conduit à cette propriété générale de la fonction \(h(\varphi)\):

\NFolio{LI08a}{404}\emph{Si \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) sont des valeurs consécutives quelconques de \(\varphi\) comprises dans l'intervalle \Go{or-eq-129-4}{(4)}, on ne saurait avoir à la fois}
\[h(\varphi_2)>h(\varphi_1)\text{ et }h(\varphi_2)>h(\varphi_3).\]

Evidemment, ces inégalités ne nous permettent pas de conclure que la fonction \(h(\varphi)\) soit continue.

On arrive à des résultats plus précis en supposant la fonction \(V(x)\) de la forme \Go{or-eq-136-6}{(6)} page 389\Sic{20}. En effet, on constante\Sic{21} aisément que, dans ce cas, la partie réelle de l'expression
\[i\log x.V(x)\]
est de la forme
\[-(\alpha_1+1)\varrho\Sic{22} V(r)[1+\varepsilon(r, \varphi)],\]
\(\varepsilon(r, \varphi)\) ayant la même propriété que ci-dessus. Si, dans la démonstration donnée au n\(^{\text{o}}\) 10, on remplace l'expression \(K(x)\) par la suivante
\[e^{-[A'+iB'\log(xe^{-i\varphi_0})]V(xe^{-i\varphi_0})},\]
on retrouve notre théorème fondamental, avec cette modification que la fonction \(H(\varphi)\) aura maintenant la forme
\[A+B\varphi,\]
\(A\) et \(B\) désignant, comme \(A'\) et \(B'\), des constantes réelles. Il en résulte que la fonction \(h(\varphi)\) jouit des propriétés démontrées aux n\(^{\text{os}}\) 12 et 13, et, en particulier, qu'elle est continue dans tout intervalle où elle reste finie.

\textbf{19.} En terminant, nous appliquerons les résultats précédents au cas où \emph{la fonction \(f(x)\) est uniforme et régulière dans un certain voisinage du point à l'infini.} Nous admettrons de plus que, pour toute valeur positive de \(\varepsilon\), l'inégalité
\[\EqKey{or-eq-210-15}|f(x)|<e^{(A+\varepsilon)V(r)} \tag{15}\]
subsiste dès que \(r\) est supérieur à une certaine limite, et l'inégalité
\[\EqKey{or-eq-210-16}|f(x)|>e^{(A-\varepsilon)V(r)} \tag{16}\]
du moins pour une infinité de points \(x\) dont les modules vont en croissant indéfiniment, \(\mathrm{A}\Sic{23}\) désignant une constante \emph{positive} ou \emph{nulle} (si cette constante était négative, la fonction \(f(x)\) serait nécessairement régulière à l'infini) et \(V\) une fonction monogène qui jouit des propriétés énumérées au n\(^{\text{o}}\) 9 pour les valeurs de \(\varphi\) comprises entre les limites
\[-\omega<\varphi<\omega,\]
\(\omega\) étant la plus petite des quantités \(\frac{\pi}{2\varrho}\) et \(\pi\).

\NFolio{LI08a}{405}Il est d'abord évident que, dans ces conditions, la fonction \(h(\varphi)\) admet la période \(2\pi\), et qu'elle ne saurait dépasser la valeur \(A\) pour aucune valeur de \(\varphi\). Mais elle pourra prendre des valeurs inférieures à \(A\) d'aussi peu qu'on voudra. En effet, nous avons démontré au n\(^{\text{o}}\) 11 que l'inégalité \(h(\varphi)\leqq A'\), \(A'\) désignant une constante inférieure à \(A\), aurait pour conséquence que l'inégalité
\[|f(x)|<e^{(A'+\varepsilon)V(r)}\]
subsisterait pour toutes les valeurs de \(\varphi\) dès que \(r\) serait supérieur à une certaine limite\Sic{24} \(\varepsilon\) désignant une quantité positive arbitrairement petit\Sic{25}. Or cette conclusion est en contradiction avec la condition \Go{or-eq-210-16}{(16)}.

Soit maintenant \(\varphi_1\) une valeur quelconque pour laquelle \(h(\varphi)\) est finie. Comme on a constamment \(h(\varphi)\leqq A\), le théorème du n\(^{\text{o}}\) 13 nous apprend que \(h(\varphi)\) reste certainement finie et continue dans l'intervalle de \(\varphi_1-\omega\) à \(\varphi_1+\omega\). Si \(\varphi_2\) est une valeur quelconque comprise entre ces limites, la même conclusion s'applique évidemment à l'intervalle de \(\varphi_2-\omega\) à \(\varphi_2+\omega\), et, en continuant ainsi, on arrive à ce résultat que la fonction \(h(\varphi)\) est finie et continue pour toutes les valeurs de \(\varphi\).

Étant continue, la fonction \(h(\varphi)\) aura nécessairement une valeur maxima qui, d'après ce qui précède, ne saurait être autre que la valeur \(A\).

Enfin, le résultat établi au n\(^{\text{o}}\) 15 nous permet d'affirmer que \(h(\varphi)\) ne saurait être inférieure à \(-A\) pour aucune valeur de \(\varphi\).

Nous avons ainsi établi ce théorème, où l'on suppose \(\varrho>0\):

\emph{Sous les conditions énoncées ci-dessus, la fonction \(h(\varphi)\) est finie et continue et jouit des propriétés démontrées aux n\(^{\text{os}}\) 11--16 pour toutes les valeurs de \(\varphi\). De plus on aura constamment}
\[-A\leqq h(\varphi)\leqq A,\]
\emph{la valeur \(A\) étant atteinte pour une valeur au moins de la variable \(\varphi\).}

Soit, dans le cas où \(A\) est positif, \(\varphi_0\) une valeur de \(\varphi\) pour laquelle \(h(\varphi)\) est égale à \(A\): on aura d'après le n\(^{\text{o}}\) 17\Sic{26}
\[h(\varphi)\geqq A\cos\varrho(\varphi-\varphi_0)\text{ pour }|\varphi-\varphi_0|\leqq 2\omega,\]
d'où ces conclusions:

\emph{Si \(\varrho<\frac{1}{2}\), la fonction \(h(\varphi)\) reste constamment positive, et sa valeur minima n'est pas inférieure à \(A\cos\varrho\pi\).}

\emph{Si \(\frac{1}{2}<\varrho<1\), la fonction \(h(\varphi)\) peut prendre des valeurs négatives, mais elle ne descend pas au-dessous de la limite \(A\cos\varrho\pi\), qui est supérieure à \(-A\).}

Nous démontrerons enfin cette proposition:

\NFolio{LI08a}{406}\emph{Dans le cas où \(\varrho=0\), la fonction \(h(\varphi)\) garde la valeur constante \(A\) pour toutes les valeurs de \(\varphi\).}

Admettons, en effet, qu'on ait \(h(\varphi_1)\leqq A'\), \(A'\) étant inférieur à \(A\). En appliquant le théorème du n\(^{\text{o}}\) 10 à l'intervalle de \(\varphi_1\) à \(\varphi_1+2\pi\), remplaçant les deux quantités \(h_1\) et \(h_2\) par \(A'\), et remarquant qu'on a identiquement \(H_{1,2}(\varphi)=A'\), on arriverait à ce résultat que l'inégalité
\[|f(x)|<e^{(A'+\varepsilon)V(r)}\]
est vérifiée dès que \(r\) est supérieur à une certaine limite, quelque petit que soit \(\varepsilon\). On se trouverait ainsi en contradiction avec la condition \Go{or-eq-210-16}{(16)}.

Les résultats démontrés ci-dessus s'appliquent, en particulier, aux fonctions entières d'ordre fini.

Une question intéressante est celle du choix de la fonction \(V(x)\). Évidemment, on pourra toujours mettre \(V(x)=x^{\varrho}\), \(\varrho\) étant supérieur à l'ordre de la fonction \(f(x)\). Mais, dans ce cas, on aura \(A=0\), et les considérations précédentes nous font voir seulement que \(h(\varphi)\) s'annule pour toutes les valeurs de \(\varphi\), ce qui ne constitue pas un résultat nouveau.

Dans les cas où l'on peut choisir \(V(x)\) de manière que les conditions \Go{or-eq-210-15}{(15)} et \Go{or-eq-210-16}{(16)} soient vérifiées pour une valeur positive de la constante \(A\), nos considérations conduisent, au contraire, à des propriétés nouvelles de la fonction \(f(x)\), relatives à la manière dont elle se comporte lorsque \(x\) tend vers l'infini dans différentes directions. On sait que cette circonstance se présente toutes les fois que soit les zéros de la fonction soit les coefficients de son développement de Taylor vérifient certaines inégalités asymtotiques\Sic{27} d'un caractère assez général. On pourrait même dire que cela a lieu pour toutes les fonctions entières qui se sont introduites naturellement dans l'Analyse.

Cependant on peut se demander si, à \emph{chaque} fonction entière d'ordre fini, correspond une fonction monogène \(V(x)\), jouissant des propriétés énumérées au n\(^{\text{o}}\) 9, et telle qu'on ait des inégalités de la forme indiquée, la constante \(A\) étant \emph{positive}. Nous trouverons peut-être une autre fois l'occasion de revenir sur cette question.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{3}{No. 3}{3. Croissance de ζ(s) (1908)}
\Source{\emph{Bull.\ Sci.\ Math.} (2) 32 (1908), pp.~341--356}
\PaperTitle{QUELQUES REMARQUES SUR LA CROISSANCE DE LA FONCTION \(\zeta(s)\);}
\NFolio{LI08b}{341}\Center{MÉLANGES.}
\Center{Par M. Ernst LINDELÖF.}
\textbf{1.} Nous commençons par rappeler quelques propriétés connues de la fonction
\[\zeta(s)=1+\frac{1}{2^s}+\frac{1}{3^s}+\ldots+\frac{1}{n^s}+\ldots,\]
dont nous aurons à nous servir dans la suite.

En posant
\[s=\sigma+it,\]
on conclut d'abord de l'expression donnée par Euler:
\[\zeta(s)=\prod\left(\frac{1}{1-\frac{1}{p^s}}\right),\]
que les inégalités
\[\prod\left(\frac{1}{1+\frac{1}{p^{\sigma}}}\right)<|\zeta(\sigma+it)|\leqq\prod\left(\frac{1}{1-\frac{1}{p^{\sigma}}}\right)\]
sont vérifiées pour \(\sigma>1\), d'où cette première propriété:

\emph{L'expression \(|\zeta(\sigma+it)|\) reste comprise entre des limites finies et positives dans le domaine \(\sigma\geqq 1+\varepsilon\), le nombre positif \(\varepsilon\) étant donné aussi petit qu'on voudra.}

En se servant de la relation fonctionnelle
\[\EqKey{or-eq-232-1}\chi(s)=\chi(1-s), \tag{1}\]
où
\[\chi(s)=\pi^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)\zeta(s),\] \NFolio{LI08b}{342}on peut en conclure comment se comporte \(|\zeta(s\Sic{28}+it)|\) pour \(\sigma<0\).

En effet, la formule de Stirling fournit l'égalité asymptotique
\[|\Gamma(\sigma+it)|=e^{-\frac{\pi}{2}|t|}|t|^{\sigma-\frac{1}{2}}\sqrt{2\pi}[1+\varepsilon(\sigma, t)],\]
l'expression \(\varepsilon(\sigma, t)\) tendant vers zéro lorsque \(|t|\) augmente indéfiniment, et cela \emph{uniformément} pour les valeurs \(\sigma\) comprises dans un intervalle fini quelconque. A l'aide de cette égalité on conclut de \Go{or-eq-232-1}{(1)}, en observant que
\[|\zeta(\sigma+it)|=|\zeta(\sigma-it)|,\]
\[\EqKey{or-eq-233-2}|\zeta(\sigma+it)|=\left|\frac{t}{2\pi}\right|^{\frac{1}{2}-\sigma}|\zeta(1-\sigma+it)|[1+\varepsilon(\sigma, t)], \tag{2}\]
\(\varepsilon(\sigma, t)\) jouissant de la même propriété que ci-dessus. Or nous venons de voir que, si
\[1-\sigma\geqq 1+\varepsilon,\]
d'où
\[\sigma\leqq-\varepsilon,\]
l'expression
\[|\zeta(1-\sigma+it)|\]
reste comprise entre deux limites finies et positives, quel que soit \(t\), et nous arrivons donc au résultat suivant:

\emph{L'expression}
\[\EqKey{or-eq-234-3}\left|\frac{\zeta(\sigma+it)}{t^{\frac{1}{2}-\sigma}}\right| \tag{3}\]
\emph{reste comprise entre des limites finies et positives pour}
\[-\sigma_0\leqq\sigma\leqq-\varepsilon,\quad |t|\geqq t_0(>0),\]
\emph{les nombres positifs \(\varepsilon\) et \(\sigma_0\) étant donnés respectivement aussi petit et aussi grand qu'on voudra.}

Quant à l'\emph{intervalle critique},
\[0\leqq\sigma\leqq 1,\]
il nous suffira provisoirement de savoir que \(|\zeta(\sigma+it)|\) \emph{croît moins vite qu'une puissance finie de \(|t|\) pour les valeurs \(\sigma\) faisant partie de cet intervalle.} Ce résultat s'obtient le plus facilement par la formule sommatoire d'Euler, qui, sous sa forme la plus \NFolio{LI08b}{343}simple, nous donne \Fn{\emph{Voir} par exemple notre Ouvrage: \emph{Le calcul des résidus et ses applications à la théorie des fonctions}, p. 80-83.}
\[\EqKey{or-eq-235-4}\zeta(s)=\frac{1}{2}+\frac{1}{s-1}-s\int_{1}^{\infty}\frac{\varphi_1(\tau)}{\tau^{s+1}}d\tau, \tag{4}\]
ou encore, en intégrant par parties,
\[\EqKey{or-eq-235-5}\zeta(s)=\frac{1}{2}+\frac{1}{s-1}\Sic{29}-\frac{s(s+1)}{1.2}\int_{1}^{\infty}\frac{\varphi_2(\tau)}{\tau^{s+2}}d\tau, \tag{5}\]
\(\varphi_1(\tau)\) et \(\varphi_2(\tau)\) désignant les fonctions périodiques de période \(1\) qui, dans l'intervalle \(0<\tau<1\), se réduisent respectivement aux polynomes \(\tau-\frac{1}{2}\) et \(\tau^2-\tau+\frac{1}{6}\). En effet, la formule \Go{or-eq-235-4}{(4)} nous montre de suite que l'expression
\[\left|\frac{\zeta(\sigma+it)}{t}\right|\]
reste au-dessous d'une limite finie pour \(\sigma\geqq\varepsilon\), \(|t|\geqq t_0(>0)\), et la formule \Go{or-eq-235-5}{(5)}, qu'il en est de même de l'expression
\[\left|\frac{\zeta(\sigma+it)}{t^2}\right|\]
pour \(\sigma\geqq-1+\varepsilon\), \(|t|\geqq t_0(>0)\), le nombre positif \(\varepsilon\) étant donné aussi petit qu'on voudra.

Pour les valeurs particulières \(\sigma=1\) et \(\sigma=0\), nous aurons toutefois besoin d'un résultat plus précis, dû à M. Mellin \Fn{\emph{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht} (\emph{Acta Societatis Scientiarum Fennicæ}, t. XXIX, n\(^{\text{o}}\) 4, 1900, p. 48-49).}, suivant lequel \emph{les expressions}
\[\EqKey{or-eq-236-6}\frac{|\zeta(1+it)|}{\log|t|}\text{ et }\frac{|\zeta(it)|}{|t|^{\frac{1}{2}}\log|t|} \tag{6}\]
\emph{restent au-dessous d'une limite finie pour \(|t|\geqq t_1(>1)\).} Ce résultat se déduit le plus aisément de la formule \Go{or-eq-235-4}{(4)}, en l'écrivant sous la forme
\[\zeta(s)=1+\frac{1}{2^s}+\ldots+\frac{1}{(n-1)^s}+\frac{1}{2n^s}+\frac{n^{1-s}}{s-1}-s\int_{n}^{\infty}\frac{\varphi_1(\tau)}{\tau^{s+1}}d\tau.\] \NFolio{LI08b}{344}En effet, il en résulte immédiatement, pour \(s=1+it\),
\[|\zeta(1+it)|<1+\frac{1}{2}+\ldots+\frac{1}{n-1}+\frac{1}{2n}+\frac{1}{|t|}+\sqrt{1+t^2}\int_{n}^{\infty}\frac{|\varphi_1(\tau)|}{\tau^2}d\tau.\]
En observant qu'on a
\[|\varphi_1(\tau)|\leqq\frac{1}{2},\]
d'où
\[\int_{n}^{\infty}\frac{|\varphi_1(\tau)|}{\tau^2}d\tau<\frac{1}{2n},\]
et, d'autre part,
\[\frac{1}{2}+\ldots+\frac{1}{n-1}+\frac{1}{2n}<\int_{1}^{n}\frac{d\tau}{\tau}=\log n,\]
on en conclut l'inégalité plus simple
\[|\zeta(1+it)|<1+\log n+\frac{1}{|t|}+\frac{\sqrt{1+t^2}}{2n}.\]
Pour \(|n|=[t]\Sic{30}\), cette inégalité nous montre que la première des expressions \Go{or-eq-236-6}{(6)} reste au-dessous d'une limite finie pour \(|t|\geqq t_1\), et, d'après l'égalité \Go{or-eq-233-2}{(2)}, il en est de même de la seconde de ces expressions.

\textbf{2.} Voici maintenant le lemme très simple sur lequel nous aurons à nous appuyer, et qui n'est d'ailleurs qu'un cas très particulier d'un théorème établi par M. Phragmén et par nous dans un Mémoire récent \Fn{E. \Name{Phragmén} et \Name{Ernst Lindelöf}, \emph{Sur l'extension\Sic{31} d'un principe classique de l'Analyse et sur quelques propriétés des fonctions monogènes dans le voisinage d'un point singulier} (\emph{Acta mathematica}, t. XXXI, 1908).}:

\emph{Soit \(f(s)\) une fonction monogène de la variable \(s\equiv\sigma+it\) jouissant des propriétés suivantes:}

1° \emph{Elle est régulière pour tout point à distance finie faisant partie du domaine}
\[\EqKey{or-eq-239-7}\sigma_1\leqq\sigma\leqq\sigma_2,\quad t\geqq t_0(>0). \tag{7}\]

2° \emph{Sur le contour de ce domaine, on a}
\[\EqKey{or-eq-240-8}|f(s)|\leqq C, \tag{8}\]
\emph{\(C\) étant une constante finie.}

\NFolio{LI08b}{345}3° \emph{Il existe un nombre fini \(\mu\) tel que l'expression}
\[\frac{|f(\sigma+it)|}{t^{\mu}}\]
\emph{reste dans le domaine} \Go{or-eq-239-7}{(7)} \emph{au-dessous d'une limite finie.}

\emph{Dans ces conditions, on peut affirmer que l'inégalité} \Go{or-eq-240-8}{(8)} \emph{subsiste pour tout point du domaine} \Go{or-eq-239-7}{(7)}.

Nous indiquerons brièvement la démonstration de ce lemme, en renvoyant pour plus de développements au Mémoire cité.

Considérons la fonction
\[F(s)=e^{i\varepsilon s}f(s)\quad (\varepsilon>0),\]
qui est évidemment régulière dans le domaine \Go{or-eq-239-7}{(7)}. Le module
\[|e^{i\varepsilon s}|=e^{-\varepsilon t}\]
étant inférieur à \(1\) pour \(t>0\), on aura, d'après la condition 2°,
\[|F(s)|<C\]
sur le contour de ce domaine. D'autre part, comme \(e^{-\varepsilon t}t^{\mu}\) tend vers zéro lorsque \(t\) augmente indéfiniment, quelque petit qu'on se donne le nombre \(\varepsilon\), il résulte de la condition 3° que \(F(\sigma+it)\) tend également vers zéro, et cela uniformément pour \(\sigma_1\leqq\sigma\leqq\sigma_2\).

Ayant pris arbitrairement un point \(s'=\sigma'+it'\) à l'intérieur du domaine \Go{or-eq-239-7}{(7)}, on pourra donc choisir un nombre \(T\), supérieur à \(t'\), tel qu'on ait
\[|F(s)|<C\]
pour
\[\sigma_1\leqq\sigma\leqq\sigma_2,\quad t=T.\]
D'après ce qui précède, l'inégalité \(|F(s)|<C\) sera alors vérifiée sur tout le contour du rectangle retranché du domaine \Go{or-eq-239-7}{(7)} par la droite \(t=T\), et il en résulte, en vertu d'un principe bien connu, que cette inégalité subsiste aussi à l'intérieur de ce rectangle et, en particulier, au point \(s'\), en sorte qu'on aura
\[|F(s')|<C,\]
ou bien
\[|f(s')|<Ce^{\varepsilon t'}.\]

Ce résultat étant démontré quelque petit que soit \(\varepsilon\), il faut bien qu'on ait
\[|f(s')|\leqq C,\]
et notre lemme se trouve ainsi démontré.

\NFolio{LI08b}{346}\textbf{3.} Le lemme qui précède nous permet d'établir, relativement à la croissance de la fonction \(\zeta(s)\) dans l'intervalle critique, le résultat suivant, qui comporte une plus grande précision que ceux qu'on avait obtenus jusqu'à présent \Fn{Dans le Mémoire cité plus haut, M. Mellin avait démontré qu'on a \[\begin{aligned} &|\zeta(\sigma+it)|<M_{\sigma}|t|^{\frac{1}{2}}\quad \text{pour}\quad 0<\sigma\leqq\frac{1}{2},\quad |t|\geqq t_0(>0),\\ &|\zeta(\sigma+it)|<M_{\sigma}|t|^{1-\sigma}\quad \text{pour}\quad \frac{1}{2}\leqq\sigma<1,\quad |t|\geqq t_0(>0), \end{aligned}\] \(M_{\sigma}\) ayant une valeur finie pour chaque valeur \(\sigma\) comprise dans l'intervalle en question. \NPar D'autre part, dans une Note intitulée: \emph{Sur quelques inégalités dans la théorie de la fonction \(\zeta(s)\) de Riemann} (\emph{Bulletin de la Société mathématique de France}, t. XXXIII, 1905), M. Landau a remplacé les inégalités de M. Mellin par les suivantes qui sont plus précises: \[\begin{aligned} &|\zeta(\sigma+it)|<M_{\sigma}|t|^{\frac{1}{2}-\frac{1}{4}\sigma}\sqrt{\log|t|}\quad \text{pour}\quad 0<\sigma\leqq\frac{1}{2},\quad |t|\geqq t_1(>1),\\ &|\zeta(\sigma+it)|<M_{\sigma}|t|^{\frac{3}{4}(1-\sigma)}\sqrt{\log|t|}\quad \text{pour}\quad \frac{1}{2}\leqq\sigma<1,\quad |t|\geqq t_1(>1), \end{aligned}\] \(M_{\sigma}\) ayant la même signification que ci-dessus.}.

\emph{L'expression}
\[\frac{|\zeta(\sigma+it)|}{|t|^{\frac{1-\sigma}{2}}\log|t|}\]
\emph{reste au-dessous d'une limite finie dans le domaine}
\[0\leqq\sigma\leqq 1,\quad |t|\geqq t_1(>1). \tag{9}\]

Pour faciliter le langage, nous conviendrons de désigner indistinctement par \(h\) toute fonction réelle des variables \(\sigma\) et \(t\) qui, pour les valeurs \(\sigma\) faisant partie d'un intervalle donné, reste comprise entre des limites finies et \emph{positives} à partir d'une certaine valeur de \(|t|\). La lettre \(h\) ne désignera donc pas la même fonction dans les différentes formules où elle figure.

En adoptant cette notation, on peut écrire le résultat relatif à l'expression \Go{or-eq-234-3}{(3)} établi plus haut, sous la forme
\[|\zeta(s)|=h|t|^{\frac{1}{2}-\sigma}\quad \text{pour}\quad -\sigma_0\leqq\sigma\leqq-\varepsilon.\]
En désignant par \(\mu\) un nombre réel, il en résulte
\[|\zeta^{\mu}(s)|=h|t|^{\mu\left(\frac{1}{2}-\sigma\right)}.\] \NFolio{LI08b}{347}On a d'ailleurs, \(\sigma\) restant dans un intervalle fini quelconque,
\[|s^{\nu}|=h|t|^{\nu},\]
\(\nu\) étant un nombre réel, et, d'autre part,
\[|\log s|=h\log|t|.\]
Si l'on pose
\[F_1(s)=s^{\nu}\zeta^{\mu}(s)\log s,\]
on trouve donc
\[|F_1(s)|=h|t|^{\mu\left(\frac{1}{2}-\sigma\right)+\nu}\log|t|,\]
\(\sigma\) restant compris entre deux limites finies et négatives.

Prenons maintenant un intervalle de longueur \(1\) faisant partie de l'axe réel négatif, par exemple l'intervalle
\[-2\leqq\sigma\leqq-1,\]
et déterminons les nombres \(\mu\) et \(\nu\) de telle sorte que l'exposant
\[\mu\left(\frac{1}{2}-\sigma\right)+\nu\]
de \(|t|\) dans l'égalité ci-dessus se réduise à zéro pour \(\sigma=-1\) et à \(\frac{1}{2}\) pour \(\sigma=-2\). On trouve
\[\mu=\frac{1}{2},\quad \nu=-\frac{3}{4},\]
et, par suite,
\[\begin{gathered} F_1(s)=s^{-\frac{3}{4}}\zeta^{\frac{1}{2}}(s)\log s,\\ |F_1(s)|=h|t|^{-\frac{1+\sigma}{2}}\log|t|\quad (-2\leqq\sigma\leqq-1). \end{gathered}\]

Posons enfin \Fn{Au lieu de \(F(s)\), on pourrait employer, par exemple, la fonction \[\frac{s^{\frac{1-s}{2}}\log s}{\sin\frac{\pi s}{4}}.\]}
\[F(s)=F_1(s-2)\equiv(s-2)^{-\frac{3}{4}}\zeta^{\frac{1}{2}}(s-2)\log(s-2).\]
Cette fonction \(F(s)\) est régulière et différente de zéro pour
\[0\leqq\sigma\leqq 1,\quad |t|>0,\]
et vérifie pour
\[0\leqq\sigma\leqq 1\] \NFolio{LI08b}{348}l'égalité asymptotique
\[\EqKey{or-eq-252-10}|F(s)|=h|t|^{\frac{1-\sigma}{2}}\log|t|, \tag{10}\]
d'où il résulte, en particulier,
\[\EqKey{or-eq-252-11}|F(1+it)|=h\log|t|,\quad |F(it)|=h|t|^{\frac{1}{2}}\log|t|. \tag{11}\]

Après ces préliminaires, nous allons étudier la fonction
\[f(s)=\frac{\zeta(s)}{F(s)}\]
dans le domaine \(0\leqq\sigma\leqq 1\). On voit d'abord qu'elle y est régulière dès que \(|t|>0\), puisque la fonction \(F(s)\) est alors différente de zéro. D'autre part, il résulte des égalités \Go{or-eq-252-11}{(11)} et de la proposition établie relativement aux expressions \Go{or-eq-236-6}{(6)}, que \(|f(s)|\) reste au-dessous d'une limite finie pour \(\sigma=0\) et pour \(\sigma=1\), à partir d'une certaine valeur de \(|t|\). Enfin on pourra trouver un nombre fini \(\mu\) tel que l'expression
\[\left|\frac{f(s)}{t^{\mu}}\right|\]
reste au-dessous d'une limite finie pour
\[0\leqq\sigma\leqq 1,\quad |t|\geqq t_0(>0).\]
En effet, de l'égalité \Go{or-eq-252-10}{(10)} et de ce que nous avons dit au n\(^{\text{o}}\) \textbf{1} sur la croissance de \(\zeta(s)\), il résulte que cette condition est certainement vérifiée si l'on prend \(\mu>2\).

Le lemme du n\(^{\text{o}}\) \textbf{2} est donc applicable à la fonction \(f(s)\) dans chacun des domaines
\[0\leqq\sigma\leqq 1,\quad t\geqq t_0(>0)\]
et
\[0\leqq\sigma\leqq 1,\quad t\leqq-t_0(<0),\]
et nous apprend que \(|f(s)|\) y reste au-dessous d'une limite finie, en sorte qu'on aura
\[|\zeta(s)|<\text{const.}|F(s)|.\]

En remontant à l'égalité \Go{or-eq-252-10}{(10)}, on en conclut bien l'exactitude du théorème énoncé plus haut.

\textbf{4.} Par un raisonnement analogue à celui qu'on vient de lire, on peut établir encore quelques autres résultats généraux relatifs à la \NFolio{LI08b}{349}croissance de \(\zeta(s)\), que nous nous permettrons de signaler ici sans démonstration \Fn{Une question analogue se trouve traitée en détail dans la dernière partie du Mémoire que nous avons publié avec M. Phragmén.}.

A toute valeur donnée \(\sigma\) correspond un nombre déterminé \(\mu(\sigma)\) tel que, \(|t|\) tendant vers l'infini, le rapport
\[\frac{|\zeta(\sigma+it)|}{|t|^{\mu(\sigma)+\varepsilon}}\]
reste au-dessous d'une limite finie ou non, suivant que \(\varepsilon\) est plus grand ou plus petit que zéro.

Considérons la courbe dont l'équation est
\[\EqKey{or-eq-258-12}t=\mu(\sigma). \tag{12}\]
On démontre facilement qu'elle jouit de la propriété suivante:

\emph{Si \(\mu(\sigma_1)\leqq t_1\) et \(\mu(\sigma_2)\leqq t_2\), l'ordonnée de la courbe} \Go{or-eq-258-12}{(12)} \emph{n'est en aucun point de l'intervalle \((\sigma_1, \sigma_2)\) supérieure à celle de la droite qui joint les points \((\sigma_1, t_1)\) et \((\sigma_2, t_2)\).}

En tenant compte des résultats rappelés au n\(^{\text{o}}\) \textbf{1}, on en conclut la proposition qui suit:

\emph{La courbe} \Go{or-eq-258-12}{(12)} \emph{est continue pour toute valeur de \(\sigma\) et n'est en aucun point convexe vers le haut. Son ordonnée vérifie la relation}
\[\mu(\sigma)=\mu(1-\sigma)+\frac{1}{2}-\sigma.\]

\emph{Pour \(\sigma\geqq 1\), cette courbe se réduit à l'axe réel et, pour \(\sigma\leqq 0\), elle se confond avec la droite}
\[t=\frac{1}{2}-\sigma.\]
\emph{Dans l'intervalle \(0<\sigma<1\), elle fait partie du triangle formé par les points}
\[\left(\sigma=0, t=\frac{1}{2}\right),\quad \left(\sigma=\frac{1}{2}, t=0\right)\quad (\sigma=1, t=0).\]

\textbf{5.} En tant qu'il s'agit d'une limite inférieure de la croissance de \(\zeta(s)\) pour les valeurs \(\sigma\) comprises dans l'intervalle critique, la proposition ci-dessus nous permet d'énoncer le résultat suivant:

\NFolio{LI08b}{350}\emph{Si \(\varepsilon>0\), l'expression}
\[t^{\varepsilon}\zeta(\sigma+it),\]
\emph{lorsque \(|t|\) augmente indéfiniment, ne tend vers zéro pour aucune valeur \(\sigma\) comprise dans l'intervalle}
\[\frac{1}{2}\leqq\sigma\leqq 1,\]
\emph{et l'expression}
\[t^{\varepsilon}\frac{\zeta(\sigma+it)}{t^{\frac{1}{2}-\sigma}}\]
\emph{ne tend vers zéro pour aucune valeur \(\sigma\) de l'intervalle}
\[0\leqq\sigma\leqq\frac{1}{2}.\]

Mais on peut aller plus loin, en démontrant que \emph{ce résultat subsiste encore pour \(\varepsilon=0\)}. D'une manière plus précise, si l'on pose
\[\zeta(\sigma+it)=\xi(\sigma, t)+i\eta(\sigma, t),\]
on peut à l'égard des fonctions \(\xi\) et \(\eta\) établir la proposition que voici:

\emph{Lorsque \(|t|\) augmente indéfiniment, \(\sigma\) ayant une valeur donnée quelconque, les expressions}
\[\EqKey{or-eq-266-13}\xi(\sigma, t)-1\text{ et }\eta(\sigma, t) \tag{13}\]
\emph{changent de signe une infinité de fois et, pour chacune d'elles, les limites inférieures et supérieures pour \(t=\pm\infty\) sont différentes de zéro.}

\textbf{6.} Pour démontrer cette proposition, nous aurons à nous servir de \emph{la formule de Poisson} \Fn{On aurait pu se servir aussi de cette formule pour établir le lemme du n\(^{\text{o}}\) \textbf{2}.}.

Soit \(u(x, y)\) une fonction harmonique qui est régulière dans le cercle
\[x^2+y^2<R^2,\]
et désignons par \(r\), \(\varphi\) les coordonnées polaires du point \((x, y)\) par rapport à l'origine, par \(x_0\), \(y_0\) les coordonnées d'un point pris à l'intérieur du cercle, et par \(r_0\), \(\varphi_0\) les valeurs de \(r\), \(\varphi\) en ce point.

\NFolio{LI08b}{351}Si l'on admet d'abord que la fonction \(u(x, y)\) soit continue pour
\[x^2+y^2\leqq R^2,\]
la formule de Poisson nous donne
\[\EqKey{or-eq-269-14}u(x_0, y_0)=\frac{1}{2\pi}\int_{0}^{2\pi}\frac{R^2-r_0^2}{R^2-2Rr_0\cos(\varphi-\varphi_0)+r_0^2}\overline{u}(R, \varphi)d\varphi, \tag{14}\]
en posant
\[u(x, y)=\overline{u}(r, \varphi).\]

Supposons maintenant qu'il existe sur la circonférence du cercle envisagé un certain point, soit le point
\[x=R,\quad y=0,\]
où la fonction \(u(x, y)\) cesse d'être continue, tout en restant continue pour les autres points de ce cercle et de sa circonférence, et admettons en outre qu'on peut trouver un nombre réel \(\mu\) \emph{inférieur à l'unité}, tel que l'expression
\[\EqKey{or-eq-270-15}\rho^{\mu}|u(x, y)|, \tag{15}\]
où \(\rho\) désigne la distance du point \((x, y)\) au point \(x=R\), \(y=0\), reste au-dessous d'une limite finie pour
\[x^2+y^2\leqq R^2.\]

\emph{Dans ces conditions, la formule} \Go{or-eq-269-14}{(14)} \emph{reste encore valable.} En effet, on a évidemment pour \(r_0<R'<R\)
\[u(x_0, y_0)=\frac{1}{2\pi}\int_{0}^{2\pi}\frac{R'^2-r_0^2}{R'^2-2R'r_0\cos(\varphi-\varphi_0)+r_0^2}\overline{u}(R', \varphi)d\varphi. \tag{14\('\)}\]

Or il résulte de la condition admise relativement à l'expression \Go{or-eq-270-15}{(15)}, d'une part, que l'intégrale figurant dans la formule \Go{or-eq-269-14}{(14)} garde dans l'hypothèse actuelle une valeur finie, et, d'autre part, que la différence entre cette intégrale et celle qui figure dans la formule \Go{or-eq-269-14}{(14\('\))} tend vers zéro lorsque \(R'\) tend vers \(R\). Cette dernière formule restant vraie, quelque petite que soit la différence \(R-R'\), on en conclut bien l'égalité \Go{or-eq-269-14}{(14)}.

Les conditions restant les mêmes que ci-dessus, admettons que
\[u(x, y)\geqq C\] \NFolio{LI08b}{352}sur un certain arc de la circonférence
\[x^2+y^2=R^2,\]
comprenant intérieurement le point
\[x=R,\quad y=0.\]
D'après les propriétés bien connues de l'intégrale de Poisson \Fn{\emph{Voir} H.-A. \Name{Schwarz}, \emph{Gesammelte mathematische Abhandlungen}, t. II, p. 175-210 et 360-361.}, on peut en conclure que, le nombre positif \(\varepsilon\) étant donné aussi petit qu'on voudra, l'inégalité
\[u(x, y)>C-\varepsilon\]
est vérifiée pour tout point \((x, y)\) du domaine
\[x^2+y^2\leqq R^2\]
dont la distance \(\rho\) du point
\[x=R,\quad y=0\]
est inférieure à une certaine limite positive. On en déduit le lemme suivant, dont nous aurons à nous servir:

\emph{En désignant par \(r\), \(\varphi\) les coordonnées polaires du point \((x, y)\) par rapport à un point fixe, admettons que la fonction harmonique \(u(x, y)\) soit finie et continue pour tout point \((x, y)\) à distance finie faisant partie du domaine}
\[\EqKey{or-eq-274-16}\varphi_0\leqq\varphi\leqq\varphi_0+\frac{\pi}{\alpha},\quad r\geqq r_0, \tag{16}\]
\emph{et régulière à l'intérieur de ce domaine, et qu'il existe un nombre \(\nu\) inférieur à \(\alpha\), tel que le produit}
\[r^{-\nu}|u(x, y)|\]
\emph{reste au-dessous d'une limite finie dans ce même domaine.}

\emph{Cela étant, si, sur chacun des rayons \(\varphi=\varphi_0\) et \(\varphi=\varphi_0+\frac{\pi}{\alpha}\), la limite supérieure de \(u(x, y)\) pour \(r=\infty\) est égale à ou plus petite que zéro, ou respectivement la limite inférieure de \(u(x, y)\) pour \(r=\infty\) égale à ou plus grande que zéro, on aura dans le} \NFolio{LI08b}{353}\emph{domaine} \Go{or-eq-274-16}{(16)}, \emph{à partir d'une certaine valeur de \(r\),}
\[u(x, y)<\varepsilon,\]
\emph{respectivement}
\[u(x, y)>-\varepsilon,\]
\emph{le nombre positif \(\varepsilon\) étant donné aussi petit qu'on voudra.}

Pour la démonstration de ce lemme, il suffit d'effectuer un changement de variable réalisant la représentation conforme du domaine \Go{or-eq-274-16}{(16)} sur l'aire d'un cercle. En effet, ce changement transformera \(u(x, y)\) en une fonction harmonique qui est finie et continue dans le cercle en question et sur sa circonférence, excepté peut-être le seul point qui correspond au point à l'infini du domaine \Go{or-eq-274-16}{(16)}; mais en ce point l'ordre d'infinitude de la fonction transformée est au plus égal à \(\frac{\nu}{\alpha}\) et, par suite, inférieur à l'unité. L'exactitude de notre lemme résulte dès lors immédiatement de la remarque faite ci-dessus.

\textbf{7.} Après ces préliminaires, revenons à la proposition énoncée à la fin du n\(^{\text{o}}\) \textbf{5}.

\(\sigma_0\) étant une valeur réelle quelconque, posons
\[s-\sigma_0=re^{i\varphi}\]
et étudions la fonction \(\zeta(s)\) dans l'angle d'étendue \(\frac{\pi}{\alpha}\) défini par les inégalités
\[\EqKey{or-eq-278-17}\frac{\pi}{2}\left(1-\frac{2}{\alpha}\right)\leqq\varphi\leqq\frac{\pi}{2}, \tag{17}\]
en supposant \(\alpha\) supérieur à chacun des nombres \(2\) et \(\mu(\sigma_0)\), \(\mu(\sigma)\) désignant la fonction dont il était question au n\(^{\text{o}}\) \textbf{4}.

La fonction \(\zeta(s)\) est régulière pour tout point à distance finie faisant partie de cet angle (excepté son sommet dans le cas où \(\sigma_0=1\)), et, si l'on choisit le nombre \(\nu\) de telle sorte que
\[\mu(\sigma_0)<\nu<\alpha,\]
il résulte du n\(^{\text{o}}\) \textbf{4} que le produit
\[r^{-\nu}|\zeta(s)|\]
et, par suite, aussi les produits
\[r^{-\nu}|\xi(\sigma, t)-1|\text{ et }r^{-\nu}|\eta(\sigma, t)|\] \NFolio{LI08b}{354}restent au-dessous d'une limite finie dans le domaine \Go{or-eq-278-17}{(17)}, à partir d'une certaine valeur de \(r\).

Or \(\zeta(s)\) tend vers \(1\) sur le rayon
\[\varphi=\frac{\pi}{2}\left(1-\frac{2}{\alpha}\right)\]
lorsque \(r\) augmente indéfiniment et, par suite, les expressions \Go{or-eq-266-13}{(13)} tendront dans les mêmes conditions vers zéro,\Sic{32} Si sur l'autre côté de l'angle \Go{or-eq-278-17}{(17)}, c'est-à-dire sur la droite \(\sigma=\sigma_0\), la limite supérieure pour \(t=\infty\) de l'une des expressions \Go{or-eq-266-13}{(13)} était égale à ou plus petite que zéro, cette expression devrait donc, d'après le lemme démontré au n\(^{\text{o}}\) \textbf{6}, rester inférieure à \(\varepsilon\) dans l'angle \Go{or-eq-278-17}{(17)}, à partir d'une certaine valeur de \(r\), et si, sur la même droite, la limite inférieure pour \(t=\infty\) de l'une des expressions dont il s'agit était égale à ou plus grande que zéro, cette expression serait dans les mêmes conditions supérieure à \(-\varepsilon\), et cela quelque petit qu'on se donne le nombre positif \(\varepsilon\).

Or, ces conclusions ne sont ni l'une ni l'autre conformes à la réalité et, pour s'en assurer, il suffit d'examiner comment se comportent les expressions \Go{or-eq-266-13}{(13)} par exemple sur la droite \(\sigma=4\) (en admettant qu'on ait \(\sigma_0<4\)). En effet, on a, sur cette droite,
\[\left|\frac{1}{2^s}\right|=\frac{1}{16},\]
et, d'autre part,
\[\left|\frac{1}{3^s}+\frac{1}{4^s}+\ldots\right|\leqq\frac{1}{3^4}+\frac{1}{4^4}+\ldots<\int_{2}^{\infty}\frac{d\tau}{\tau^4}=\frac{1}{24};\]
on en conclut que chacune des expressions \Go{or-eq-266-13}{(13)} prend, sur la droite en question, au delà d'un quelconque de ses points, aussi bien des valeurs supérieures à \(\frac{1}{16}-\frac{1}{24}=\frac{1}{48}\) que des valeurs inférieures à \(-\frac{1}{48}\).

Donc, pour chacune des expressions \Go{or-eq-266-13}{(13)}, la limite supérieure pour \(t=\infty\) est positive et la limite inférieure pour \(t=\infty\) négative, et de même pour \(t=-\infty\), d'où résulte notre proposition.

\textbf{8.} Le lemme du n\(^{\text{o}}\) \textbf{6} conduit encore à certains résultats relatifs à la croissance du module \(|\zeta(s)|\) que nous signalerons en terminant.

\NFolio{LI08b}{355}L'expression \(\log|\zeta(s)|\) définit évidemment une fonction harmonique régulière pour \(\sigma\geqq 1\), en exceptant le seul point \(s=1\). Cette fonction tend vers zéro lorsque le point \(s\) s'éloigne indéfiniment suivant une droite quelconque qui forme avec l'axe réel positif un angle inférieur à \(\frac{\pi}{2}\); d'autre part, on peut démontrer \Fn{\emph{Voir}, par exemple, le paragraphe \textbf{11} du Mémoire de M. \Name{Landau}, \emph{Beiträge zur analytischen Zahlentheorie} (\emph{Rendiconti del Circolo matematico di Palermo}, t. XXVI, 1908), où se trouvent d'ailleurs établis des résultats bien plus précis que celui dont nous avons besoin ici.} qu'elle reste, pour
\[\sigma\geqq 1,\quad |t|\geqq t_0(>0),\]
numériquement inférieure à une certaine puissance finie de \(t\). Le lemme cité permet d'en conclure, par un raisonnement identique à celui du n\(^{\text{o}}\) \textbf{7}, que la limite inférieure pour \(|t|=\infty\) de l'expression \(\log|\zeta(s)|\) est négative sur l'une quelconque des droites \(\sigma=\sigma_0\), où \(\sigma_0\geqq 1\). En d'autres termes, \emph{le module \(|\zeta(s)|\) prendra sur chacune de ces droites, à une distance aussi grande qu'on voudra de l'axe réel, des valeurs inférieures à une certaine quantité finie plus petite que l'unité.}

En admettant que \(\zeta(s)\neq 0\) pour
\[\sigma>\vartheta,\quad \frac{1}{2}\leqq\vartheta<1,\]
on peut démontrer \Fn{\emph{Cf.} le paragraphe \textbf{13} du Mémoire cité dans la Note précédente.} que la fonction \(\log|\zeta(s)|\) reste, pour
\[\sigma\geqq\vartheta+\varepsilon,\quad |t|\geqq t_0(>0),\quad \varepsilon>0,\]
numériquement inférieure à une certaine puissance finie de \(|t|\); d'où il résulte que, dans cette hypothèse, la conclusion ci-dessus sera vraie dès que \(\sigma_0>\vartheta\).

D'ailleurs, le module \(|\zeta(s)|\) ne resterait-il pas inférieur à une limite finie pour
\[\sigma\geqq\frac{1}{2}+\varepsilon,\quad |t|>t_0(>0),\]
quelque petit qu'on se donne le nombre positif \(\varepsilon\)?

S'il en est ainsi, on aura des résultats relativement simples concernant la croissance de \(\zeta(s)\). Ainsi, la fonction \(\mu(\sigma)\) définie \NFolio{LI08b}{356}au n\(^{\text{o}}\) \textbf{4} se réduira à zéro pour \(\sigma>\frac{1}{2}\) et à \(\frac{1}{2}-\sigma\) pour \(\sigma<\frac{1}{2}\), et, de plus, si l'on admet avec Riemann que \(\zeta(s)\neq 0\) pour \(\sigma>\frac{1}{2}\), on peut démontrer que, pour \(\sigma>\frac{1}{2}\), l'expression \(|\zeta(\sigma+it)|\) et, pour \(\sigma<\frac{1}{2}\), l'expression \(\left|\frac{\zeta(\sigma+it)}{t^{\frac{1}{2}-\sigma}}\right|\) restent comprises entre des limites finies et positives à partir d'une certaine valeur de \(|t|\).

Si la supposition émise ci-dessus n'est pas vraie, on arrive au contraire à des conclusions assez curieuses. Il existe alors un nombre bien déterminé \(\sigma'\), faisant partie de l'intervalle
\[\frac{1}{2}<\sigma\leqq 1,\]
tel que, si \(\varepsilon>0\), le module \(|\zeta(\sigma+it)|\) reste inférieur à une limite finie pour
\[\sigma\geqq\sigma'+\varepsilon,\quad |t|\geqq t_0(>0),\]
tandis que ceci n'a pas lieu pour \(\varepsilon<0\), et l'on peut en conclure \Fn{\emph{Voir} notre travail: \emph{Mémoire sur certaines inégalités dans la théorie des fonctions monogènes, et sur quelques propriétés nouvelles de ces fonctions dans le voisinage d'un point singulier essentiel} (\emph{Acta Societatis Scientiarum Fennicæ}, t. XXXV, n\(^{\text{o}}\) 7, 1908). On trouve des tirages à part de ce Mémoire à la librairie A. Hermann.} que l'équation
\[\zeta(s)=C,\]
pour toute valeur finie de \(C\), excepté peut-être \emph{une seule} valeur, admet une infinité de racines dont les parties réelles tendent vers \(\sigma'\) en même temps que leurs modules augmentent indéfiniment.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Lindelof-en-1,level=0]{English AI translation}
% Ernst Lindelöf, Papers on Successive Approximations, the Phragmén–Lindelöf Principle and the Growth of ζ(s), 1894 to 1908 (no. 2 with Edvard Phragmén). English translation.
% AI translation from the original text of this edition by OpenAI GPT-6.2 Sol at reasoning effort max, 29 December 2026, read beside the original by Claude Opus 5.6
% at effort medium and corrected. The formulas are carried over from the original by program. CC0 1.0.
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Successive approximations (1894)}
\Source{\emph{J.\ Math.\ Pures Appl.} (4) 10 (1894), pp.~117--128}
\PaperTitle{\NFolio{LI94}{117}On the Application of the Methods of Successive Approximations to the Study of Real Solutions of Ordinary Differential Equations;}
\Center{By Mr. Ernest LINDELÖF.}
The aim of this study is to give a brief account of M. Picard's method of successive approximations as it applies to ordinary differential equations\Fn{E. \Name{Picard}, \emph{Mémoire sur la théorie des équations aux dérivées partielles et la méthode des approximations successives}, Chap. V (\emph{Journal de Mathématiques} and \emph{Journal de l'École Polytechnique}, 1890). \NPar \emph{Sur l'application des méthodes d'approximations successives à l'étude de certaines équations différentielles ordinaires}, Chap. I (\emph{Journal de Mathématiques}, 1893).}. I begin by proving in a very simple way that there can be only one system of solutions of our equations taking given initial values. The conditions I work under are fairly general; for instance, I do not assume that the functions on the right-hand sides have derivatives (the equations being reduced to normal form). I then present M. Picard's method with the modification I made to it in a Note that I had the honor of presenting to the Academy of Sciences (meeting of February 26, 1894). Finally, I apply the method just presented to prove a well-known theorem of M. Poincaré's on differential equations depending on an arbitrary parameter.

\NFolio{LI94}{118}\textbf{1.} Consider the system of differential equations
\[\EqKey{en-eq-2-1}\left\{\begin{aligned} &\frac{dy_1}{dx}=f_1(x, y_1, y_2, \ldots, y_n),\\ &\frac{dy_2}{dx}=f_2(x, y_1, y_2, \ldots, y_n),\\ &\ldots,\\ &\frac{dy_n}{dx}=f_n(x, y_1, y_2, \ldots, y_n). \end{aligned}\right. \tag{1}\]

We assume that the functions \(f_1\), \(f_2\), \(\ldots\), \(f_n\) are finite and continuous for the \emph{real} values of \(x\), \(y_1\), \(y_2\), \(\ldots\), \(y_n\) in the intervals
\[\EqKey{en-eq-3-2}x_0\leqq x\leqq x_0+a;\quad |y_i-y_i^0|\leqq b\quad (i=1, 2, \ldots, n), \tag{2}\]
where \(a\) and \(b\) are two positive numbers. Moreover, for
\[|y_i'-y_i^0|<b,\]
with \(x\), \(y_1\), \(y_2\), \(\ldots\), \(y_n\) still in the same intervals, we have
\[\EqKey{en-eq-3-3}\left\{\begin{gathered} |f_i(x, y_1', y_2', \ldots, y_n')-f_i(x, y_1, y_2, \ldots, y_n)|\\ <k_1|y_1'-y_1|+k_2|y_2'-y_2|+\ldots+k_n|y_n'-y_n|\\ (i=1, 2, \ldots, n), \end{gathered}\right. \tag{3}\]
where \(k_1\), \(k_2\), \(\ldots\), \(k_n\) are positive numbers.

We will first prove that there can be only one system of solutions of equations \Go{en-eq-2-1}{(1)} continuous on an interval
\[x_0\text{---}x_0+\rho\quad (\rho\leqq a)\]
and taking the values \(y_1^0\), \(y_2^0\), \(\ldots\), \(y_n^0\) at \(x=x_0\).

Indeed, suppose there are two such systems of solutions:
\[Y_1,\quad Y_2,\quad \ldots,\quad Y_n\text{ and }Z_1,\quad Z_2,\quad \ldots,\quad Z_n.\]

\NFolio{LI94}{119}Put
\[\begin{aligned} \frac{dY_i}{dx}&=f_i(x, Y_1, Y_2, \ldots, Y_n)=\varphi_i(x),\\ \frac{dZ_i}{dx}&=f_i(x, Z_1, Z_2, \ldots, Z_n)=\psi_i(x),\quad (i=1, 2, \ldots, n).\\ &\varphi_i(x)-\psi_i(x)=\Phi_i(x). \end{aligned}\]

The functions \(\Phi_i(x)\) will be continuous on a certain interval \(x_0\text{---}x_0+\rho_1(\rho_1\leqq\rho)\) and will vanish at \(x=x_0\). The same will be true of the function
\[\Psi(x)=|\Phi_1(x)|+|\Phi_2(x)|+\ldots+|\Phi_n(x)|.\]

Now consider the quotient
\[Q(x)=\frac{\Sigma_i|f_i(x, Y_1, \ldots, Y_n)-f_i(x, Z_1, \ldots, Z_n)|}{|Y_1-Z_1|+|Y_2-Z_2|+\ldots+|Y_n-Z_n|}.\]

By inequalities \Go{en-eq-3-3}{(3)} we have
\[Q(x)<n\frac{k_1|Y_1-Z_1|+k_2|Y_2-Z_2|+\ldots+k_n|Y_n-Z_n|}{|Y_1-Z_1|+|Y_2-Z_2|+\ldots+|Y_n-Z_n|},\]
or, if we let \(K\) denote the product of \(n\) and the largest of the numbers \(k_i\),
\[Q(x)<K,\]
an inequality that will hold for \(x_0<x<x_0+\rho_2(\rho_2\leqq\rho_1)\).

On the other hand, with the notation just introduced, we have
\[\begin{aligned} Q(x)&=\frac{|\Phi_1(x)|+\ldots+|\Phi_n(x)|}{\left|\int_{x_0}^{x}\Phi_1(x)dx\right|+\ldots+\left|\int_{x_0}^{x}\Phi_n(x)dx\right|}\\ &\geqq\frac{|\Phi_1(x)|+\ldots+|\Phi_n(x)|}{\int_{x_0}^{x}[|\Phi_1(x)|+\ldots+|\Phi_n(x)|]dx}, \end{aligned}\]
or
\[Q(x)\geqq\frac{\Psi(x)}{\int_{x_0}^{x}\Psi(x)dx}.\]

\NFolio{LI94}{120}Let \(\Delta\) be a positive quantity smaller than both \(\frac{1}{K}\) and \(\rho_2\), let \(\varepsilon\) be the greatest value of the function \(\Psi(x)\) on the interval \((x_0, x_0+\Delta)\), and let \(x_0+\Delta_1(\Delta_1\leqq\Delta)\) be the value of \(x\) at which this maximum is attained. We then have
\[Q(x_0+\Delta_1)\geqq\frac{\varepsilon}{\int_{x_0}^{x_0+\Delta_1}\Psi(x)dx}>\frac{\varepsilon}{\varepsilon\Delta_1}\geqq\frac{1}{\Delta},\]
or again
\[Q(x_0+\Delta_1)>K,\]
\emph{which contradicts the result we found above.} Thus there can be only one system of solutions of \Go{en-eq-2-1}{(1)} satisfying the stated conditions. \Name{q. e. d.}

\textbf{2.} We continue with system \Go{en-eq-2-1}{(1)}, making the same assumptions about the functions \(f_1\), \(f_2\), \(\ldots\), \(f_n\) as at the start of the preceding section. To actually construct the solutions of this system that reduce to \(y_1^0\), \(y_2^0\), \(\ldots\), \(y_n^0\) at \(x=x_0\), we must, by M. Picard's method, form \(n\) sequences of functions
\[y_i^1,\quad y_i^2,\quad \ldots,\quad y_i^k,\quad \ldots\quad (i=1, 2, \ldots, n),\]
defined by the formulas
\[\begin{aligned} &\frac{dy_i^1}{dx}=f_i(x, y_1^0, y_2^0, \ldots, y_n^0),\\ &\frac{dy_i^2}{dx}=f_i(x, y_1^1, y_2^1, \ldots, y_n^1),\\ &\ldots,\\ &\frac{dy_i^k}{dx}=f_i(x, y_1^{k-1}, y_2^{k-1}, \ldots, y_n^{k-1}),\\ &\ldots, \end{aligned}\]
with the constants of integration chosen so that, \NFolio{LI94}{121}at \(x=x_0\), we have
\[y_i^k=y_i^0\quad (i=1, 2, \ldots n; k=1, 2, \ldots, \infty).\]

In general, put
\[u_i^k=y_i^k-y_i^{k-1}=\int_{x_0}^{x}[f_i(x, y_1^{k-1}, \ldots, y_n^{k-1})-f_i(x, y_1^{k-2}, \ldots, y_n^{k-2})]dx,\]
and consider the series
\[\EqKey{en-eq-13-4}Y_i=y_i^0+u_i^1+u_i^2+\ldots+u_i^k+\ldots\quad (i=1, 2, \ldots, n). \tag{4}\]

If \(M_0\) denotes the greatest absolute value of the functions \(f_i(x,\penalty300  y_1^0,\penalty300  y_2^0,\penalty300  \ldots,\penalty300  y_n^0)\) for \(x_0\leqq x\leqq x_0+a\), we have successively
\[\EqKey{en-eq-14-5}\left\{\begin{aligned} |u_i^1|&=\left|\int_{x_0}^{x}f_i(x, y_1^0, y_2^0, \ldots, y_n^0)dx\right|\\ &<M_0(x-x_0),\\ |u_i^2|&<\int_{x_0}^{x}[k_1|u_1^1|+k_2|u_2^1|+\ldots+k_n|u_n^1|]dx\\ &<M_0(k_1+k_2+\ldots+k_n)\frac{(x-x_0)^2}{2!},\\ &\ldots,\\ |u_i^k|&<\int_{x_0}^{x}[k_1|u_1^{k-1}|+k_2|u_2^{k-1}|+\ldots+k_n|u_n^{k-1}|]dx\\ &<M_0(k_1+k_2+\ldots+k_n)^{k-1}\frac{(x-x_0)^k}{k!},\\ &\ldots. \end{aligned}\right. \tag{5}\]

These inequalities continue to hold as long as the curves \(y_i^k\) stay within the intervals \Go{en-eq-3-2}{(2)}, say for \(x_0\leqq x\leqq x_0+\rho(\rho\leqq a)\). For these values of \(x\) the series \Go{en-eq-13-4}{(4)} will be uniformly convergent, their successive terms being smaller than those of the exponential series
\[\frac{M_0}{k_1+k_2+\ldots+k_n}\sum\frac{[(k_1+k_2+\ldots+k_n)(x-x_0)]^i}{1\cdot 2\ldots i}.\]

It follows that on this interval of \(x\) the series represent \NFolio{LI94}{122}the desired solutions of system \Go{en-eq-2-1}{(1)}. Indeed, from a certain value \(K\) of \(k\) onward we have
\[|Y_i-y_i^k|<\varepsilon\quad (i=1, 2, \ldots, n),\]
and hence
\[\begin{gathered} \left|\int_{x_0}^{x}\{f_i(x, Y_1, \ldots, Y_n)-f_i(x, y_1^k, \ldots, y_n^k)\}dx\right|\\ <\varepsilon(k_1+k_2+\ldots+k_n)(x-x_0), \end{gathered}\]
where \(\varepsilon\) is a positive quantity as small as we please. From the identity
\[y_i^{k+1}-y_i^0=\int_{x_0}^{x}f_i(x, y_1^k, \ldots, y_n^k)dx\]
we can therefore deduce the following inequality:
\[\left|Y_i-y_i^0-\int_{x_0}^{x}f_i(x, Y_1, \ldots, Y_n)dx\right|<\varepsilon[1+(k_1+k_2+\ldots+k_n)\rho],\]
which holds on the interval \((x_0, x_0+\rho)\) of \(x\) and for \(k>K\). The left-hand side is independent of \(K\), and yet for sufficiently large values of \(K\) it can be made smaller than any positive quantity, however small. It follows that we have identically
\[Y_i=y_i^0+\int_{x_0}^{x}f_i(x, Y_1, Y_2, \ldots, Y_n)dx,\]
and hence
\[\frac{dY_i}{dx}=f_i(x, Y_1, Y_2, \ldots, Y_n)\quad (i=1, 2, \ldots, n).\]

The functions \(Y_1\), \(Y_2\), \(\ldots\), \(Y_n\) thus do represent the desired solutions of system \Go{en-eq-2-1}{(1)} when \(x\) remains in the interval \((x_0, x_0+\rho)\).

\Right{(\Name{c. q. f. d.}).}
\textbf{3.} Let us now turn to the domain of convergence of the series we have just formed. We need to find an expression for the quantity denoted above by \(\rho\).

\NFolio{LI94}{123}We see at once, first of all, that we can set \(\rho=\rho_1\), with \(\rho_1\) the smaller of the two quantities
\[a\text{ and }\frac{b}{M},\]
where \(M\) denotes the maximum absolute value of the functions \(f_1\), \(f_2\), \(\ldots\), \(f_n\) in the intervals \Go{en-eq-3-2}{(2)}. Indeed, for \(x_0\leqq x\leqq x_0+\rho_1\) we have
\[|y_i^k-y_i^0|\leqq M\rho_1\leqq b\quad (i=1, 2, \ldots, n; k=1, 2, \ldots, \infty).\]

We may also take \(\rho=\rho_2\), with \(\rho_2\) denoting the smaller of the two quantities
\[a\text{ and }\frac{1}{k_1+k_2+\ldots+k_n}\log\left[1+\frac{(k_1+k_2+\ldots+k_n)b}{M_0}\right].\]

Indeed, it follows from inequalities \Go{en-eq-14-5}{(5)} that we have
\[|y_i^k-y_i^0|<b\quad (i=1, 2, \ldots, n)\]
as long as the quantity
\[\begin{aligned} &M_0(x-x_0)+M_0K\frac{(x-x_0)^2}{2!}+M_0K^2\frac{(x-x_0)^3}{3!}+\ldots\\ &\quad =\frac{M_0}{K}[e^{K(x-x_0)}-1]\quad (K=k_1+k_2+\ldots+k_n) \end{aligned}\]
remains less than or equal to \(b\), which is certainly the case for
\[x_0\leqq x\leqq x_0+\rho_2.\]

It is quite obvious that in some cases \(\rho_2\) is greater than \(\rho_1\).

\emph{Remark.} --- Instead of taking the initial values \(y_1^0\), \(y_2^0\), \(\ldots\), \(y_n^0\) as the first approximation, we may start from \(n\) arbitrary continuous curves
\[\overline{y}_1^0,\quad \overline{y}_2^0,\quad \ldots,\quad \overline{y}_n^0,\]
provided that for \(x_0\leqq x\leqq x_0+a\) they lie entirely in the domain \Go{en-eq-3-2}{(2)}, and that the functions
\[f_i(x, \overline{y}_1^0, \overline{y}_2^0, \ldots, \overline{y}_n^0)\quad (i=1, 2, \ldots, n)\]
\NFolio{LI94}{124}are integrable over the same interval of \(x\). The two expressions we have just found for the domain of convergence of the series \Go{en-eq-13-4}{(4)} will still apply to the new series, with the one difference that we must replace \(M_0\) by the maximum absolute value of the functions
\[f_i(x, \overline{y}_1^0, \overline{y}_2^0, \ldots, \overline{y}_n^0)\]
for values of \(x\) in the interval \((x_0, x_0+a)\).

\textbf{4.} We can point to broad classes of cases in which the domain of convergence of the series \Go{en-eq-13-4}{(4)} is wider still. For example, consider the equation
\[\frac{dy}{dx}=f(x, y),\]
where the function \(f(x, y)\) is finite, continuous, and positive for \(x_0\leqq x<x_1\) and for any finite value of \(y\). Moreover, in the same intervals, \(f(x, y)\) always decreases as \(y\) increases. Finally, to every bounded domain lying between the lines \(x=x_0\) and \(x=x_1-\varepsilon\), where \(\varepsilon\) is a positive quantity as small as we please, there corresponds a positive number \(k\) such that
\[|f(x, y')-f(x, y)|<k|y'-y|\]
as long as the points \((x, y')\) and \((x, y)\) remain inside this domain.

Under these conditions, \emph{the series}
\[y_0+(y_1-y_0)+\ldots+(y_k-y_{k-1})+\ldots\]
\emph{given by the method of successive approximations will be uniformly convergent on the interval \((x_0\text{---}x_1-\varepsilon)\), however small the positive quantity \(\varepsilon\) may be.}

Indeed, it is easy to see that on the interval \((x_0\text{---}x_1-\varepsilon)\) the curves \(y_2\), \(y_3\), \(\ldots\) will lie entirely between the two curves \(y_0\) and \(y_1\), which are themselves finite and continuous on that interval. There is therefore a number \(k\) that works for all these values of \(x\): it is the number \(k\) for the region enclosed by \(y_0\), \(y_1\), and the line \(x=x_1-\varepsilon\). The proof is completed as in Section \textbf{2}.

\NFolio{LI94}{125}The same is true if, instead of decreasing, the function \(f(x, y)\) always increases as \(y\) increases, provided that the solution in question is finite and continuous on the interval \((x_0\text{---}x_1-\varepsilon)\), where \(\varepsilon\) is a positive quantity as small as we please.

\textbf{5.} To finish, I will use the method of successive approximations to prove a theorem of M. Poincaré's\Fn{\emph{Les Méthodes nouvelles de la Mécanique céleste}, vol. I, pp. 58-61.}. M. Picard has already made this application\Fn{\emph{Comptes rendus de l'Académie des Sciences}, meeting of April 9, 1894.}. But by using the second convergence bound I introduced in Section \textbf{3}, I will be able to avoid a transformation that M. Picard uses to get rid of the first-order terms.

\Name{Theorem.} --- \emph{Consider the system of differential equations}
\[\EqKey{en-eq-30-6}\frac{dx_i}{dt}=f_i(x_1, x_2, \ldots, x_n, \mu, t)\quad (i=1, 2, \ldots, n), \tag{6}\]
\emph{where \(\mu\) denotes an arbitrary parameter, and let}
\[x_1=\theta_1(t),\quad x_2=\theta_2(t),\quad \ldots,\quad x_n=\theta_n(t)\]
\emph{be the solutions of this system that vanish with \(t\) when we set \(\mu=0\). We assume that the functions \(\theta_i(t)\) are finite and continuous as \(t\) ranges over the interval}
\[\EqKey{en-eq-30-7}0\leqq t\leqq t_0, \tag{7}\]
\emph{and that for the same values of \(t\) the \(f_i\) can be expanded in series in positive integer powers of}
\[\mu,\quad x_1-\theta_1(t),\quad x_2-\theta_2(t),\quad \ldots,\quad x_n-\theta_n(t).\]

Suppose that for \(t=t_1\) these series converge when
\[|\mu|<P(t_1),\quad |x_i-\theta_i(t)|<Q(t_1)\quad (i=1, 2, \ldots, n).\]

\NFolio{LI94}{126}We must also assume that as \(t_1\) varies from zero to \(t_0\), \(P(t_1)\) and \(Q(t_1)\) have nonzero lower bounds \(\rho\) and \(r\)\Fn{It is easy to construct functions \(f_i\) for which this last condition is not satisfied. For example, the function
\[(t_0-2t)\left(1-\frac{\mu+x_1+x_2+\ldots+x_n}{t_0-2t}\right)^{\frac{1}{2}}\]
can indeed be expanded in powers of \(\mu\), \(x_1\), \(x_2\), \(\ldots\), \(x_n\) for any value of \(t\) in interval \Go{en-eq-30-7}{(7)}, but the domain in which this series converges shrinks to zero as \(t\) tends to \(\frac{t_0}{2}\).}.

Under these conditions, \emph{the solutions of} \Go{en-eq-30-6}{(6)} \emph{that vanish for \(t=0\) can be expanded in series in positive integer powers of \(\mu\), these series converging as long as \(|\mu|\) stays below a certain bound, for any value of \(t\) in interval} \Go{en-eq-30-7}{(7)}.

Let us change the dependent variables by setting
\[x_i'=x_i-\theta_i(t)\quad (i=1, 2, \ldots, n).\]

The \(x_i'\) will satisfy the differential equations
\[\begin{aligned} \frac{dx_i'}{dt}&=f_i[x_1'+\theta_1(t), \ldots, x_n'+\theta_n(t), \mu, t]-f_i[\theta_1(t), \ldots, \theta_n(t), 0, t]\\ &=\overline{f}_i(x_1', x_2', \ldots, x_n', \mu, t)\quad (i=1, 2, \ldots, n). \end{aligned}\]
The \(\overline{f}_i\) can be expanded in series in positive integer powers of \(\mu\), \(x_1'\), \(x_2'\), \(\ldots\), \(x_n'\). These series converge for
\[|\mu|<\rho,\quad |x_i'|<r\quad (i=1, 2, \ldots, n),\]
for any value of \(t\) in interval \Go{en-eq-30-7}{(7)}. Moreover, the functions \(\overline{f}_i\) vanish identically when we set
\[\mu=x_1'=x_2'=\ldots=x_n'=0.\]

Let \(\rho_1\) and \(r_1\) be two positive numbers smaller than \NFolio{LI94}{127}\(\rho\) and \(r\), respectively. Let \(M(\rho')\) denote the maximum absolute value of the functions
\[\overline{f}_i(0, 0, \ldots, 0, \mu, t)\quad (i=1, 2, \ldots, n)\]
for
\[|\mu|\leqq\rho'(\leqq\rho_1),\quad 0\leqq t\leqq t_0,\]
and let \(k_i\) denote the maximum absolute value of the derivatives
\[\frac{\partial}{\partial x_i'}\overline{f}_j(x_1', x_2', \ldots, x_n', \mu, t)\quad (j=1, 2, \ldots, n)\]
for values of the variables in the intervals
\[|x_i'|\leqq r_1,\quad |\mu|\leqq\rho_1,\quad 0\leqq t\leqq t_0.\]

We then have the inequalities
\[\begin{aligned} &|\overline{f}_i(\overline{x}_1', \ldots, \overline{x}_n', \mu, t)-\overline{f}_i(x_1', \ldots, x_n', \mu, t)|\\ &\quad \leqq k_1|\overline{x}_1'-x_1'|+\ldots+k_n|\overline{x}_n'-x_n'|\quad (i=1, 2, \ldots, n), \end{aligned}\]
as long as the variables stay within the intervals under consideration.

With this in place, let us apply the method of successive approximations to find the solutions of the system
\[\frac{dx_i'}{dt}=\overline{f}_i(x_1', x_2', \ldots, x_n', \mu, t)\quad (i=1, 2, \ldots, n)\]
that vanish with \(t\). We must set
\[\begin{gathered} x_i^k=\int_{0}^{t}\overline{f}_i(x_1^{k-1}, x_2^{k-1}, \ldots, x_n^{k-1}, \mu, t)dt\\ (i=1, 2, \ldots, n; k=1, 2, \ldots, \infty), \end{gathered}\]
noting that \(x_1^0=x_2^0=\ldots=x_n^0=0\).

Then, by Section \textbf{3}, the series
\[\begin{gathered} \varphi_i(\mu, t)=x_i^1+(x_i^2-x_i^1)+\ldots+(x_i^k-x_i^{k-1})+\ldots\\ (i=1, 2, \ldots, n) \end{gathered}\]
\NFolio{LI94}{128}will be uniformly convergent and will represent the desired solutions for values of \(\mu\) and \(t\) in the intervals
\[|\mu|<\rho'(\leqq\rho_1),\quad 0\leqq t\leqq t',\]
where \(t'\) denotes the smaller of the two quantities
\[\EqKey{en-eq-39-8}t_0\text{ and }\frac{1}{k_1+k_2+\ldots+k_n}\log\left[1+\frac{(k_1+k_2+\ldots+k_n)r_1}{M(\rho')}\right]. \tag{8}\]

Now \(M(\rho')\) will obviously tend to zero as \(\rho'\) does. Hence there is a number \(\rho_2\) such that, for \(\rho'<\rho_2\), the second of the bounds \Go{en-eq-39-8}{(8)} will be greater than the first, and we can therefore say that the series \(\varphi_i(\mu, t)\) converge uniformly on the whole interval \(0\text{---}t_0\), provided that \(|\mu|<\rho_2\). Moreover, since the terms of these series are holomorphic functions of \(\mu\) for \(|\mu|<\rho_2\), it follows from a well-known theorem of Mr. Weierstrass's\Fn{\emph{Abhandlungen aus der Funktionenlehre} (Berlin, 1886), p. 73.} that the functions \(\varphi_i(\mu, t)\), and therefore the desired solutions of system \Go{en-eq-30-6}{(6)}, can be expanded in series in positive integer powers of \(\mu\), these series converging for \(|\mu|<\rho_2\), for any value of the variable \(t\) in the interval \((0\text{---}t_0)\). \Name{q. e. d.}

\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Extension of a classical principle (1908)}
\Source{\emph{Acta Math.} 31 (1908), pp.~381--406}
\PaperTitle{\NFolio{LI08a}{381}On an Extension of a Classical Principle of Analysis and on Some Properties of Monogenic Functions in the Neighborhood of a Singular Point.}
\Center{BY}
\Center{E. PHRAGMÉN AND ERNST LINDELÖF}
\Center{in STOCKHOLM \quad in HELSINGFORS.}
The results that one of us made known in this journal\Fn{E. \Name{Phragmén}, \emph{Sur une extension d'un théorème classique de la théorie des fonctions}, Acta mathematica, vol. 28, pp. 351--368.} can be considerably extended and made more precise, and at the same time they can be connected with the elementary principles of analysis. This leads to some new theorems of a fairly general character, which seem likely to play a role in the study of monogenic functions near their singular points.

\Head{\HeadMark{2-h45}{I. General Principle}I. General Principle.}
\textbf{1.} We know the role that the following principle plays in analysis:

\emph{In the plane of the complex variable \(x\), let \(T\) be a connected domain and \(f(x)\) a monogenic function regular inside it. Suppose that the absolute value \(|f(x)|\) is single-valued in the domain \(T\) and satisfies the following condition at every point \(\xi\) of its boundary:}

(A) \emph{However small the positive number \(\varepsilon\) we choose, the inequality}
\[|f(x)|<C+\varepsilon,\]
\emph{where \(C\) denotes a constant, holds as soon as \(x\), while remaining inside \(T\), is sufficiently close to the point \(\xi\).}

\emph{Under these conditions, at every point inside \(T\) we have}
\[\EqKey{en-eq-49-1}|f(x)|\leqq C, \tag{1}\]
\emph{with equality excluded if the function does not reduce to a constant.}

\NFolio{LI08a}{382}Here, then, is the generalization of this principle that we announced, some of whose consequences we will develop in what follows:

\textbf{General Principle.} \emph{Suppose that the absolute value of the monogenic function \(f(x)\), which is assumed to be regular inside the domain \(T\), is single-valued in this domain and satisfies condition} (A) \emph{on its boundary, except at the points of a certain set \(E\).}

\emph{Suppose, on the other hand, that there is a monogenic function \(\omega(x)\), regular and nonzero in \(T\) and with the following further properties:}

(a) \emph{Inside \(T\) the absolute value \(|\omega(x)|\) is single-valued and satisfies the condition}
\[|\omega(x)|\leqq 1.\]

(b) \emph{Let \(\sigma\), \(\varepsilon\) be positive numbers as small as we please, and let \(\xi\) be any point of the set \(E\). Then we have}
\[|\omega^{\sigma}(x)f(x)|<C+\varepsilon\]
\emph{as soon as \(x\), while remaining inside \(T\), is sufficiently close to the point \(\xi\).}

\emph{Under these conditions, conclusion} \Go{en-eq-49-1}{(1)} \emph{still holds at every point \(x\) inside the domain \(T\).}

Indeed, consider the function
\[F(x)=\omega^{\sigma}(x)f(x).\]
To begin with, it is regular and its absolute value is single-valued in the domain \(T\). On the other hand, by hypothesis (a) we have \(|F(x)|\leqq|f(x)|\) in the same domain, so \(F(x)\) satisfies condition (A) at the boundary points not in the set \(E\). By hypothesis (b), however, condition (A) also holds at the points of that set, and so the principle recalled above tells us that \(|F(x)|\leqq C\), or equivalently
\[|f(x)|\leqq C|\omega(x)|^{-\sigma},\]
at every point inside \(T\). Since this conclusion holds however small we choose \(\sigma\), we do indeed reach the desired result.

\textbf{2.} We can put the hypotheses made above in a more general form, which will be useful in what follows. To see this, we will prove the following proposition:

\emph{With the other conditions unchanged from Section 1, suppose that the set \(E\) can be divided into a countable number of subsets}
\[E_1, E_2, \ldots, E_{\nu}, \ldots\]
\emph{in such a way that to each set \(E_{\nu}\) there corresponds a monogenic function \(\omega_{\nu}(x)\), regular and nonzero in \(T\) and with the following further properties:}

\NFolio{LI08a}{383}(a)\('\) \emph{Inside \(T\) the absolute value \(|\omega_{\nu}(x)|\) is single-valued and satisfies the condition}
\[|\omega_{\nu}(x)|\leqq 1.\]

(b)\('\) \emph{Let \(\sigma\), \(\varepsilon\) be positive numbers as small as we please and \(\xi_{\nu}\) any point of the set \(E_{\nu}\). The inequality}
\[|\omega_{\nu}^{\sigma}(x)f(x)|<C+\varepsilon\]
\emph{holds as soon as \(x\), while remaining inside \(T\), is sufficiently close to \(\xi_{\nu}\).}

\emph{If these conditions are satisfied, there is a function \(\omega(x)\) with the properties stated in Section 1, so that inequality} \Go{en-eq-49-1}{(1)} \emph{will hold inside the domain \(T\).}

For the proof, first take a decreasing sequence of positive numbers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_{\nu}\), \(\ldots\) with finite sum, and then a sequence of domains \(T_1\), \(T_2\), \(\ldots\), \(T_{\nu}\), \(\ldots\), all contained in \(T\) and such that any given point inside \(T\) belongs to \(T_{\nu}\) once \(\nu\) is large enough.

Since \(\omega_{\nu}(x)\) does not vanish in \(T\), we can choose the positive number \(\sigma_{\nu}\) so that
\[1\leqq|\omega_{\nu}^{-\sigma_{\nu}}(x)|\leqq 1+\varepsilon_{\nu}\]
as long as \(x\) stays in the domain \(T_{\nu}\). With the exponents \(\sigma_{\nu}\) thus fixed, form the product
\[|\omega(x)|=|\omega_1^{\sigma_1}(x)|.|\omega_2^{\sigma_2}(x)|\ldots|\omega_{\nu}^{\sigma_{\nu}}(x)|\ldots.\]

By the inequality above, this product converges uniformly in every region contained in the domain \(T\) and having no point in common with its boundary, and therefore represents in this domain the absolute value of a regular, nonzero monogenic function.

We see at once that this function \(\omega(x)\) satisfies condition (a) of Section 1. On the other hand, for each index \(\nu\) we have
\[|\omega(x)|\leqq|\omega_{\nu}^{\sigma_{\nu}}(x)|,\]
hence
\[|\omega^{\sigma}(x)f(x)|\leqq|\omega_{\nu}^{\sigma\sigma_{\nu}}(x)\cdot f(x)|.\]
Taking into account hypothesis (b)\('\) above, we conclude that the function \(\omega(x)\) also satisfies condition (b) at the points belonging to any one of the sets \(E_{\nu}\), that is, at every point of the set \(E\).

Thus the function \(\omega(x)\) has all the properties stated in Section 1, which is what we wanted to establish.

\NFolio{LI08a}{384}\Head{\HeadMark{2-h67}{II. Some Applications of the General Principle}II. Some Applications of the General Principle.}
\textbf{3.} As a first application of the principle established above, we will prove the following proposition:

\emph{Let \(T\) be a connected domain and \(f(x)\) a monogenic function regular inside it. We suppose}

1° \emph{that condition} (A) \emph{of Section 1 is satisfied at points on the boundary of \(T\), except for points in a certain countable set \(E\);}

2° \emph{that if \(x_{\nu}\) is any point of \(E\) and \(\varepsilon\) a positive number as small as we please, the product}
\[(x-x_{\nu})^{\varepsilon}f(x)\]
\emph{tends uniformly to zero as \(x\) tends to \(x_{\nu}\) while remaining inside \(T\).}

\emph{Under these conditions we have}
\[\EqKey{en-eq-72-1}|f(x)|\leqq C \tag{1}\]
\emph{throughout the domain \(T\).}

Indeed, put
\[\overline{\omega}_{\nu}(x)=\frac{x-x_{\nu}}{x-a},\]
where \(a\) is any point outside the domain \(T\)\Fn{If the point \(x_{\nu}\) is at infinity, we put \(\overline{\omega}_{\nu}(x)=\frac{1}{x-a}\). If the domain \(T\) together with its limit points covers the whole plane, we choose for \(a\) a regular point of \(f(x)\) inside \(T\), and temporarily exclude a small neighborhood of \(a\) from the domain \(T\). Our proof then applies to the domain thus formed. If \(C'\) denotes the greatest value of \(|f(x)|\) in this neighborhood of \(a\), and \(C''\) the greater of the two constants \(C\) and \(C'\), we can conclude that \(|f(x)|\leqq C''\) throughout the domain \(T\). Now we must have \(C''=C\), for if we had \(C''>C\), we would have \(C'>C\), \(C''=C'\). In that case \(|f(x)|\) would attain its maximum value \(C'\) at a point inside \(T\), and we would necessarily have \(|f(x)|=C'\) throughout this domain, which contradicts condition 1°.}. This expression represents a monogenic function regular and nonzero inside the domain \(T\), and since it takes a finite value at \(x=\infty\), its absolute value stays below a certain positive quantity \(M_{\nu}\) throughout the domain. Bearing in mind condition 2° above, we therefore see that the function
\[\omega_{\nu}(x)=\frac{\overline{\omega}_{\nu}(x)}{M_{\nu}}\]
does satisfy properties (a)\('\) and (b)\('\) of Section 2, which proves our proposition.

\textbf{4.} Here is another consequence of our principle, of which we will give several generalizations in what follows:

\NFolio{LI08a}{385}\emph{Let \(f(x)\) be a monogenic function of the complex variable \(x\equiv re^{i\varphi}\), regular in the sector \(T\) defined by the inequalities}
\[\EqKey{en-eq-75-2}-\frac{\pi}{2\alpha}<\varphi<\frac{\pi}{2\alpha} \tag{2}\]
\emph{and having the following properties:}

1° \emph{condition} (A) \emph{of Section 1 is satisfied at every point on the boundary of \(T\) at a finite distance from the origin;}

2° \emph{there is a positive number \(k<\alpha\) such that the product}
\[e^{-r^{k}}f(x)\]
\emph{tends uniformly to zero inside \(T\) as \(r\) increases without bound.}

\emph{Under these conditions, inequality} \Go{en-eq-72-1}{(1)} \emph{holds inside the domain \(T\).}

The proof is immediate. Indeed, put
\[\omega(x)=e^{-x^{k'}}\quad (k<k'<\alpha),\]
a function that is obviously regular and nonzero in \(T\). Its absolute value is
\[|\omega(x)|=e^{-r^{k'}\cos k'\varphi},\]
so inside \(T\) we have
\[|\omega(x)|<e^{-\beta r^{k'}},\]
where \(\beta\) denotes the positive quantity \(\cos\left(\frac{k'}{\alpha}\frac{\pi}{2}\right)\). It follows that \(|\omega(x)|<1\) in the domain in question and, on the other hand, that the product
\[\omega^{\sigma}(x)f(x),\]
however small we choose the positive number \(\sigma\), tends uniformly to zero as \(x\), while remaining inside \(T\), tends to the point at infinity (which in this case is the only point of the set \(E\)). The function \(\omega(x)\) therefore satisfies the conditions stated in Section 1, and our proposition is thus proved.

Let us mention in passing the following conclusion, which follows immediately from this proposition when we take into account the remark at the start of Section 5.

\emph{If we know that the order of a given entire function is no greater than a finite number \(\varrho\) and that its absolute value stays below a finite bound on certain rays, so arranged that the angle between any two consecutive rays is less than \(\frac{\pi}{\varrho}\), we can say that the function reduces to a constant.}

\textbf{5.} The proof given in Section 4 still holds if \(T\) is any connected domain contained in sector \Go{en-eq-75-2}{(2)}. More generally, we may take for \(T\) any domain that can be enclosed \NFolio{LI08a}{386}in a sector of opening \(\frac{\pi}{\alpha}\), whatever its orientation. Indeed, by making a suitable rigid motion, represented analytically by a certain linear transformation \(x'=ax+b\), we can always bring the sector into position \Go{en-eq-75-2}{(2)}, and the given function then becomes a function of \(x'\) to which our reasoning applies.\Fn{Since the ratio \(\left|\frac{x'}{x}\right|\) tends to one as the point \(x\) moves infinitely far away, we see at once that the transformed function satisfies a condition of the same form as condition 2° of Section 4.}

But here is a more interesting remark. We will show, in fact, that in the proposition of Section 4 we may replace condition 2° by the following, which is more general:

\emph{However small the positive number \(\varepsilon\) we choose, the product}
\[e^{-\varepsilon r^{\alpha}}f(x)\]
\emph{tends uniformly to zero in domain} \Go{en-eq-75-2}{(2)} \emph{as \(r\) increases without bound.}

To this end, consider the expression
\[F(x)=e^{-\eta x^{\alpha}}f(x),\]
where \(\eta\) is a positive number, arbitrarily small but fixed.

Since \(|e^{-\eta x^{\alpha}}|<1\) in sector \Go{en-eq-75-2}{(2)}, we see first that \(F(x)\) satisfies condition (A) at the points \(x\) on the boundary of this sector at a finite distance from the origin.

On the other hand, from the condition just assumed, we know that \(F(x)\) tends to zero as the point \(x\) goes to infinity along any ray inside sector \Go{en-eq-75-2}{(2)}, and in particular along the positive real axis. Thus the absolute value \(|F(x)|\) has a finite least upper bound \(C'\) on this axis.

Let \(C''\) be the greater of the quantities \(C\) and \(C'\), and let \(T_1\) and \(T_2\) denote the halves of sector \Go{en-eq-75-2}{(2)} above and below the real axis, respectively.

On the boundaries of the domains \(T_1\) and \(T_2\), the function \(F(x)\) satisfies condition (A) at finite points, with \(C''\) in place of \(C\). And in each of these domains the product \(e^{-r^{\alpha}}F(x)\) tends uniformly to zero as \(\frac{1}{r}\) does, by the hypothesis above. Since \(T_1\) and \(T_2\) each occupy a sector of opening \(\frac{\pi}{2\alpha}\), it follows from the proposition of Section 4 that
\[\EqKey{en-eq-89-3}|F(x)|\leqq C'' \tag{3}\]
in each of these domains and therefore throughout domain \Go{en-eq-75-2}{(2)}.

\NFolio{LI08a}{387}But necessarily \(C'\leqq C\), and therefore \(C''=C\).

Indeed, if we had \(C'>C\), and hence \(C''=C'\), the absolute value \(|F(x)|\) would take the value \(C'\) at a point on the real axis lying \emph{inside} domain \Go{en-eq-75-2}{(2)}. Since, by \Go{en-eq-89-3}{(3)}, \(|F(x)|\) nowhere exceeds the value \(C'\) in the domain, we would necessarily have \(|F(x)|=C'\) identically there, which contradicts condition 1° of Section 4.

We have therefore proved that \(|F(x)|\leqq C\),\Fn{Once inequality \Go{en-eq-89-3}{(3)} has been established, this conclusion could also be deduced from the proposition proved in Section 4 or from the one in Section 3.} or equivalently
\[|f(x)|\leqq C|e^{\eta x^{\alpha}}|,\]
inside \Go{en-eq-75-2}{(2)}. Since this conclusion holds however small \(\eta\) may be, it follows that we do indeed have \(|f(x)|\leqq C\) throughout this domain. Q. E. D.

The proof changes slightly if \(T\) is a domain of any shape contained in sector \Go{en-eq-75-2}{(2)}. The real axis may then divide the domain into several separate portions, some bounded and others extending to infinity. For the former, inequality \Go{en-eq-89-3}{(3)} follows at once from the classical principle recalled at the start; for the latter, it is proved as above.

The remark at the start of this section lets us extend the preceding result to any domain that can be enclosed in a sector of opening \(\frac{\pi}{\alpha}\), and so we have established the following theorem:

\emph{In the plane of the complex variable \(x\equiv re^{i\varphi}\), let \(T\) be any connected domain that can be enclosed in a sector of opening \(\frac{\pi}{\alpha}\), and let \(f(x)\) be a monogenic function that is regular inside this domain and has the following properties:}

1° \emph{The absolute value \(|f(x)|\) is single-valued in \(T\), and condition} (A) \emph{holds at every finite point on the boundary of \(T\).}

2° \emph{However small the positive number \(\varepsilon\) we choose, the product}
\[e^{-\varepsilon r^{\alpha}}f(x)\]
\emph{tends uniformly to zero inside \(T\) as \(r\) increases without bound.}

\emph{Under these conditions we have}
\[|f(x)|\leqq C\]
\emph{at every point inside the domain \(T\).}

\NFolio{LI08a}{388}\textbf{6.} A change of variable lets us put this theorem in various forms.

First put \(x'=\log x\). In the plane of the variable \(x'\), domain \Go{en-eq-75-2}{(2)} corresponds to a strip between two parallel lines a distance \(\frac{\pi}{\alpha}\) apart, and the following result is easy to deduce:

\emph{Let \(T\) be a connected domain contained in a strip of width \(\frac{\pi}{\alpha}\), and let \(f(x)\) be a monogenic function regular inside this domain, with an absolute value that is single-valued in \(T\) and satisfies condition} (A) \emph{on its boundary (at a finite distance). Suppose, moreover, that the product}
\[e^{-\varepsilon e^{\alpha r}}f(x),\]
\emph{however small the positive number \(\varepsilon\) may be, tends uniformly to zero in the domain in question as \(r\) increases without bound.}

\emph{Under these conditions we have \(|f(x)|\leqq C\) at every point inside \(T\).}

Now put
\[x'=Cx^{\beta+i},\]
where \(C\) and \(\beta\) are positive constants. This transformation takes domain \Go{en-eq-75-2}{(2)} to the part of the \(x'\)-plane lying between two logarithmic spirals, and in the same way we establish this other result:

\emph{Suppose that the monogenic function \(f(x)\) is regular and its absolute value single-valued in a connected domain \(T\) lying between the logarithmic spirals}
\[r=e^{(\varphi-\varphi_0)\cot\omega}\text{ and }r=e^{\left(\varphi-\varphi_0-\frac{\pi}{\alpha}\right)\cot\omega},\]
\emph{that it satisfies condition} (A) \emph{on the boundary of \(T\) (at a finite distance), and that inside this domain the product}
\[e^{-\varepsilon r^{\frac{\alpha}{\cos^2\omega}}}f(x)\]
\emph{tends uniformly to zero as \(r\) increases without bound, however small the positive number \(\varepsilon\) may be.}

\emph{Under these conditions we have \(|f(x)|\leqq C\) at every point inside the domain \(T\).}

\textbf{7.} We will briefly indicate one more generalization of the proposition established in Section 4.

Consider a sequence of curves \(S_1\), \(S_2\), \(\ldots\), \(S_{\nu}\), \(\ldots\), joining the two sides of sector \Go{en-eq-75-2}{(2)}, whose distances from the origin increase without bound. Let \(M_{\nu}\) denote the greatest value taken by the absolute value of the expression \(e^{-r^{k}}f(x)\) on the curve \(S_{\nu}\). We will assume that \emph{the curves \(S_{\nu}\) can be chosen so that} \NFolio{LI08a}{389}\[\lim_{\nu=\infty}M_{\nu}=0.\]

We will see that the proposition in question continues to hold if we replace condition 2° by this last condition, which is obviously more general.

Indeed, it follows from this condition that, however small the positive number \(\sigma\) we choose, the maximum absolute value \(\overline{M}_{\nu}\) of the product
\[e^{-\sigma x^{k'}}f(x)\quad (k<k'<\alpha)\]
on the curve \(S_{\nu}\) tends to zero as \(\nu\) increases without bound. So if we choose any point \(x\) in domain \Go{en-eq-75-2}{(2)}, we can choose \(\nu\) so that this point lies inside the curve \(S_{\nu}\) and at the same time \(\overline{M}_{\nu}<C\). By the principle recalled in Section 1, the absolute value of the product above is therefore less than \(C\) at the point in question, and since this holds however small \(\sigma\) may be, we do indeed have \(|f(x)|\leqq C\).

Taking into account the remark at the start of Section 5, we thus reach the following result:

\emph{Let \(f(x)\) be a monogenic function regular in a domain \(T\) as described in the theorem of Section 5, and suppose that its absolute value is single-valued in \(T\) and satisfies condition} (A) \emph{on its boundary except at the point at infinity.}

\emph{Under these conditions, two cases may occur:}

\emph{Either we have \(|f(x)|\leqq C\) at every point inside the domain \(T\).}

\emph{Or, if \(M(r)\) denotes the maximum of \(|f(x)|\) on the part of the circle \(|x|=r\) inside \(T\), the inequality}
\[M(r)>e^{r^{\alpha-\varepsilon}}\]
\emph{holds as soon as \(r\) exceeds a certain bound, however small we choose the positive number \(\varepsilon\).}

We could, moreover, replace the latter inequality by the following, which is more precise:
\[M(r)>e^{V(r)},\]
where \(V\) denotes an expression of the form\Fn{For brevity, we write
\[\log(\log x)=\log^{(2)}x, \log[\log^{(2)}x]=\log^{(3)}x, \ldots.\]
}
\[V(r)=\frac{r^{\alpha}}{\log r\cdot \log^{(2)}r\ldots\log^{(\nu-1)}r\cdot (\log^{(\nu)}r)^{1+\sigma}},\]
with \(\sigma\) a positive quantity and \(\nu\) any positive integer.

\NFolio{LI08a}{390}It even seems likely that in the second case there is always a positive constant \(\eta\) such that
\[M(r)>e^{\eta r^{\alpha}}\]
for sufficiently large \(r\). But it seems difficult to find a proof.

\textbf{8.} The results of Sections 4 and 5 allow us to sharpen the theorem established in Section 3 as follows:

\emph{Suppose that from a given point \(x_{\nu}\) of the set \(E\) we can draw two circular arcs with no point inside the domain \(T\), and let \(A_{\nu}\) be the angle between these arcs (on the side of the domain \(T\)).}

\emph{In that case we may, for the point \(x_{\nu}\) under consideration, replace condition 2° of Section 3 by one or the other of the following conditions:}

\emph{If \(A_{\nu}=\frac{\pi}{\alpha}(>0)\), we suppose that the product}
\[e^{-\frac{\varepsilon}{|x-x_{\nu}|^{\alpha}}}f(x),\]
\emph{however small the positive number \(\varepsilon\) we choose, tends uniformly to zero as \(x\) tends to \(x_{\nu}\) while remaining inside \(T\).}

\emph{If \(A_{\nu}=0\), it is enough to assume that the same condition holds for the product}
\[e^{-\varepsilon e^{\frac{\alpha}{|x-x_{\nu}|}}}f(x),\]
\emph{with the number \(\alpha\) this time equal to \(2\pi\) divided by the absolute value of the difference between the curvatures of the arcs in question.}

First, it follows from the theorem established in Section 2 that the result of Section 4 still holds if condition (A) fails at a countable number of points on the boundary of \(T\), provided that condition 2° of Section 3 holds at those same points.

Next we see that the result established in Section 5 admits a similar generalization.

Now it is obvious that, under either of the hypotheses considered above, the function \(f(x)\) stays finite near the points of the set \(E\) contained in a certain neighborhood \(c_{\nu}\) of the point \(x_{\nu}\), and that condition 2° of Section 3 therefore applies at each of these points. On the other hand, we readily see that there is a change of variable, \(x=\varphi(x')\), that gives a conformal representation of a certain neighborhood \(t_{\nu}\) of the point \(x_{\nu}\), taken inside \(c_{\nu}\), onto a region \(T_{\nu}\) contained in sector \Go{en-eq-75-2}{(2)}, and that the function \(\overline{f}(x')\) resulting from \(f(x)\) under this change is such that the product \NFolio{LI08a}{391}\[e^{-\varepsilon|x'|^{\alpha}}\overline{f}(x')\]
tends uniformly to zero as \(x'\) tends to infinity while remaining inside \(T_{\nu}\), however small \(\varepsilon\) may be. Using the theorem of Section 5, generalized as above, we can conclude that \(|\overline{f}(x')|\) stays below a finite bound in \(T_{\nu}\). The same is therefore true of \(|f(x)|\) in the region \(t_{\nu}\), so the function \(f(x)\) satisfies condition 2° of Section 3 at the point \(x_{\nu}\) as well.

The hypotheses made above thus reduce to those of Section 3.

\Head{\HeadMark{2-h126}{III. Some Properties of Monogenic Functions in the Neighborhood of a Singular Point}III. Some Properties of Monogenic Functions in the Neighborhood of a Singular Point.}
\textbf{9.} The propositions we have just proved lead to some new results on the asymptotic properties of a monogenic function near an isolated singular point. For ease of expression, we will suppose that the singular point we want to study has been sent to infinity by a change of variable. We will, moreover, deal only with singularities \emph{of finite order}, but from the results we are about to establish we could also draw certain consequences for other singular points, by using arguments of the kind set out in Section 6.

Let \(f(x)\), then, be a monogenic function of the complex variable \(x\equiv re^{i\varphi}\) satisfying the following conditions:

1° \emph{It is regular in the sector}
\[\EqKey{en-eq-129-4}a<\varphi<b \tag{4}\]
\emph{as soon as \(r\) exceeds a certain bound.}

2° \emph{Inside this sector, \(f(x)\) is of finite order \(\varrho\), so that however small the positive number \(\varepsilon\) we choose, the equality}
\[\limsup_{r=\infty}\frac{\log|f(re^{i\varphi})|}{r^{\varrho+\varepsilon}}=0\]
\emph{holds uniformly for values of \(\varphi\) in interval} \Go{en-eq-129-4}{(4)}, \emph{whereas this condition is not satisfied for any negative value of \(\varepsilon\)}\Fn{In other words, for every positive value of \(\varepsilon\), the inequality
\[|f(x)|<e^{r^{\varrho+\varepsilon}}\]
holds in sector \Go{en-eq-129-4}{(4)} as soon as \(r\) exceeds a certain bound, and the inequality
\[|f(x)|>e^{-r^{\varrho+\varepsilon}}\]
holds at least for infinitely many points \(x\) inside that sector and tending to infinity, whereas at least one of these conditions fails when \(\varepsilon\) is negative.}.

\NFolio{LI08a}{392}Let \(V(x)\) be another monogenic function with the following properties:

1° \emph{It is regular in the sector}
\[\EqKey{en-eq-132-5}-\omega<\varphi<\omega \tag{5}\]
\emph{as soon as \(r\) exceeds a certain bound, where \(\omega\) denotes the smaller of the quantities \(\frac{\pi}{2\varrho}\) and \(\frac{b-a}{2}\).}

2° \emph{It takes positive real values at positive real values of \(x\) exceeding a given bound.}

3° \emph{As \(r\) increases without bound, the ratio}
\[\frac{V(r)}{r^{\varrho+\varepsilon}}\]
\emph{tends to zero in the ordinary sense, while the ratio}
\[\frac{V(r)}{r^{\varrho-\varepsilon}}\]
\emph{has infinity as its upper limit, however small we choose the number \(\varepsilon\).}

4° \emph{As \(r\) tends to infinity, the expression}
\[\frac{V(re^{i\varphi})}{V(r)}\]
\emph{tends uniformly to \(e^{\varrho\varphi i}\) for the values of \(\varphi\) in interval} \Go{en-eq-132-5}{(5)}.

Every function of the following form, for example, has these properties:
\[\EqKey{en-eq-136-6}x^{\varrho}(\log x)^{\alpha_1}(\log\log x)^{\alpha_2}(\log\log\log x)^{\alpha_3}\ldots. \tag{6}\]

With this in place, we will study the real function \(h(\varphi)\) of the real variable \(\varphi\) defined by the asymptotic equality\Fn{If \(h(\varphi)\) takes a finite value for a given value of \(\varphi\), this definition tells us that, however small the positive number \(\varepsilon\) we choose,
\[|f(re^{i\varphi})|<e^{[h(\varphi)+\varepsilon]V(r)}\]
as soon as \(r\) exceeds a certain bound. On the other hand, the inequality
\[|f(re^{i\varphi})|>e^{[h(\varphi)-\varepsilon]V(r)}\]
will hold at least for infinitely many values \(r\) tending to infinity.}
\[\EqKey{en-eq-137-7}h(\varphi)=\limsup_{r=\infty}\frac{\log|f(re^{i\varphi})|}{V(r)}. \tag{7}\]
This function is defined on interval \Go{en-eq-129-4}{(4)}, but its possible values include \(+\infty\) and \(-\infty\).

\NFolio{LI08a}{393}We will study the function \(h(\varphi)\) in full when \(\varrho\) is positive, and then add a few words in Section 18 about the case \(\varrho=0\).

When \(\varrho>0\), the characteristic property of the function \(h(\varphi)\) is most easily proved by comparing it with an auxiliary function of the form\Fn{In what follows, it is convenient to picture the functions \(H(\varphi)\) and \(h(\varphi)\) as curves, taking \(\varphi\) as the abscissa. The first of these functions then corresponds to a sinusoid of period \(\frac{2\pi}{\varrho}\), oscillating about the horizontal axis. \NPar With this picture, the properties of the function \(h(\varphi)\) proved in Sections 13--17 become almost intuitive once we have grasped the geometric meaning of the propositions established in Section 12.}
\[\EqKey{en-eq-139-8}H(\varphi)=A\cos\varrho\varphi+B\sin\varrho\varphi, \tag{8}\]
depending linearly on the two parameters \(A\) and \(B\). The function \(H(\varphi)\) is completely determined if we impose the conditions
\[\EqKey{en-eq-139-9}H(\varphi_1)=h_1,\quad H(\varphi_2)=h_2, \tag{9}\]
where \(h_1\) and \(h_2\) denote finite real quantities and \(\varphi_1\), \(\varphi_2\) are any angles whose difference is not an exact multiple of \(\frac{\pi}{\varrho}\). Indeed, from these conditions we find at once that
\[\begin{aligned} A\sin\varrho(\varphi_2-\varphi_1)&=h_1\sin\varrho\varphi_2-h_2\sin\varrho\varphi_1,\\ B\sin\varrho(\varphi_2-\varphi_1)&=-h_1\cos\varrho\varphi_2+h_2\cos\varrho\varphi_1. \end{aligned}\]

We see that \(A\) and \(B\) are continuous functions of \(h_1\), \(h_2\), \(\varphi_1\), \(\varphi_2\) as long as \(\varphi_1\) and \(\varphi_2\) satisfy the inequality
\[0<|\varphi_1-\varphi_2|<\frac{\pi}{\varrho}.\]
If \(|\varphi_1-\varphi_2|=\frac{\pi}{\varrho}\), conditions \Go{en-eq-139-9}{(9)} are compatible only if \(h_1+h_2=0\). In this case they reduce to a single condition, and infinitely many functions \(H(\varphi)\) satisfy them.

\textbf{10.} After these preliminaries, we will establish the following fundamental theorem:

\emph{Let \(f(x)\) and \(V(x)\) be two monogenic functions as described in Section 9, and suppose in addition that the inequalities}
\[\EqKey{en-eq-142-10}\frac{\log|f(re^{i\varphi_1})|}{V(r)}<h_1+\varepsilon,\quad \frac{\log|f(re^{i\varphi_2})|}{V(r)}<h_2+\varepsilon \tag{10}\]
\emph{hold as soon as \(r\) exceeds a certain bound, with \(\varepsilon\) a positive number that we} \NFolio{LI08a}{394}\emph{may choose arbitrarily small, \(h_1\) and \(h_2\) any finite quantities, and \(\varphi_1\), \(\varphi_2\) values of \(\varphi\) lying in interval} \Go{en-eq-129-4}{(4)} \emph{and satisfying the condition}
\[|\varphi_1-\varphi_2|<\frac{\pi}{\varrho}.\]

\emph{Under these conditions, if \(H_{1,2}(\varphi)\) denotes the function} \Go{en-eq-139-8}{(8)} \emph{uniquely determined by the conditions}
\[H_{1,2}(\varphi_1)=h_1,\quad H_{1,2}(\varphi_2)=h_2,\]
\emph{we necessarily have, however small \(\varepsilon\) may be,}
\[\EqKey{en-eq-143-11}\frac{\log|f(re^{i\varphi})|}{V(r)}<H_{1,2}(\varphi)+\varepsilon \tag{11}\]
\emph{as soon as \(\varphi\) satisfies the inequalities}
\[\varphi_1\leqq\varphi\leqq\varphi_2\]
\emph{and \(r\) exceeds a certain finite bound independent of \(\varphi\).}

For the proof, we first form the function \(H_{1,2}^{(\sigma)}(\varphi)\) of the form \Go{en-eq-139-8}{(8)} satisfying the conditions
\[\EqKey{en-eq-144-12}H_{1,2}^{(\sigma)}(\varphi_1)=h_1+\sigma,\quad H_{1,2}^{(\sigma)}(\varphi_2)=h_2+\sigma, \tag{12}\]
where \(\sigma\) denotes an arbitrary positive quantity. We write this function in the form
\[H_{1,2}^{(\sigma)}(\varphi)=A^{(\sigma)}\cos\varrho(\varphi-\varphi_0)+B^{(\sigma)}\sin\varrho(\varphi-\varphi_0),\]
setting
\[\varphi_0=\frac{\varphi_1+\varphi_2}{2}.\]
We then form the expression
\[K(x)=e^{-(A^{(\sigma)}-iB^{(\sigma)})V(xe^{-i\varphi_0})}.\]

This expression obviously defines a regular function for \(\varphi_1\leqq\varphi\leqq\varphi_2\) and for sufficiently large values of \(r\). On the other hand, by the properties of \(V(x)\), we have
\[|K(x)|=e^{-[H_{1,2}^{(\sigma)}(\varphi)+\varepsilon(r, \varphi)]V(r)},\]
where \(\varepsilon(r, \varphi)\) tends uniformly to zero for \(\varphi_1\leqq\varphi\leqq\varphi_2\) as \(r\) increases without bound. It follows from \Go{en-eq-142-10}{(10)} and \Go{en-eq-144-12}{(12)} that the absolute value of the product
\[F(x)=K(x)\cdot f(x)\]
stays below the expression
\[e^{-V(r)[\sigma-\varepsilon+\varepsilon(r, \varphi)]}\]
\NFolio{LI08a}{395}for \(\varphi=\varphi_1\) and for \(\varphi=\varphi_2\) as soon as \(r\) exceeds a certain bound, however small \(\varepsilon\) may be.

Thus the absolute value of \(F(x)\) will stay below a certain constant \(C\) on the whole boundary of the domain
\[\varphi_1\leqq\varphi\leqq\varphi_2,\quad r\geqq R\]
if \(R\) is chosen sufficiently large. Since \(F(x)\) is of order at most \(\varrho\) in this domain, while the domain is contained in a sector of opening less than \(\frac{\pi}{\varrho}\), it follows from Sections 4 and 5 that we have \(|F(x)|<C\), or equivalently
\[|f(x)|<Ce^{[H_{1,2}^{(\sigma)}(\varphi)+\varepsilon(r, \varphi)]V(r)},\]
at every point inside the domain in question.

Noting that \(H_{1,2}^{(\sigma)}(\varphi)\) converges uniformly to \(H_{1,2}(\varphi)\) as \(\sigma\) tends to zero, we conclude that inequality \Go{en-eq-143-11}{(11)} does hold for \(\varphi_1\leqq\varphi\leqq\varphi_2\) as soon as \(r\) is sufficiently large. Q. E. D.

\textbf{11.} Before going on to the consequences we can draw from this fundamental theorem for the study of the function \(h(\varphi)\), we will deduce a result that we will need later.

\emph{If, on an interval \(a'\leqq\varphi\leqq b'\) lying entirely inside interval} \Go{en-eq-129-4}{(4)}, \emph{we always have}
\[h(\varphi)\leqq A,\]
\emph{with \(A\) a constant, then necessarily, however small \(\varepsilon\) may be,}
\[\EqKey{en-eq-149-13}|f(x)|<e^{(A+\varepsilon)V(r)} \tag{13}\]
\emph{as soon as \(\varphi\) satisfies the inequalities}
\[a'\leqq\varphi\leqq b'\]
\emph{and \(r\) exceeds a certain finite bound independent of \(\varphi\).}

Indeed, divide the interval in question into finitely many subintervals, each of length at most \(\frac{2}{\varrho}\operatorname{arc\,cos}\frac{A}{A+\frac{1}{2}\varepsilon}\). Let \(\varphi_1\) and \(\varphi_2\) be the endpoints of such an interval. Setting \(h_1=h_2=A\), we find
\[H_{1,2}(\varphi)=\frac{A\cos\varrho\left(\varphi-\frac{\varphi_1+\varphi_2}{2}\right)}{\cos\varrho\frac{\varphi_2-\varphi_1}{2}},\]
\NFolio{LI08a}{396}and consequently we have
\[H_{1,2}(\varphi)\leqq A+\frac{\varepsilon}{2}.\]

The theorem of Section 10 thus lets us conclude that we will have
\[|f(x)|<e^{(A+\varepsilon)V(r)}\]
for \(\varphi_1\leqq\varphi\leqq\varphi_2\) as soon as \(r\) exceeds a certain finite bound. In this way we find a bound for each of the intervals into which the interval \(a'\leqq\varphi\leqq b'\) was divided. As soon as \(r\) exceeds the largest of these bounds, inequality \Go{en-eq-149-13}{(13)} will hold throughout the interval \(a'\leqq\varphi\leqq b'\).

We have tacitly taken the constant \(A\) to be positive above; if it is negative or zero, the proof is simpler.

\textbf{12.} The theorem of Section 10 leads directly to the following fundamental property of the function \(h(\varphi)\) defined by equality \Go{en-eq-137-7}{(7)}:

\emph{Suppose that for two values \(\varphi_1\) and \(\varphi_2\) of \(\varphi\) lying in interval} \Go{en-eq-129-4}{(4)} \emph{and such that \(|\varphi_1-\varphi_2|<\frac{\pi}{\varrho}\), we have}
\[h(\varphi_1)\leqq H(\varphi_1),\quad h(\varphi_2)\leqq H(\varphi_2),\]
\emph{where \(H(\varphi)\) denotes a given function of the form} \Go{en-eq-139-8}{(8)}; \emph{we then also have}
\[h(\varphi)\leqq H(\varphi)\]
\emph{for every value of \(\varphi\) between \(\varphi_1\) and \(\varphi_2\).}

A simple argument gives us this further property of \(h(\varphi)\):

\emph{Let \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) be three values of \(\varphi\) such that \(|\varphi_3-\varphi_1|<\frac{\pi}{\varrho}\) and \(\varphi_2\) lies between \(\varphi_1\) and \(\varphi_3\). If}
\[h(\varphi_1)\leqq H(\varphi_1),\quad h(\varphi_2)\geqq H(\varphi_2),\]
\emph{then necessarily}
\[h(\varphi_3)\geqq H(\varphi_3).\]

Indeed, if this were not so, we could choose the positive quantity \(\sigma\) so that \(h(\varphi_3)\leqq H(\varphi_3)-\sigma\). By putting
\[\overline{H}(\varphi)=H(\varphi)-\sigma\frac{\sin\varrho(\varphi-\varphi_1)}{\sin\varrho(\varphi_3-\varphi_1)},\]
which is still a function of the form \Go{en-eq-139-8}{(8)}, we would then have \NFolio{LI08a}{397}\[\overline{H}(\varphi_1)=H(\varphi_1),\quad \overline{H}(\varphi_2)<H(\varphi_2),\quad \overline{H}(\varphi_3)=H(\varphi_3)-\sigma,\]
hence
\[h(\varphi_1)\leqq\overline{H}(\varphi_1),\quad h(\varphi_3)\leqq\overline{H}(\varphi_3).\]

By the theorem of Section 10 it would follow that \(h(\varphi_2)\leqq\overline{H}(\varphi_2)\), and therefore
\[h(\varphi_2)<H(\varphi_2),\]
contrary to the hypothesis.

By applying the preceding proposition twice in succession, we reach the following result, which is in one respect more general:

\emph{Given two values \(\varphi_1\) and \(\varphi_2\) of \(\varphi\) such that}
\[|\varphi_1-\varphi_2|<\frac{\pi}{\varrho},\]
\emph{suppose that \(h(\varphi_2)\) is finite and that}
\[h(\varphi_1)\leqq H(\varphi_1),\quad h(\varphi_2)=H(\varphi_2),\]
\emph{where \(H(\varphi)\) denotes a given function of the form} \Go{en-eq-139-8}{(8)}; \emph{we necessarily have}
\[h(\varphi)\geqq H(\varphi)\]
\emph{as long as \(|\varphi-\varphi_2|<\frac{\pi}{\varrho}\) and \(\varphi-\varphi_2\) and \(\varphi_1-\varphi_2\) have opposite signs.}

Suppose, for example, that \(\varphi_1<\varphi_2\), and choose a value \(\varphi_3\) such that \(\varphi_2<\varphi_3<\varphi_1+\frac{\pi}{\varrho}\). A first application of the proposition above will give us
\[h(\varphi)\geqq H(\varphi)\text{ for }\varphi_2\leqq\varphi\leqq\varphi_3.\]

Then, starting from the relations
\[h(\varphi_2)=H(\varphi_2),\quad h(\varphi_3)\geqq H(\varphi_3)\]
and applying the same proposition once more, we find
\[h(\varphi)\geqq H(\varphi)\text{ for }\varphi_3\leqq\varphi<\varphi_2+\frac{\pi}{\varrho}.\]

Thus the inequality \(h(\varphi)\geqq H(\varphi)\) still holds for \(\varphi_2\leqq\varphi<\varphi_2+\frac{\pi}{\varrho}\). Q. E. D.

\textbf{13.} By tightening the hypotheses a little, we will now prove this rather precise result:

\emph{Suppose that}
\[h(\varphi_1)\leqq h_1,\quad h(\varphi_2)=h_2,\quad h(\varphi_3)\leqq h_3,\]
\NFolio{LI08a}{398}\emph{where \(h_1\), \(h_2\), \(h_3\) denote any finite quantities and \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) are values of \(\varphi\) lying in interval} \Go{en-eq-129-4}{(4)} \emph{and satisfying the inequalities}
\[\varphi_1<\varphi_2<\varphi_3,\quad \varphi_2-\varphi_1<\frac{\pi}{\varrho},\quad \varphi_3-\varphi_2<\frac{\pi}{\varrho}.\]

\emph{Under these conditions, the function \(h(\varphi)\) remains finite and continuous for \(\varphi_1<\varphi<\varphi_3\) and, moreover, the ratio}
\[\EqKey{en-eq-166-14}\frac{h(\varphi+\delta)-h(\varphi)}{\delta} \tag{14}\]
\emph{stays within finite bounds as \(\delta\) tends to zero.}

Indeed, let \(H_{1,2}(\varphi)\) denote the function \Go{en-eq-139-8}{(8)} taking the value \(h_1\) at \(\varphi=\varphi_1\) and the value \(h_2\) at \(\varphi=\varphi_2\), and likewise let \(H_{2,3}(\varphi)\) denote the function of the same form taking the value \(h_2\) at \(\varphi=\varphi_2\) and the value \(h_3\) at \(\varphi=\varphi_3\). By the properties proved in Section 12, we have
\[\begin{aligned} &\text{for }\varphi_1\leqq\varphi\leqq\varphi_2:\quad H_{2,3}(\varphi)\leqq h(\varphi)\leqq H_{1,2}(\varphi),\\ &\text{for }\varphi_2\leqq\varphi\leqq\varphi_3:\quad H_{1,2}(\varphi)\leqq h(\varphi)\leqq H_{2,3}(\varphi). \end{aligned}\]

These inequalities show first that the function \(h(\varphi)\) remains finite between \(\varphi_1\) and \(\varphi_3\). On the other hand, if we note that
\[H_{1,2}(\varphi_2)=H_{2,3}(\varphi_2)=h(\varphi_2),\]
we conclude that
\[\frac{H_{1,2}(\varphi)-H_{1,2}(\varphi_2)}{\varphi-\varphi_2}\leqq\frac{h(\varphi)-h(\varphi_2)}{\varphi-\varphi_2}\leqq\frac{H_{2,3}(\varphi)-H_{2,3}(\varphi_2)}{\varphi-\varphi_2}\]
for the values of \(\varphi\) between \(\varphi_1\) and \(\varphi_3\). We see, then, that the function \(h(\varphi)\) is continuous and that the ratio \Go{en-eq-166-14}{(14)} stays within finite bounds at the value \(\varphi_2\) of \(\varphi\). To extend these conclusions to any other value \(\varphi_2'\) between \(\varphi_1\) and \(\varphi_3\), we need only choose two values \(\varphi_1'\) and \(\varphi_3'\) in this interval such that
\[\varphi_1'<\varphi_2'<\varphi_3',\quad \varphi_2'-\varphi_1'<\frac{\pi}{\varrho},\quad \varphi_3'-\varphi_2'<\frac{\pi}{\varrho}\]
and repeat the argument above, replacing only \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) by \(\varphi_1'\), \(\varphi_2'\), \(\varphi_3'\) and \(h_1\), \(h_2\), \(h_3\) by the quantities
\[h_1'=h(\varphi_1'),\quad h_2'=h(\varphi_2'),\quad h_3'=h(\varphi_3').\]

\textbf{14.} Assuming from now on that the function \(h(\varphi)\) is finite on interval \Go{en-eq-129-4}{(4)}, we will deduce a few more characteristic properties of this function.

\NFolio{LI08a}{399}Since the function \(h(\varphi)\) is finite, it is necessarily continuous as well, as we have just seen. If it is positive at a given value of \(\varphi\), it will therefore remain positive throughout some interval bounded by values of \(\varphi\) at which the function vanishes (or by one or both of the values \(a\) and \(b\)), and the values of \(\varphi\) for which \(h(\varphi)\) is negative will belong to intervals bounded in the same way.

We can prove several interesting properties of these intervals on which \(h(\varphi)\) keeps a fixed sign.

\emph{An interval on which the function \(h(\varphi)\) is negative is bordered on both sides by intervals on which it is positive, unless it ends at one of the points \(a\) and \(b\).}

Let \(\varphi_0\) be a value of \(\varphi\) between \(a\) and \(b\) at which \(h(\varphi)\) vanishes and which bounds an interval on which \(h(\varphi)<0\). In this interval choose a value \(\varphi_1\) such that \(|\varphi_1-\varphi_0|<\frac{\pi}{\varrho}\), and construct the function \(H_{0,1}(\varphi)\) of the form \Go{en-eq-139-8}{(8)} that satisfies the conditions
\[H_{0,1}(\varphi_0)=h(\varphi_0)=0,\quad H_{0,1}(\varphi_1)=h(\varphi_1)<0.\]

This function can obviously be written in the form
\[H_{0,1}(\varphi)=C\sin\varrho(\varphi-\varphi_0),\]
where \(C\) is a constant. Since \(H_{0,1}(\varphi_1)<0\), we conclude at once that \(H_{0,1}(\varphi)>0\) for values of \(\varphi\) such that \(|\varphi-\varphi_0|<\frac{\pi}{\varrho}\) and \(\varphi-\varphi_0\) and \(\varphi_1-\varphi_0\) have opposite signs.

Now the last proposition of section 12 tells us that for these values of \(\varphi\), provided we stay within the interval \Go{en-eq-129-4}{(4)}, we have \(h(\varphi)\geqq H_{0,1}(\varphi)\) and hence \(h(\varphi)>0\). Thus the interval under consideration, on which \(h(\varphi)<0\), adjoins at \(\varphi_0\) an interval on which \(h(\varphi)>0\), as we wished to prove. But our argument has at the same time given us the following new property of the function \(h(\varphi)\).

\emph{Every interval on which \(h(\varphi)\) is positive and which is bounded by values of \(\varphi\) at which \(h(\varphi)\) vanishes has length greater than or equal to \(\frac{\pi}{\varrho}\).}

The intervals on which \(h(\varphi)\) is positive will therefore necessarily be finite in number if the given interval \Go{en-eq-129-4}{(4)} is finite. The same will obviously be true of the intervals on which \(h(\varphi)\) is negative, and also of those on which \(h(\varphi)\) is constantly zero, since any one of these intervals, if it does not end at one of the points \(a\) and \(b\), is bordered on both sides by intervals on which \(h(\varphi)\) is positive. Thus:

\NFolio{LI08a}{400}\emph{If the interval} \Go{en-eq-129-4}{(4)} \emph{is finite, it can be divided into a finite number of subintervals on each of which the function \(h(\varphi)\) either keeps a fixed sign or is identically zero.}

Finally, we will prove the following proposition:

\emph{The length of an interval on which \(h(\varphi)\) is negative cannot be greater than \(\frac{\pi}{\varrho}\).}

If it were otherwise, we could indeed find a value \(\varphi_0\) such that \(h(\varphi)\) would be negative at each of the three values \(\varphi_0-\frac{\pi}{2\varrho}\), \(\varphi_0\), \(\varphi_0+\frac{\pi}{2\varrho}\). Let \(C\) be a constant less than \(h(\varphi_0)\) and set
\[H(\varphi)=C\cos\varrho(\varphi-\varphi_0),\]
which is a function of the form \Go{en-eq-139-8}{(8)} vanishing at \(\varphi=\varphi_0-\frac{\pi}{2\varrho}\) and at \(\varphi=\varphi_0+\frac{\pi}{2\varrho}\). If we then chose the positive number \(\delta\) small enough, the continuity of the functions \(h(\varphi)\) and \(H(\varphi)\) would give \(h(\varphi)<H(\varphi)\) at both \(\varphi_0-\frac{\pi}{2\varrho}+\delta\) and \(\varphi_0+\frac{\pi}{2\varrho}-\delta\), whose difference is less than \(\frac{\pi}{\varrho}\), while \(h(\varphi)>H(\varphi)\) at the intermediate value \(\varphi_0\). This would contradict the result proved in section 12.

\textbf{15.} There are several ways to find an upper bound for the absolute value of \(h(\varphi)\) on an interval where this function is negative. The simplest theorem we can prove along these lines is the following:

\emph{If \(h(\varphi_0)=0\), then}
\[h(\varphi_0+x)+h(\varphi_0-x)\geqq 0\]
\emph{as long as \(0<x<\frac{\pi}{\varrho}\)} [\emph{provided we stay within the interval} \Go{en-eq-129-4}{(4)}].

Indeed, let us determine the function \Go{en-eq-139-8}{(8)} by the conditions
\[H(\varphi_0)=h(\varphi_0)=0,\quad H(\varphi_0+x)=h(\varphi_0+x),\]
where \(x\) lies between \(0\) and \(\frac{\pi}{\varrho}\). By section 12 we have
\[h(\varphi)\geqq H(\varphi)\text{ for }\varphi_0-\frac{\pi}{\varrho}<\varphi<\varphi_0.\]
Taking \(\varphi=\varphi_0-x\) and noting that
\[H(\varphi_0-x)=-H(\varphi_0+x)=-h(\varphi_0+x),\]
we get the required inequality.

Let us note the following conclusion, which this inequality gives at once:

\NFolio{LI08a}{401}\emph{If an interval on which \(h(\varphi)<0\) is bordered on both sides by intervals on which \(h(\varphi)>0\) and at whose endpoints \(h(\varphi)=0\), the absolute value of the minimum of \(h(\varphi)\) on the first interval is at most equal to the maximum of the function on one of the neighboring intervals.}

The theorem proved above is, in fact, only a special case of the following theorem, which expresses the most general property of the function \(h(\varphi)\) in a rather elegant form:

\emph{If \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) are any three values of \(\varphi\) in an interval where the function \(h(\varphi)\) remains finite, and if they satisfy the conditions}
\[\varphi_1<\varphi_2<\varphi_3,\quad \varphi_2-\varphi_1<\frac{\pi}{\varrho},\quad \varphi_3-\varphi_2<\frac{\pi}{\varrho},\]
\emph{then}
\[h(\varphi_1)\sin\varrho(\varphi_3-\varphi_2)+h(\varphi_2)\sin\varrho(\varphi_1-\varphi_3)+h(\varphi_3)\sin\varrho(\varphi_2-\varphi_1)\geqq 0.\]

Indeed, every function \(H(\varphi)\) satisfies the identity
\[H(\varphi_1)\sin\varrho(\varphi_3-\varphi_2)+H(\varphi_2)\sin\varrho(\varphi_1-\varphi_3)+H(\varphi_3)\sin\varrho(\varphi_2-\varphi_1)=0.\]
If we choose \(H(\varphi)\) so that
\[H(\varphi_1)=h(\varphi_1),\quad H(\varphi_2)=h(\varphi_2),\]
and note that in this case, by section 12,
\[h(\varphi_3)\geqq H(\varphi_3),\]
we get precisely the inequality above.

\textbf{16.} Let us return once more to the fundamental property of the function \(h(\varphi)\) proved in section 12. If, in the last form we gave this property, we let \(\varphi_1\) and \(\varphi_2\) tend to the same value \(\varphi_0\), we get in the limit the following new result, for which we propose to give a direct and rigorous proof here.

\emph{If the function \(h(\varphi)\) has a maximum or a minimum at \(\varphi=\varphi_0\), or, more generally, if the function is stationary at this value of \(\varphi\), so that the difference \(h(\varphi)-h(\varphi_0)\) does not change sign as \(\varphi\) varies in some neighborhood of \(\varphi_0\), and if \(H_{0,0}(\varphi)\) denotes the function} \Go{en-eq-139-8}{(8)} \emph{that equals \(h(\varphi_0)\) and has zero derivative at \(\varphi=\varphi_0\), a function that can obviously be written in the form}
\[H_{0,0}(\varphi)=h(\varphi_0)\cos\varrho(\varphi-\varphi_0),\]
\emph{then \(h(\varphi)\geqq H_{0,0}(\varphi)\) for \(\varphi_0-\frac{\pi}{\varrho}<\varphi<\varphi_0+\frac{\pi}{\varrho}\), provided we stay within the interval} \Go{en-eq-129-4}{(4)}.

\NFolio{LI08a}{402}Suppose, indeed, that \(h(\varphi_1)<H_{0,0}(\varphi_1)\) for some value \(\varphi_1\) between the indicated limits and, to be definite, let us suppose, for example, that \(\varphi_0-\frac{\pi}{\varrho}<\varphi_1<\varphi_0\). If we construct the function \(H_{0,1}(\varphi)\) of the form \Go{en-eq-139-8}{(8)} that equals \(h(\varphi)\) at \(\varphi=\varphi_0\) and at \(\varphi=\varphi_1\), the difference
\[H_{0,1}(\varphi)-H_{0,0}(\varphi)\equiv\text{Const. }\sin\varrho(\varphi-\varphi_0),\]
being negative at \(\varphi=\varphi_1\), must have a positive derivative at \(\varphi=\varphi_0\). Since \(H'_{0,0}(\varphi_0)=0\), it follows that \(H'_{0,1}(\varphi_0)>0\). Thus, by choosing the positive number \(\delta\) small enough, we have
\[H_{0,1}(\varphi_0-\delta)<H_{0,1}(\varphi_0)<H_{0,1}(\varphi_0+\delta).\]
But \(H_{0,1}(\varphi_0)=h(\varphi_0)\), and we also have, by section 12,
\[h(\varphi_0-\delta)\leqq H_{0,1}(\varphi_0-\delta),\quad h(\varphi_0+\delta)\geqq H_{0,1}(\varphi_0+\delta).\]
So we must have
\[h(\varphi_0-\delta)<h(\varphi_0)<h(\varphi_0+\delta),\]
contrary to the hypothesis.

We can draw several consequences from this theorem, and we will mention the following here:

\emph{If the function \(h(\varphi)\) is stationary at a certain value \(\varphi_0\) of \(\varphi\) in an interval on which it is positive, that value divides the interval into two parts, each of length greater than or equal to \(\frac{\pi}{2\varrho}\).}

\emph{In an interval on which \(h(\varphi)\) is negative, there can be only one value \(\varphi=\varphi_0\) at which this function is stationary. This value \(\varphi_0\) corresponds to a strict minimum of the function \(h(\varphi)\) and divides the interval in question into two parts, neither of length greater than \(\frac{\pi}{2\varrho}\).}

In both cases we assume that the interval under consideration is not bounded by either of the points \(a\) and \(b\).

\textbf{17.} The theorems we have just proved about the function \(h(\varphi)\) can all be taken further in a certain direction. We begin with this general proposition:

\emph{If the equality}
\[h(\varphi)=H(\varphi),\]
\NFolio{LI08a}{403}\emph{where \(H(\varphi)\) denotes a fixed function of the form} \Go{en-eq-139-8}{(8)}, \emph{holds for three values \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) of \(\varphi\) such that}
\[\varphi_1<\varphi_2<\varphi_3,\quad \varphi_2-\varphi_1<\frac{\pi}{\varrho},\quad \varphi_3-\varphi_2<\frac{\pi}{\varrho},\]
\emph{it still holds for every value of \(\varphi\) between \(\varphi_1\) and \(\varphi_3\).}

This proposition follows immediately from section 13 once we note that the functions denoted by \(H_{1,2}(\varphi)\) and \(H_{2,3}(\varphi)\) both now coincide with \(H(\varphi)\).

The following can be proved in the same way:

\emph{If an interval on which \(h(\varphi)\) is positive is bounded by values of \(\varphi\) for which \(h(\varphi)=0\), and if its length is exactly \(\frac{\pi}{\varrho}\), then the function \(h(\varphi)\) reduces on that interval to a function of the form} \Go{en-eq-139-8}{(8)}.

\emph{If an interval on which \(h(\varphi)\) is negative has length exactly \(\frac{\pi}{\varrho}\), then \(h(\varphi)\) coincides there with a function of the form} \Go{en-eq-139-8}{(8)}.

\emph{If \(h(\varphi)\) is stationary at \(\varphi=\varphi_0\), and if the equality}
\[h(\varphi)=H_{0,0}(\varphi)\equiv h(\varphi_0)\cos\varrho(\varphi-\varphi_0)\]
\emph{holds for a value \(\varphi_1\) such that \(|\varphi_1-\varphi_0|<\frac{\pi}{\varrho}\), it also holds for every value of \(\varphi\) between \(\varphi_0\) and \(\varphi_1\).}

\emph{In particular, if \(h(\varphi)\) is stationary at \(\varphi=\varphi_0\) and vanishes at one of the values \(\varphi_0\pm\frac{\pi}{2\varrho}\), the equality above holds throughout the interval between \(\varphi_0\) and that value.}

The proofs of these properties are too easy to find for us to need to dwell on them.

\textbf{18.} Until now we have always assumed \(\varrho>0\). In the case \(\varrho=0\) we have, under the assumptions made in section 9,
\[V(re^{i\varphi})=V(r)[1+\varepsilon(r, \varphi)],\]
where \(\varepsilon(r, \varphi)\) tends uniformly to zero for \(a<\varphi<b\) as \(r\) increases without bound. It follows that the function we denoted by \(H(\varphi)\) now reduces to a constant. Apart from this difference, the argument given in section 10 is still valid and leads to this general property of the function \(h(\varphi)\):

\NFolio{LI08a}{404}\emph{If \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) are any values of \(\varphi\) taken in order in the interval \Go{en-eq-129-4}{(4)}, we cannot have both}
\[h(\varphi_2)>h(\varphi_1)\text{ and }h(\varphi_2)>h(\varphi_3).\]

Obviously, these inequalities do not allow us to conclude that the function \(h(\varphi)\) is continuous.

We get more precise results if we suppose that the function \(V(x)\) is of the form \Go{en-eq-136-6}{(6)} on page 392. Indeed, it is easy to see that in this case the real part of the expression
\[i\log x\cdot V(x)\]
is of the form
\[-(\alpha_1+1)\varphi V(r)[1+\varepsilon(r, \varphi)],\]
where \(\varepsilon(r, \varphi)\) has the same property as above. If, in the proof given in section 10, we replace the expression \(K(x)\) by the following one,
\[e^{-[A'+iB'\log(xe^{-i\varphi_0})]V(xe^{-i\varphi_0})},\]
we recover our fundamental theorem, with the difference that the function \(H(\varphi)\) now has the form
\[A+B\varphi,\]
where \(A\) and \(B\), like \(A'\) and \(B'\), are real constants. It follows that the function \(h(\varphi)\) has the properties proved in sections 12 and 13 and, in particular, that it is continuous on every interval where it remains finite.

\textbf{19.} To conclude, we will apply the preceding results to the case where \emph{the function \(f(x)\) is single-valued and regular in some neighborhood of the point at infinity.} We will assume further that, for every positive value of \(\varepsilon\), the inequality
\[\EqKey{en-eq-210-15}|f(x)|<e^{(A+\varepsilon)V(r)} \tag{15}\]
holds once \(r\) exceeds a certain bound, and that the inequality
\[\EqKey{en-eq-210-16}|f(x)|>e^{(A-\varepsilon)V(r)} \tag{16}\]
holds at least at infinitely many points \(x\) whose absolute values increase without bound. Here \(A\) denotes a \emph{positive} or \emph{zero} constant (if this constant were negative, the function \(f(x)\) would necessarily be regular at infinity), and \(V\) denotes a monogenic function with the properties listed in section 9 for values of \(\varphi\) between the limits
\[-\omega<\varphi<\omega,\]
where \(\omega\) is the smaller of the quantities \(\frac{\pi}{2\varrho}\) and \(\pi\).

\NFolio{LI08a}{405}First, it is obvious that under these conditions the function \(h(\varphi)\) has period \(2\pi\) and cannot exceed the value \(A\) for any value of \(\varphi\). But it can take values that fall short of \(A\) by as little as we like. Indeed, we proved in section 11 that the inequality \(h(\varphi)\leqq A'\), where \(A'\) denotes a constant less than \(A\), would imply that the inequality
\[|f(x)|<e^{(A'+\varepsilon)V(r)}\]
holds for all values of \(\varphi\) once \(r\) exceeds a certain bound, where \(\varepsilon\) is an arbitrarily small positive quantity. Now this conclusion contradicts condition \Go{en-eq-210-16}{(16)}.

Now let \(\varphi_1\) be any value for which \(h(\varphi)\) is finite. Since we always have \(h(\varphi)\leqq A\), the theorem of section 13 tells us that \(h(\varphi)\) certainly remains finite and continuous on the interval from \(\varphi_1-\omega\) to \(\varphi_1+\omega\). If \(\varphi_2\) is any value between these bounds, the same conclusion obviously applies to the interval from \(\varphi_2-\omega\) to \(\varphi_2+\omega\), and by continuing in this way we find that the function \(h(\varphi)\) is finite and continuous for all values of \(\varphi\).

Since the function \(h(\varphi)\) is continuous, it must have a maximum value, which by what precedes can only be the value \(A\).

Finally, the result proved in section 15 lets us assert that \(h(\varphi)\) cannot be less than \(-A\) for any value of \(\varphi\).

We have thus proved the following theorem, in which we assume \(\varrho>0\):

\emph{Under the conditions stated above, the function \(h(\varphi)\) is finite and continuous and has the properties proved in sections 11--16 for all values of \(\varphi\). Moreover, we always have}
\[-A\leqq h(\varphi)\leqq A,\]
\emph{with the value \(A\) attained for at least one value of the variable \(\varphi\).}

When \(A\) is positive, let \(\varphi_0\) be a value of \(\varphi\) at which \(h(\varphi)\) equals \(A\). By section 16 we have
\[h(\varphi)\geqq A\cos\varrho(\varphi-\varphi_0)\text{ for }|\varphi-\varphi_0|\leqq 2\omega,\]
which gives the following conclusions:

\emph{If \(\varrho<\frac{1}{2}\), the function \(h(\varphi)\) is always positive, and its minimum value is not less than \(A\cos\varrho\pi\).}

\emph{If \(\frac{1}{2}<\varrho<1\), the function \(h(\varphi)\) can take negative values, but it does not fall below the bound \(A\cos\varrho\pi\), which is greater than \(-A\).}

Finally, we will prove this proposition:

\NFolio{LI08a}{406}\emph{In the case \(\varrho=0\), the function \(h(\varphi)\) has the constant value \(A\) for all values of \(\varphi\).}

Suppose, indeed, that \(h(\varphi_1)\leqq A'\), with \(A'\) less than \(A\). Applying the theorem of section 10 to the interval from \(\varphi_1\) to \(\varphi_1+2\pi\), replacing the two quantities \(h_1\) and \(h_2\) by \(A'\), and noting that \(H_{1,2}(\varphi)=A'\) identically, we would find that the inequality
\[|f(x)|<e^{(A'+\varepsilon)V(r)}\]
holds once \(r\) exceeds a certain bound, however small \(\varepsilon\) may be. This would contradict condition \Go{en-eq-210-16}{(16)}.

The results proved above apply, in particular, to entire functions of finite order.

An interesting question is how to choose the function \(V(x)\). Obviously, we can always set \(V(x)=x^{\varrho}\), with \(\varrho\) greater than the order of the function \(f(x)\). But in this case we have \(A=0\), and the preceding considerations show only that \(h(\varphi)\) vanishes for all values of \(\varphi\), which is not a new result.

In cases where we can choose \(V(x)\) so that conditions \Go{en-eq-210-15}{(15)} and \Go{en-eq-210-16}{(16)} are satisfied for a positive value of the constant \(A\), our considerations, on the other hand, lead to new properties of the function \(f(x)\) concerning its behavior as \(x\) tends to infinity in different directions. It is known that this happens whenever either the zeros of the function or the coefficients of its Taylor expansion satisfy certain asymptotic inequalities of a rather general kind. One might even say that this holds for all the entire functions that have arisen naturally in analysis.

We may ask, however, whether \emph{every} entire function of finite order has a corresponding monogenic function \(V(x)\) with the properties listed in section 9 and for which we have inequalities of the stated form, with the constant \(A\) \emph{positive}. Perhaps we will find another occasion to return to this question.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Growth of ζ(s) (1908)}
\Source{\emph{Bull.\ Sci.\ Math.} (2) 32 (1908), pp.~341--356}
\PaperTitle{Some Remarks on the Growth of the Function \(\zeta(s)\);}
\NFolio{LI08b}{341}\Center{Miscellany.}
\Center{By Mr. Ernst LINDELÖF.}
\textbf{1.} We begin by recalling some known properties of the function
\[\zeta(s)=1+\frac{1}{2^s}+\frac{1}{3^s}+\ldots+\frac{1}{n^s}+\ldots,\]
properties we will need in what follows.

Setting
\[s=\sigma+it,\]
we first conclude from Euler's expression
\[\zeta(s)=\prod\left(\frac{1}{1-\frac{1}{p^s}}\right)\]
that the inequalities
\[\prod\left(\frac{1}{1+\frac{1}{p^{\sigma}}}\right)<|\zeta(\sigma+it)|\leqq\prod\left(\frac{1}{1-\frac{1}{p^{\sigma}}}\right)\]
hold for \(\sigma>1\), which gives us this first property:

\emph{The expression \(|\zeta(\sigma+it)|\) remains between finite positive bounds in the domain \(\sigma\geqq 1+\varepsilon\), however small we take the positive number \(\varepsilon\).}

Using the functional equation
\[\EqKey{en-eq-232-1}\chi(s)=\chi(1-s), \tag{1}\]
where
\[\chi(s)=\pi^{-\frac{s}{2}}\Gamma\left(\frac{s}{2}\right)\zeta(s),\]
\NFolio{LI08b}{342}we can deduce from this how \(|\zeta(\sigma+it)|\) behaves for \(\sigma<0\).

Indeed, Stirling's formula gives the asymptotic equality
\[|\Gamma(\sigma+it)|=e^{-\frac{\pi}{2}|t|}|t|^{\sigma-\frac{1}{2}}\sqrt{2\pi}[1+\varepsilon(\sigma, t)],\]
where the expression \(\varepsilon(\sigma, t)\) tends to zero as \(|t|\) increases without bound, and does so \emph{uniformly} for values of \(\sigma\) in any finite interval. Using this equality and noting that
\[|\zeta(\sigma+it)|=|\zeta(\sigma-it)|,\]
we conclude from \Go{en-eq-232-1}{(1)} that
\[\EqKey{en-eq-233-2}|\zeta(\sigma+it)|=\left|\frac{t}{2\pi}\right|^{\frac{1}{2}-\sigma}|\zeta(1-\sigma+it)|[1+\varepsilon(\sigma, t)], \tag{2}\]
where \(\varepsilon(\sigma, t)\) has the same property as above. Now we have just seen that if
\[1-\sigma\geqq 1+\varepsilon,\]
and hence
\[\sigma\leqq-\varepsilon,\]
the expression
\[|\zeta(1-\sigma+it)|\]
remains between two finite positive bounds, whatever \(t\) may be. We thus arrive at the following result:

\emph{The expression}
\[\EqKey{en-eq-234-3}\left|\frac{\zeta(\sigma+it)}{t^{\frac{1}{2}-\sigma}}\right| \tag{3}\]
\emph{remains between finite positive bounds for}
\[-\sigma_0\leqq\sigma\leqq-\varepsilon,\quad |t|\geqq t_0(>0),\]
\emph{with the positive number \(\varepsilon\) taken as small and the positive number \(\sigma_0\) as large as we please.}

As for the \emph{critical interval},
\[0\leqq\sigma\leqq 1,\]
for the time being we need only know that \(|\zeta(\sigma+it)|\) \emph{grows less rapidly than a finite power of \(|t|\) for values of \(\sigma\) in this interval.} This follows most easily from Euler's summation formula, which in its \NFolio{LI08b}{343}simplest form gives us \Fn{\emph{See}, for example, our book \emph{Le calcul des résidus et ses applications à la théorie des fonctions}, pp. 80--83.}
\[\EqKey{en-eq-235-4}\zeta(s)=\frac{1}{2}+\frac{1}{s-1}-s\int_{1}^{\infty}\frac{\varphi_1(\tau)}{\tau^{s+1}}d\tau, \tag{4}\]
or, after integrating by parts,
\[\EqKey{en-eq-235-5}\zeta(s)=\frac{1}{2}+\frac{1}{s-1}+\frac{s}{12}-\frac{s(s+1)}{1\cdot 2}\int_{1}^{\infty}\frac{\varphi_2(\tau)}{\tau^{s+2}}d\tau, \tag{5}\]
where \(\varphi_1(\tau)\) and \(\varphi_2(\tau)\) denote the periodic functions of period \(1\) that, on the interval \(0<\tau<1\), reduce respectively to the polynomials \(\tau-\frac{1}{2}\) and \(\tau^2-\tau+\frac{1}{6}\). Indeed, formula \Go{en-eq-235-4}{(4)} shows at once that the expression
\[\left|\frac{\zeta(\sigma+it)}{t}\right|\]
stays below a finite bound for \(\sigma\geqq\varepsilon\), \(|t|\geqq t_0(>0)\), and formula \Go{en-eq-235-5}{(5)} shows that the same is true of the expression
\[\left|\frac{\zeta(\sigma+it)}{t^2}\right|\]
for \(\sigma\geqq-1+\varepsilon\), \(|t|\geqq t_0(>0)\), however small we take the positive number \(\varepsilon\).

For the particular values \(\sigma=1\) and \(\sigma=0\), however, we will need a more precise result due to Mr. Mellin \Fn{\emph{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht} (\emph{Acta Societatis Scientiarum Fennicæ}, vol. XXIX, no. 4, 1900, pp. 48--49).}, according to which \emph{the expressions}
\[\EqKey{en-eq-236-6}\frac{|\zeta(1+it)|}{\log|t|}\text{ and }\frac{|\zeta(it)|}{|t|^{\frac{1}{2}}\log|t|} \tag{6}\]
\emph{remain below a finite bound for \(|t|\geqq t_1(>1)\).} This result is most easily deduced from formula \Go{en-eq-235-4}{(4)} by writing it in the form
\[\zeta(s)=1+\frac{1}{2^s}+\ldots+\frac{1}{(n-1)^s}+\frac{1}{2n^s}+\frac{n^{1-s}}{s-1}-s\int_{n}^{\infty}\frac{\varphi_1(\tau)}{\tau^{s+1}}d\tau.\]
\NFolio{LI08b}{344}Indeed, this gives at once, for \(s=1+it\),
\[|\zeta(1+it)|<1+\frac{1}{2}+\ldots+\frac{1}{n-1}+\frac{1}{2n}+\frac{1}{|t|}+\sqrt{1+t^2}\int_{n}^{\infty}\frac{|\varphi_1(\tau)|}{\tau^2}d\tau.\]
Noting that
\[|\varphi_1(\tau)|\leqq\frac{1}{2},\]
so that
\[\int_{n}^{\infty}\frac{|\varphi_1(\tau)|}{\tau^2}d\tau<\frac{1}{2n},\]
and that, on the other hand,
\[\frac{1}{2}+\ldots+\frac{1}{n-1}+\frac{1}{2n}<\int_{1}^{n}\frac{d\tau}{\tau}=\log n,\]
we arrive at the simpler inequality
\[|\zeta(1+it)|<1+\log n+\frac{1}{|t|}+\frac{\sqrt{1+t^2}}{2n}.\]
For \(n=[|t|]\), this inequality shows that the first of the expressions \Go{en-eq-236-6}{(6)} remains below a finite bound for \(|t|\geqq t_1\), and by equality \Go{en-eq-233-2}{(2)} the same is true of the second of these expressions.

\textbf{2.} Here, now, is the very simple lemma we will rely on, which is, in fact, only a very special case of a theorem proved by Mr. Phragmén and ourselves in a recent paper \Fn{E. \Name{Phragmén} and \Name{Ernst Lindelöf}, \emph{Sur l'extension d'un principe classique de l'Analyse et sur quelques propriétés des fonctions monogènes dans le voisinage d'un point singulier} (\emph{Acta mathematica}, vol. XXXI, 1908).}:

\emph{Let \(f(s)\) be a monogenic function of the variable \(s\equiv\sigma+it\) with the following properties:}

1° \emph{It is regular at every point at a finite distance in the domain}
\[\EqKey{en-eq-239-7}\sigma_1\leqq\sigma\leqq\sigma_2,\quad t\geqq t_0(>0). \tag{7}\]

2° \emph{On the boundary of this domain we have}
\[\EqKey{en-eq-240-8}|f(s)|\leqq C, \tag{8}\]
\emph{where \(C\) is a finite constant.}

\NFolio{LI08b}{345}3° \emph{There is a finite number \(\mu\) such that the expression}
\[\frac{|f(\sigma+it)|}{t^{\mu}}\]
\emph{stays below a finite bound in the domain} \Go{en-eq-239-7}{(7)}.

\emph{Under these conditions we can assert that inequality} \Go{en-eq-240-8}{(8)} \emph{holds at every point of the domain} \Go{en-eq-239-7}{(7)}.

We will briefly outline the proof of this lemma and refer to the cited paper for more details.

Consider the function
\[F(s)=e^{i\varepsilon s}f(s)\quad (\varepsilon>0),\]
which is obviously regular in the domain \Go{en-eq-239-7}{(7)}. Since the absolute value
\[|e^{i\varepsilon s}|=e^{-\varepsilon t}\]
is less than \(1\) for \(t>0\), condition 2° gives
\[|F(s)|<C\]
on the boundary of this domain. On the other hand, since \(e^{-\varepsilon t}t^{\mu}\) tends to zero as \(t\) increases without bound, however small we take the number \(\varepsilon\), it follows from condition 3° that \(F(\sigma+it)\) also tends to zero, and does so uniformly for \(\sigma_1\leqq\sigma\leqq\sigma_2\).

Having chosen an arbitrary point \(s'=\sigma'+it'\) inside the domain \Go{en-eq-239-7}{(7)}, we can then choose a number \(T\) greater than \(t'\) such that
\[|F(s)|<C\]
for
\[\sigma_1\leqq\sigma\leqq\sigma_2,\quad t=T.\]
By what precedes, the inequality \(|F(s)|<C\) will then hold on the entire boundary of the rectangle cut off from the domain \Go{en-eq-239-7}{(7)} by the line \(t=T\). By a well-known principle it follows that the inequality also holds inside the rectangle and, in particular, at the point \(s'\), so that we have
\[|F(s')|<C,\]
or
\[|f(s')|<Ce^{\varepsilon t'}.\]

Since this result holds however small \(\varepsilon\) may be, we must have
\[|f(s')|\leqq C,\]
and this proves our lemma.

\NFolio{LI08b}{346}\textbf{3.} The preceding lemma lets us prove the following result on the growth of the function \(\zeta(s)\) in the critical interval, which is more precise than the results obtained so far \Fn{In the paper cited above, Mr. Mellin had proved that
\[\begin{aligned} &|\zeta(\sigma+it)|<M_{\sigma}|t|^{\frac{1}{2}}\quad \text{for}\quad 0<\sigma\leqq\frac{1}{2},\quad |t|\geqq t_0(>0),\\ &|\zeta(\sigma+it)|<M_{\sigma}|t|^{1-\sigma}\quad \text{for}\quad \frac{1}{2}\leqq\sigma<1,\quad |t|\geqq t_0(>0), \end{aligned}\]
with \(M_{\sigma}\) finite for each value of \(\sigma\) in the interval in question. \NPar On the other hand, in a note entitled \emph{Sur quelques inégalités dans la théorie de la fonction \(\zeta(s)\) de Riemann} (\emph{Bulletin de la Société mathématique de France}, vol. XXXIII, 1905), Mr. Landau replaced Mr. Mellin's inequalities by the following, more precise ones:
\[\begin{aligned} &|\zeta(\sigma+it)|<M_{\sigma}|t|^{\frac{1}{2}-\frac{1}{4}\sigma}\sqrt{\log|t|}\quad \text{for}\quad 0<\sigma\leqq\frac{1}{2},\quad |t|\geqq t_1(>1),\\ &|\zeta(\sigma+it)|<M_{\sigma}|t|^{\frac{3}{4}(1-\sigma)}\sqrt{\log|t|}\quad \text{for}\quad \frac{1}{2}\leqq\sigma<1,\quad |t|\geqq t_1(>1), \end{aligned}\]
where \(M_{\sigma}\) has the same meaning as above.}.

\emph{The expression}
\[\frac{|\zeta(\sigma+it)|}{|t|^{\frac{1-\sigma}{2}}\log|t|}\]
\emph{remains below a finite bound in the domain}
\[0\leqq\sigma\leqq 1,\quad |t|\geqq t_1(>1). \tag{9}\]

To simplify the wording, we will use \(h\) for any real function of the variables \(\sigma\) and \(t\) that, for values of \(\sigma\) in a given interval, stays between finite \emph{positive} bounds once \(|t|\) reaches a certain value. Thus the letter \(h\) will not denote the same function in the different formulas in which it appears.

With this notation, we can write the result proved above for the expression \Go{en-eq-234-3}{(3)} in the form
\[|\zeta(s)|=h|t|^{\frac{1}{2}-\sigma}\quad \text{for}\quad -\sigma_0\leqq\sigma\leqq-\varepsilon.\]
If \(\mu\) denotes a real number, it follows that
\[|\zeta^{\mu}(s)|=h|t|^{\mu\left(\frac{1}{2}-\sigma\right)}.\]
\NFolio{LI08b}{347}We also have, with \(\sigma\) in any finite interval,
\[|s^{\nu}|=h|t|^{\nu},\]
where \(\nu\) is a real number, and on the other hand,
\[|\log s|=h\log|t|.\]
If we set
\[F_1(s)=s^{\nu}\zeta^{\mu}(s)\log s,\]
we thus find
\[|F_1(s)|=h|t|^{\mu\left(\frac{1}{2}-\sigma\right)+\nu}\log|t|,\]
with \(\sigma\) lying between two finite negative bounds.

Now take an interval of length \(1\) on the negative real axis, for example the interval
\[-2\leqq\sigma\leqq-1,\]
and choose the numbers \(\mu\) and \(\nu\) so that the exponent
\[\mu\left(\frac{1}{2}-\sigma\right)+\nu\]
of \(|t|\) in the equality above is zero for \(\sigma=-1\) and \(\frac{1}{2}\) for \(\sigma=-2\). We find
\[\mu=\frac{1}{2},\quad \nu=-\frac{3}{4},\]
and hence
\[\begin{gathered} F_1(s)=s^{-\frac{3}{4}}\zeta^{\frac{1}{2}}(s)\log s,\\ |F_1(s)|=h|t|^{-\frac{1+\sigma}{2}}\log|t|\quad (-2\leqq\sigma\leqq-1). \end{gathered}\]

Finally, set \Fn{Instead of \(F(s)\), we could use, for example, the function
\[\frac{s^{\frac{1-s}{2}}\log s}{\sin\frac{\pi s}{4}}.\]
}
\[F(s)=F_1(s-2)\equiv(s-2)^{-\frac{3}{4}}\zeta^{\frac{1}{2}}(s-2)\log(s-2).\]
This function \(F(s)\) is regular and nonzero for
\[0\leqq\sigma\leqq 1,\quad |t|>0\]
and satisfies, for
\[0\leqq\sigma\leqq 1,\]
\NFolio{LI08b}{348}the asymptotic equality
\[\EqKey{en-eq-252-10}|F(s)|=h|t|^{\frac{1-\sigma}{2}}\log|t|, \tag{10}\]
from which it follows in particular that
\[\EqKey{en-eq-252-11}|F(1+it)|=h\log|t|,\quad |F(it)|=h|t|^{\frac{1}{2}}\log|t|. \tag{11}\]

With these preliminaries in hand, we will study the function
\[f(s)=\frac{\zeta(s)}{F(s)}\]
in the domain \(0\leqq\sigma\leqq 1\). First, we see that it is regular there whenever \(|t|>0\), since the function \(F(s)\) is then nonzero. On the other hand, it follows from the equalities \Go{en-eq-252-11}{(11)} and the proposition proved for the expressions \Go{en-eq-236-6}{(6)} that \(|f(s)|\) stays below a finite bound for \(\sigma=0\) and for \(\sigma=1\) once \(|t|\) reaches a certain value. Finally, we can find a finite number \(\mu\) such that the expression
\[\left|\frac{f(s)}{t^{\mu}}\right|\]
remains below a finite bound for
\[0\leqq\sigma\leqq 1,\quad |t|\geqq t_0(>0).\]
Indeed, from equality \Go{en-eq-252-10}{(10)} and what we said in section \textbf{1} about the growth of \(\zeta(s)\), we can see that this condition certainly holds if we take \(\mu>2\).

The lemma of section \textbf{2} therefore applies to the function \(f(s)\) in each of the domains
\[0\leqq\sigma\leqq 1,\quad t\geqq t_0(>0)\]
and
\[0\leqq\sigma\leqq 1,\quad t\leqq-t_0(<0),\]
and tells us that \(|f(s)|\) remains below a finite bound in both, so that
\[|\zeta(s)|<\text{const.}|F(s)|.\]

Returning to equality \Go{en-eq-252-10}{(10)}, we see that the theorem stated above is indeed true.

\textbf{4.} By an argument like the one just given, we can prove some other general results about the \NFolio{LI08b}{349}growth of \(\zeta(s)\), which we will take the liberty of stating here without proof \Fn{A similar question is discussed in detail in the last part of the paper we published with Mr. Phragmén.}.

For each given value \(\sigma\) there is a definite number \(\mu(\sigma)\) such that, as \(|t|\) tends to infinity, the ratio
\[\frac{|\zeta(\sigma+it)|}{|t|^{\mu(\sigma)+\varepsilon}}\]
is bounded or unbounded according as \(\varepsilon\) is greater or less than zero.

Consider the curve with equation
\[\EqKey{en-eq-258-12}t=\mu(\sigma). \tag{12}\]
It is easy to prove that it has the following property:

\emph{If \(\mu(\sigma_1)\leqq t_1\) and \(\mu(\sigma_2)\leqq t_2\), the ordinate of the curve} \Go{en-eq-258-12}{(12)} \emph{is nowhere in the interval \((\sigma_1, \sigma_2)\) greater than that of the line joining the points \((\sigma_1, t_1)\) and \((\sigma_2, t_2)\).}

Taking the results recalled in section \textbf{1} into account, we arrive at the following proposition:

\emph{The curve} \Go{en-eq-258-12}{(12)} \emph{is continuous for every value of \(\sigma\) and is nowhere convex upward. Its ordinate satisfies the relation}
\[\mu(\sigma)=\mu(1-\sigma)+\frac{1}{2}-\sigma.\]

\emph{For \(\sigma\geqq 1\) this curve reduces to the real axis, and for \(\sigma\leqq 0\) it coincides with the line}
\[t=\frac{1}{2}-\sigma.\]
\emph{In the interval \(0<\sigma<1\), it lies in the triangle formed by the points}
\[\left(\sigma=0, t=\frac{1}{2}\right),\quad \left(\sigma=\frac{1}{2}, t=0\right)\quad (\sigma=1, t=0).\]

\textbf{5.} As for a lower bound on the growth of \(\zeta(s)\) for values of \(\sigma\) in the critical interval, the proposition above lets us state the following result:

\NFolio{LI08b}{350}\emph{If \(\varepsilon>0\), the expression}
\[t^{\varepsilon}\zeta(\sigma+it)\]
\emph{does not tend to zero as \(|t|\) increases without bound for any value of \(\sigma\) in the interval}
\[\frac{1}{2}\leqq\sigma\leqq 1,\]
\emph{and the expression}
\[t^{\varepsilon}\frac{\zeta(\sigma+it)}{t^{\frac{1}{2}-\sigma}}\]
\emph{does not tend to zero for any value of \(\sigma\) in the interval}
\[0\leqq\sigma\leqq\frac{1}{2}.\]

But we can go further and prove that \emph{this result still holds for \(\varepsilon=0\)}. More precisely, if we set
\[\zeta(\sigma+it)=\xi(\sigma, t)+i\eta(\sigma, t),\]
we can prove the following proposition about the functions \(\xi\) and \(\eta\):

\emph{As \(|t|\) increases without bound, with \(\sigma\) fixed at any given value, the expressions}
\[\EqKey{en-eq-266-13}\xi(\sigma, t)-1\text{ and }\eta(\sigma, t) \tag{13}\]
\emph{change sign infinitely often, and for each of them both the lower and the upper limits at \(t=\pm\infty\) are nonzero.}

\textbf{6.} To prove this proposition, we will use \emph{Poisson's formula} \Fn{We could also have used this formula to prove the lemma in section \textbf{2}.}.

Let \(u(x, y)\) be a harmonic function regular in the disk
\[x^2+y^2<R^2,\]
and let \(r\), \(\varphi\) denote the polar coordinates of the point \((x, y)\) with respect to the origin, \(x_0\), \(y_0\) the coordinates of a point inside the disk, and \(r_0\), \(\varphi_0\) the values of \(r\), \(\varphi\) at that point.

\NFolio{LI08b}{351}If we first assume that the function \(u(x, y)\) is continuous for
\[x^2+y^2\leqq R^2,\]
Poisson's formula gives us
\[\EqKey{en-eq-269-14}u(x_0, y_0)=\frac{1}{2\pi}\int_{0}^{2\pi}\frac{R^2-r_0^2}{R^2-2Rr_0\cos(\varphi-\varphi_0)+r_0^2}\overline{u}(R, \varphi)d\varphi, \tag{14}\]
where we have set
\[u(x, y)=\overline{u}(r, \varphi).\]

Now suppose there is a point on the circle bounding the disk under consideration, say the point
\[x=R,\quad y=0,\]
where the function \(u(x, y)\) ceases to be continuous, though it is still continuous at all other points of the disk and its boundary circle. Assume further that we can find a real number \(\mu\) \emph{less than one} such that the expression
\[\EqKey{en-eq-270-15}\rho^{\mu}|u(x, y)|, \tag{15}\]
where \(\rho\) denotes the distance from the point \((x, y)\) to the point \(x=R\), \(y=0\), stays below a finite bound for
\[x^2+y^2\leqq R^2.\]

\emph{Under these conditions, formula} \Go{en-eq-269-14}{(14)} \emph{still holds.} Indeed, for \(r_0<R'<R\) we obviously have
\[u(x_0, y_0)=\frac{1}{2\pi}\int_{0}^{2\pi}\frac{R'^2-r_0^2}{R'^2-2R'r_0\cos(\varphi-\varphi_0)+r_0^2}\overline{u}(R', \varphi)d\varphi. \tag{14\('\)}\]

Now the condition imposed on expression \Go{en-eq-270-15}{(15)} implies, first, that the integral in formula \Go{en-eq-269-14}{(14)} still has a finite value under the present assumption and, second, that the difference between this integral and the one in formula \Go{en-eq-269-14}{(14\('\))} tends to zero as \(R'\) tends to \(R\). Since the latter formula holds however small the difference \(R-R'\) may be, we do indeed get equality \Go{en-eq-269-14}{(14)}.

With the conditions the same as above, suppose that
\[u(x, y)\geqq C\]
\NFolio{LI08b}{352}on a certain arc of the circle
\[x^2+y^2=R^2\]
with the point
\[x=R,\quad y=0.\]
in the interior of the arc. The well-known properties of the Poisson integral \Fn{\emph{See} H.-A. \Name{Schwarz}, \emph{Gesammelte mathematische Abhandlungen}, vol. II, pp. 175--210 and 360--361.} let us conclude that, however small we take the positive number \(\varepsilon\), the inequality
\[u(x, y)>C-\varepsilon\]
holds at every point \((x, y)\) of the domain
\[x^2+y^2\leqq R^2\]
whose distance \(\rho\) from the point
\[x=R,\quad y=0\]
is less than a certain positive bound. From this we deduce the following lemma, which we will use:

\emph{Let \(r\), \(\varphi\) denote the polar coordinates of the point \((x, y)\) with respect to a fixed point, and suppose that the harmonic function \(u(x, y)\) is finite and continuous at every point \((x, y)\) at finite distance in the domain}
\[\EqKey{en-eq-274-16}\varphi_0\leqq\varphi\leqq\varphi_0+\frac{\pi}{\alpha},\quad r\geqq r_0 \tag{16}\]
\emph{and regular in its interior, and that there is a number \(\nu\) less than \(\alpha\) such that the product}
\[r^{-\nu}|u(x, y)|\]
\emph{stays below a finite bound in this same domain.}

\emph{Under these conditions, if on each of the rays \(\varphi=\varphi_0\) and \(\varphi=\varphi_0+\frac{\pi}{\alpha}\) the upper limit of \(u(x, y)\) at \(r=\infty\) is equal to or less than zero, or if on both rays the lower limit of \(u(x, y)\) at \(r=\infty\) is equal to or greater than zero, then in the} \NFolio{LI08b}{353}\emph{domain} \Go{en-eq-274-16}{(16)}, \emph{from a certain value of \(r\) onward, we have}
\[u(x, y)<\varepsilon,\]
\emph{or, respectively,}
\[u(x, y)>-\varepsilon,\]
\emph{however small we take the positive number \(\varepsilon\).}

To prove this lemma, it is enough to make a change of variable giving a conformal representation of the domain \Go{en-eq-274-16}{(16)} on the region inside a circle. Indeed, this change will transform \(u(x, y)\) into a harmonic function that is finite and continuous in the disk in question and on its boundary circle, except perhaps at the single point corresponding to the point at infinity of the domain \Go{en-eq-274-16}{(16)}. But at this point the order of infinity of the transformed function is at most \(\frac{\nu}{\alpha}\) and hence less than one. Our lemma therefore follows immediately from the remark above.

\textbf{7.} After these preliminaries, let us return to the proposition stated at the end of section \textbf{5}.

With \(\sigma_0\) any real value, let us set
\[s-\sigma_0=re^{i\varphi}\]
and study the function \(\zeta(s)\) in the sector of opening \(\frac{\pi}{\alpha}\) defined by the inequalities
\[\EqKey{en-eq-278-17}\frac{\pi}{2}\left(1-\frac{2}{\alpha}\right)\leqq\varphi\leqq\frac{\pi}{2}, \tag{17}\]
taking \(\alpha\) greater than each of the numbers \(2\) and \(\mu(\sigma_0)\), where \(\mu(\sigma)\) denotes the function discussed in section \textbf{4}.

The function \(\zeta(s)\) is regular at every point at finite distance in this sector (except at its vertex when \(\sigma_0=1\)), and if we choose the number \(\nu\) so that
\[\mu(\sigma_0)<\nu<\alpha,\]
section \textbf{4} tells us that the product
\[r^{-\nu}|\zeta(s)|\]
and hence also the products
\[r^{-\nu}|\xi(\sigma, t)-1|\text{ and }r^{-\nu}|\eta(\sigma, t)|\]
\NFolio{LI08b}{354}remain below a finite bound in the domain \Go{en-eq-278-17}{(17)} once \(r\) reaches a certain value.

Now \(\zeta(s)\) tends to \(1\) on the ray
\[\varphi=\frac{\pi}{2}\left(1-\frac{2}{\alpha}\right)\]
as \(r\) increases without bound, so under the same conditions the expressions \Go{en-eq-266-13}{(13)} tend to zero. If on the other side of the sector \Go{en-eq-278-17}{(17)}, that is, on the line \(\sigma=\sigma_0\), the upper limit at \(t=\infty\) of one of the expressions \Go{en-eq-266-13}{(13)} were equal to or less than zero, then by the lemma proved in section \textbf{6} that expression would have to stay below \(\varepsilon\) in the sector \Go{en-eq-278-17}{(17)} once \(r\) reaches a certain value; and if on the same line the lower limit at \(t=\infty\) of one of the expressions in question were equal to or greater than zero, that expression would under the same conditions be greater than \(-\varepsilon\). This would hold however small we take the positive number \(\varepsilon\).

Now neither conclusion accords with what actually happens. To see this, we need only examine how the expressions \Go{en-eq-266-13}{(13)} behave, for example, on the line \(\sigma=4\) (assuming that \(\sigma_0<4\)). Indeed, on this line we have
\[\left|\frac{1}{2^s}\right|=\frac{1}{16},\]
and on the other hand,
\[\left|\frac{1}{3^s}+\frac{1}{4^s}+\ldots\right|\leqq\frac{1}{3^4}+\frac{1}{4^4}+\ldots<\int_{2}^{\infty}\frac{d\tau}{\tau^4}=\frac{1}{24}.\]
It follows that on this line, beyond any given point, each of the expressions \Go{en-eq-266-13}{(13)} takes values greater than \(\frac{1}{16}-\frac{1}{24}=\frac{1}{48}\) as well as values less than \(-\frac{1}{48}\).

Thus, for each of the expressions \Go{en-eq-266-13}{(13)}, the upper limit at \(t=\infty\) is positive and the lower limit at \(t=\infty\) is negative, and the same holds at \(t=-\infty\). This proves our proposition.

\textbf{8.} The lemma of section \textbf{6} leads to some further results on the growth of the absolute value \(|\zeta(s)|\), which we will mention in closing.

\NFolio{LI08b}{355}The expression \(\log|\zeta(s)|\) obviously defines a harmonic function regular for \(\sigma\geqq 1\), except at the single point \(s=1\). This function tends to zero as the point \(s\) recedes indefinitely along any straight line that makes an angle less than \(\frac{\pi}{2}\) with the positive real axis. On the other hand, one can prove \Fn{\emph{See}, for example, section \textbf{11} of Mr. \Name{Landau}'s paper \emph{Beiträge zur analytischen Zahlentheorie} (\emph{Rendiconti del Circolo matematico di Palermo}, vol. XXVI, 1908), which, in fact, gives results much more precise than the one we need here.} that for
\[\sigma\geqq 1,\quad |t|\geqq t_0(>0)\]
it is less in absolute value than a certain finite power of \(t\). The lemma just cited lets us conclude, by the very same argument as in section \textbf{7}, that the lower limit at \(|t|=\infty\) of the expression \(\log|\zeta(s)|\) is negative on any of the lines \(\sigma=\sigma_0\), where \(\sigma_0\geqq 1\). In other words, \emph{on each of these lines the absolute value \(|\zeta(s)|\) will take, as far from the real axis as we please, values less than a certain finite quantity smaller than one.}

If we assume that \(\zeta(s)\neq 0\) for
\[\sigma>\vartheta,\quad \frac{1}{2}\leqq\vartheta<1,\]
we can prove \Fn{\emph{Cf.} section \textbf{13} of the paper cited in the preceding note.} that the function \(\log|\zeta(s)|\) is, for
\[\sigma\geqq\vartheta+\varepsilon,\quad |t|\geqq t_0(>0),\quad \varepsilon>0,\]
less in absolute value than a certain finite power of \(|t|\). It follows that under this assumption the conclusion above holds as soon as \(\sigma_0>\vartheta\).

Moreover, does the absolute value \(|\zeta(s)|\) perhaps remain below a finite bound for
\[\sigma\geqq\frac{1}{2}+\varepsilon,\quad |t|>t_0(>0),\]
however small we take the positive number \(\varepsilon\)?

If this is so, we will have relatively simple results on the growth of \(\zeta(s)\). Thus the function \(\mu(\sigma)\) defined \NFolio{LI08b}{356}in section \textbf{4} will reduce to zero for \(\sigma>\frac{1}{2}\) and to \(\frac{1}{2}-\sigma\) for \(\sigma<\frac{1}{2}\). Moreover, if we assume with Riemann that \(\zeta(s)\neq 0\) for \(\sigma>\frac{1}{2}\), we can prove that the expression \(|\zeta(\sigma+it)|\) for \(\sigma>\frac{1}{2}\), and the expression \(\left|\frac{\zeta(\sigma+it)}{t^{\frac{1}{2}-\sigma}}\right|\) for \(\sigma<\frac{1}{2}\), remain between finite positive bounds once \(|t|\) reaches a certain value.

If, on the other hand, the assumption made above is not true, we reach some rather curious conclusions. There is then a well-defined number \(\sigma'\), in the interval
\[\frac{1}{2}<\sigma\leqq 1,\]
such that if \(\varepsilon>0\), the absolute value \(|\zeta(\sigma+it)|\) stays below a finite bound for
\[\sigma\geqq\sigma'+\varepsilon,\quad |t|\geqq t_0(>0),\]
whereas this is not so for \(\varepsilon<0\). We can conclude from this \Fn{\emph{See} our paper \emph{Mémoire sur certaines inégalités dans la théorie des fonctions monogènes, et sur quelques propriétés nouvelles de ces fonctions dans le voisinage d'un point singulier essentiel} (\emph{Acta Societatis Scientiarum Fennicæ}, vol. XXXV, no. 7, 1908). Offprints of this paper are available from the bookseller A. Hermann.} that the equation
\[\zeta(s)=C,\]
for every finite value of \(C\) except perhaps \emph{a single} value, has infinitely many roots whose real parts tend to \(\sigma'\) as their absolute values increase without bound.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Lindel\"of wrote these papers in French, the second one together with Edvard Phragm\'en. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
% \TermRow{number}{original}{English}{page of the print}{page, reference and remark}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Differential equations}
\TermRow{1}{équation différentielle}{differential equation}{LI94-117}{1, p.~117. \Go{ref-2}{[2] Goursat}, p.~33}
\TermRow{2}{approximations successives}{successive approximations}{LI94-117}{1, p.~117. \Go{ref-2}{[2] Goursat}, p.~34; \Go{ref-3}{[3] Goursat, tr.\ Hedrick and Dunkel}, p.~61}
\TermRow{3}{intégrale; intégrales}{solution}{LI94-117}{1, p.~117. \Go{ref-3}{[3] Goursat, tr.\ Hedrick and Dunkel}, p.~61 (\emph{integral}); \Go{ref-7}{[7] Ince}, p.~66. Of a differential equation; English, too, said \emph{integral} for it. In the other papers an \emph{intégrale} is an integral.}
\TermRow{4}{second membre; premier membre}{right-hand side, left-hand side}{LI94-117}{1, p.~117}
\TermRow{5}{domaine de convergence}{domain of convergence}{LI94-122}{1, p.~122. \Go{ref-7}{[7] Ince}, p.~68 (\emph{range}). Here an interval of the real variable.}
\TermRow{6}{approximation}{approximation}{LI94-117}{1, p.~117}
\TermRow{7}{limite supérieure; limite inférieure}{upper bound, lower bound; upper limit, lower limit}{LI08a-386}{2, p.~386}
\TermRow{8}{limite}{limit; bound}{LI94-125}{1, p.~125. \Go{ref-12}{[12] Whittaker and Watson}, p.~13; \Go{ref-6}{[6] Harkness and Morley}, p.~42}
\TermRow{9}{dérivée}{derivative}{LI94-117}{1, p.~117. \Go{ref-12}{[12] Whittaker and Watson}, p.~439; \Go{ref-6}{[6] Harkness and Morley}, p.~13}
\Subhead{Functions of a complex variable}
\TermRow{10}{fonction monogène; monogène}{monogenic function}{LI08a-381}{2, p.~381. \Go{ref-1}{[1] Forsyth}, p.~25; \Go{ref-12}{[12] Whittaker and Watson}, p.~83. A function with a derivative, Cauchy's word; today analytic or holomorphic.}
\TermRow{11}{fonction holomorphe; holomorphe}{holomorphic function}{LI94-128}{1, p.~128. \Go{ref-1}{[1] Forsyth}, p.~26; \Go{ref-6}{[6] Harkness and Morley}, p.~161}
\TermRow{12}{régulière}{regular}{LI08a-381}{2, p.~381. \Go{ref-11}{[11] Titchmarsh, \emph{Functions}}, p.~177}
\TermRow{13}{uniforme}{single-valued}{LI94-121}{1, p.~121. \Go{ref-1}{[1] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-6}{[6] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{14}{fonction entière}{entire function}{LI08a-385}{2, p.~385. \Go{ref-4}{[4] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-12}{[12] Whittaker and Watson}, p.~139 (\emph{integral function})}
\TermRow{15}{polynôme; polynome}{polynomial}{LI08b-342}{3, p.~342. \Go{ref-12}{[12] Whittaker and Watson}, p.~95; \Go{ref-6}{[6] Harkness and Morley}, p.~101}
\TermRow{16}{module}{absolute value}{LI08a-381}{2, p.~381. \Go{ref-12}{[12] Whittaker and Watson}, p.~26 (\emph{modulus}). Of a complex number.}
\TermRow{17}{partie réelle}{real part}{LI08a-404}{2, p.~404. \Go{ref-12}{[12] Whittaker and Watson}, p.~25; \Go{ref-6}{[6] Harkness and Morley}, p.~400}
\TermRow{18}{point singulier; points singuliers; singularité}{singular point, singularity}{LI08a-381}{2, p.~381. \Go{ref-12}{[12] Whittaker and Watson}, p.~83; \Go{ref-6}{[6] Harkness and Morley}, p.~106}
\TermRow{19}{développement; développer; développable}{expansion, to expand}{LI08a-406}{2, p.~406. \Go{ref-12}{[12] Whittaker and Watson}, p.~37; \Go{ref-6}{[6] Harkness and Morley}, p.~98}
\TermRow{20}{convergente; convergence}{convergent, convergence}{LI94-121}{1, p.~121. \Go{ref-12}{[12] Whittaker and Watson}, p.~13; \Go{ref-6}{[6] Harkness and Morley}, p.~62}
\TermRow{21}{uniformément convergente; convergence uniforme; converge uniformément; uniformément}{uniformly convergent, uniformly}{LI94-121}{1, p.~121. \Go{ref-12}{[12] Whittaker and Watson}, p.~46; \Go{ref-6}{[6] Harkness and Morley}, p.~70}
\TermRow{22}{série entière}{power series}{LI94-125}{1, p.~125. \Go{ref-12}{[12] Whittaker and Watson}, p.~31; \Go{ref-6}{[6] Harkness and Morley}, p.~86}
\TermRow{23}{voisinage}{neighborhood}{LI08a-381}{2, p.~381. \Go{ref-4}{[4] Goursat~II}, p.~80}
\TermRow{24}{domaine}{domain}{LI94-122}{1, p.~122}
\TermRow{25}{connexe}{connected}{LI08a-381}{2, p.~381. Of a domain: in one piece.}
\TermRow{26}{aire}{region}{LI94-124}{1, p.~124}
\TermRow{27}{contour}{boundary}{LI08a-381}{2, p.~381. Of a domain.}
\TermRow{28}{représentation conforme}{conformal representation}{LI08a-390}{2, p.~390. \Go{ref-1}{[1] Forsyth}, p.~57}
\TermRow{29}{fonction harmonique; harmonique}{harmonic function, harmonic}{LI08b-350}{3, p.~350}
\Subhead{Sectors and the growth of functions}
\TermRow{30}{angle}{sector; angle}{LI08a-382}{2, p.~382. \Go{ref-11}{[11] Titchmarsh, \emph{Functions}}, p.~177. The part of the plane between two rays from one point; the word also means the angle itself.}
\TermRow{31}{sommet}{vertex}{LI08b-353}{3, p.~353. Of a sector.}
\TermRow{32}{côté}{side}{LI08a-388}{2, p.~388. Of a sector.}
\TermRow{33}{croissance}{growth}{LI94-125}{1, p.~125}
\TermRow{34}{ordre}{order}{LI94-125}{1, p.~125. Of a function: the order of its growth. Of a term: how fast it grows or vanishes.}
\TermRow{35}{indice}{index}{LI08a-383}{2, p.~383}
\TermRow{36}{intervalle critique}{critical interval}{LI08b-342}{3, p.~342. \Go{ref-10}{[10] Titchmarsh}, p.~19 (\emph{critical strip}). The interval \(0\leqq\sigma\leqq 1\) for the real part of \(s\).}
\TermRow{37}{convexe}{convex}{LI08b-349}{3, p.~349. \Go{ref-5}{[5] Hardy and Riesz}, p.~17; \Go{ref-10}{[10] Titchmarsh}, p.~19 (\emph{convex downwards}). Said of the curve \(t=\mu(\sigma)\), which is nowhere \emph{convexe vers le haut}, convex upward. In the words of today \(\mu\) is a convex function.}
\TermRow{38}{fonction périodique; périodique}{periodic function, periodic}{LI08b-342}{3, p.~342}
\Subhead{Words of general use}
\TermRow{39}{entier; entiers}{integer}{LI08a-389}{2, p.~389. \Go{ref-9}{[9] Reid}, p.~13; \Go{ref-8}{[8] Mathews}, p.~13}
\TermRow{40}{quantité}{quantity}{LI94-120}{1, p.~120}
\TermRow{41}{transformation}{transformation}{LI94-125}{1, p.~125}
\TermRow{42}{circonférence}{circle}{LI08b-351}{3, p.~351. The line, not the disk.}
\TermRow{43}{théorème; lemme; proposition}{theorem, lemma, proposition}{LI94-117}{1, p.~117}
\TermRow{44}{démonstration; démontrer}{proof, to prove}{LI94-117}{1, p.~117}
\TermRow{45}{valeur}{value}{LI94-117}{1, p.~117}
\TermRow{46}{racine}{root}{LI08b-356}{3, p.~356}
\TermRow{47}{suite}{sequence}{LI94-120}{1, p.~120}
\TermRow{48}{ensemble}{set; whole}{LI08a-382}{2, p.~382}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here.  A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Successive approximations}
\KSym{LI94-118}{1, p.~118}{\(f_1,\ldots,f_n,\quad k_1,\ldots,k_n\)}{The right-hand sides of the system of differential equations, and the constants of the inequality that is now called Lipschitz's condition.}
\KSym{LI94-120}{1, p.~120}{\(y_i^{k}\)}{The \(k\)th approximation to the unknown function \(y_i\). The raised number is an index and no power.}
\KSym{LI94-122}{1, p.~122}{\(\rho\)}{The length of the interval on which the approximations converge.}
\Subhead{The principle and the order of growth}
\KSym{LI08a-381}{2, p.~381}{\(T,\quad f(x)\)}{A connected domain in the plane of the complex variable \(x=re^{i\varphi}\), and an analytic function in it. \emph{Monogenic} is the older word for analytic.}
\KSym{LI08a-381}{2, p.~381}{\textnormal{(A)}}{The condition on the boundary: close enough to a boundary point \(|f(x)|<C+\varepsilon\).}
\KSym{LI08a-392}{2, p.~392}{\(\varrho,\quad V(x)\)}{The order of \(f(x)\) in a sector, and a function with which its growth is compared. For \(V(x)=x^{\varrho}\) one has the usual order and type.}
\KSym{LI08a-392}{2, p.~392}{\(h(\varphi)\)}{The upper limit of \(\log|f(re^{i\varphi})|:V(r)\) as \(r\) grows. It is now called the indicator of Phragm\'en and Lindel\"of.}
\Subhead{The zeta function}
\KSym{LI08b-346}{3, p.~346}{\(h\)}{In the third paper: any real function of \(\sigma\) and \(t\) that stays between two positive bounds. It need not be the same one in two formulas.}
\KSym{LI08b-349}{3, p.~349}{\(\mu(\sigma)\)}{The greatest lower bound of the exponents \(c\) for which \(|t|^{-c}|\zeta(\sigma+ti)|\) stays bounded as \(|t|\) grows. That it is nowhere convex upward means in the words of today that it is a convex function. Landau writes \(\nu(\sigma)\) for it in 1912.}
\KSym{LI08b-350}{3, p.~350}{\(\xi,\quad \eta\)}{The real part and the imaginary part of the function whose signs are studied.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood four that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-LI94-121}{1, p.~121}{\(\displaystyle y_i^{k-1}=\int_{x_0}^{x}[\Hl{f}(x, y_1^{k-1}\)}{\(\displaystyle y_i^{k-1}=\int_{x_0}^{x}[\Hl{f_i}(x, y_1^{k-1}\)}{the function belongs to the \(i\)-th equation, as on p.~\Go{en-f-LI94-120}{120}}
\Mis{2}{or-f-LI94-121}{1, p.~121}{\(y_n^{k-1})-\Hl{f}(x, y_1^{k-2}\)}{\(y_n^{k-1})-\Hl{f_i}(x, y_1^{k-2}\)}{the function belongs to the \(i\)-th equation, as on p.~\Go{en-f-LI94-120}{120}}
\Mis{3}{or-f-LI94-127}{1, p.~127}{\(x_2^{k-1}, \ldots, x_n^{k-1}, \mu, t)\)}{\(x_2^{k-1}, \ldots, x_n^{k-1}, \mu, t)\Hl{dt}\)}{the differential is missing}
\Mis{4}{or-f-LI94-128}{1, p.~128}{\(|\mu|<\Hl{\rho}\)}{\(|\mu|<\Hl{\rho_2}\)}{\emph{Uncertain.} Only there is it shown that the approximations stay where the series converge; printer's or author's slip, uncertain}
\MisW{5}{or-f-LI08a-382}{2, p.~382}{fonction \Hl{monogène.} \(\omega(x)\), régulière}{fonction \Hl{monogène,} \(\omega(x)\), régulière}{a comma, as in "fonction monogène, \(f(x)\)" on p.~\Go{en-f-LI08a-389}{389}}
\Mis{6}{or-f-LI08a-382}{2, p.~382}{dans l'ensemble \Hl{\(\mathrm{E}\)}. Mais, en}{dans l'ensemble \Hl{\(E\)}. Mais, en}{italic elsewhere on the page}
\MisW{7}{or-f-LI08a-383}{2, p.~383}{A \Hl{l'intériur} de \(T\) le module \(|\omega_{\nu}(x)|\)}{A \Hl{l'intérieur} de \(T\) le module \(|\omega_{\nu}(x)|\)}{}
\Mis{8}{or-f-LI08a-383}{2, p.~383}{\(1\leqq|\omega_{\nu}^{\Hl{\sigma_{\nu}}}(x)|\leqq 1+\varepsilon_{\nu}\)}{\(1\leqq|\omega_{\nu}^{\Hl{-\sigma_{\nu}}}(x)|\leqq 1+\varepsilon_{\nu}\)}{\emph{Uncertain.} By (a)' the modulus is at most 1, so the bounds hold for the reciprocal; \(1\geqq|\omega_{\nu}^{\sigma_{\nu}}(x)|\geqq 1-\varepsilon_{\nu}\) may also be meant}
\Mis{9}{or-f-LI08a-384}{2, p.~384}{\(T\) avec \Hl{ces} points limites embrasse}{\(T\) avec \Hl{ses} points limites embrasse}{the limit points of the domain}
\Mis{10}{or-f-LI08a-384}{2, p.~384}{\(\displaystyle \omega_{\nu}(x)=\frac{\overline{\omega}(x)}{M_{\nu}}\)}{\(\displaystyle \omega_{\nu}(x)=\frac{\overline{\omega}_{\nu}(x)}{M_{\nu}}\)}{the function defined just before}
\MisW{11}{or-f-LI08a-385}{2, p.~385}{est \Hl{verifiée} à l'intérieur du domaine}{est \Hl{vérifiée} à l'intérieur du domaine}{}
\Mis{12}{or-f-LI08a-387}{2, p.~387}{\Hl{L'inégalite} (3) une fois établie,}{\Hl{L'inégalité} (3) une fois établie,}{}
\Mis{13}{or-f-LI08a-389}{2, p.~389}{5, on arrive \Hl{ains ià} ce résultat:}{5, on arrive \Hl{ainsi à} ce résultat:}{}
\Mis{14}{or-f-LI08a-390}{2, p.~390}{Si \(A_{\nu}=0\), \Hl{it} suffit d'admettre}{Si \(A_{\nu}=0\), \Hl{il} suffit d'admettre}{}
\Mis{15}{or-f-LI08a-391}{2, p.~391}{d'étudier ait été \Hl{rejété} à l'infini à}{d'étudier ait été \Hl{rejeté} à l'infini à}{}
\MisW{16}{or-f-LI08a-393}{2, p.~393}{correspondra une \Hl{sinusoide} de période}{correspondra une \Hl{sinusoïde} de période}{}
\Mis{17}{or-f-LI08a-399}{2, p.~399}{proposition du n\(^{\text{o}}\) \Hl{11} qu'on a pour}{proposition du n\(^{\text{o}}\) \Hl{12} qu'on a pour}{the proposition stands at the end of no. 12, p.~\Go{en-f-LI08a-397}{397}}
\Mis{18}{or-f-LI08a-399}{2, p.~399}{si l'intervalle \Hl{donnée} (4) est}{si l'intervalle \Hl{donné} (4) est}{}
\Mis{19}{or-f-LI08a-403}{2, p.~403}{pour trois \Hl{valeusr} \(\varphi_1\), \(\varphi_2\),}{pour trois \Hl{valeurs} \(\varphi_1\), \(\varphi_2\),}{}
\Mis{20}{or-f-LI08a-404}{2, p.~404}{forme (6) page \Hl{389}. En effet, on}{forme (6) page \Hl{392}. En effet, on}{formula (6) stands on p.~\Go{en-f-LI08a-392}{392}}
\Mis{21}{or-f-LI08a-404}{2, p.~404}{effet, on \Hl{constante} aisément que,}{effet, on \Hl{constate} aisément que,}{}
\Mis{22}{or-f-LI08a-404}{2, p.~404}{\(-(\alpha_1+1)\Hl{\varrho} V(r)[1+\varepsilon\)}{\(-(\alpha_1+1)\Hl{\varphi} V(r)[1+\varepsilon\)}{here \(\varrho=0\); the real part of \(i\log x.V(x)\) contains the angle \(\varphi\)}
\Mis{23}{or-f-LI08a-404}{2, p.~404}{indéfiniment, \Hl{\(\mathrm{A}\)} désignant}{indéfiniment, \Hl{\(A\)} désignant}{italic elsewhere on the page}
\Mis{24}{or-f-LI08a-405}{2, p.~405}{certaine \Hl{limite} \(\varepsilon\) désignant}{certaine \Hl{limite,} \(\varepsilon\) désignant}{without the comma \(\varepsilon\) reads as the name of the limit}
\Mis{25}{or-f-LI08a-405}{2, p.~405}{arbitrairement \Hl{petit}. Or cette}{arbitrairement \Hl{petite}. Or cette}{}
\Mis{26}{or-f-LI08a-405}{2, p.~405}{à \(A\): on aura d'après le n\(^{\text{o}}\) \Hl{17}}{à \(A\): on aura d'après le n\(^{\text{o}}\) \Hl{16}}{the inequality is proved in no. 16, pp.~\Go{en-f-LI08a-401}{401} and \Go{en-f-LI08a-402}{402}}
\Mis{27}{or-f-LI08a-406}{2, p.~406}{inégalités \Hl{asymtotiques} d'un}{inégalités \Hl{asymptotiques} d'un}{}
\Mis{28}{or-f-LI08b-342}{3, p.~342}{\(|\zeta(\Hl{s}+it)|\)}{\(|\zeta(\Hl{\sigma}+it)|\)}{}
\Mis{29}{or-f-LI08b-343}{3, p.~343}{\(\displaystyle +\frac{1}{s-1}-\frac{s(s+1)}{1.2}\)}{\(\displaystyle +\frac{1}{s-1}\Hl{+\frac{s}{12}}-\frac{s(s+1)}{1.2}\)}{the integration by parts of (4) gives this term at the limit \(\tau=1\); the conclusions drawn from (5) remain}
\Mis{30}{or-f-LI08b-344}{3, p.~344}{\(\Hl{|n|=[t]}\)}{\(\Hl{n=[|t|]}\)}{\(n\) is a positive whole number, \(t\) may be negative}
\Mis{31}{or-f-LI08b-344}{3, p.~344}{Sur \Hl{l'extension} d'un principe}{Sur \Hl{une extension} d'un principe}{so the title in Acta mathematica 31, p.~381}
\Mis{32}{or-f-LI08b-354}{3, p.~354}{conditions vers \Hl{zéro,} Si sur l'autre}{conditions vers \Hl{zéro.} Si sur l'autre}{a new sentence begins}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{Successive approximations}
\KSym{LI94-117}{1, p.~117}{The theorem of 1894}{That the solution exists and is the only one when the right-hand sides satisfy Lipschitz's condition is now named after \'E.~Picard and Lindel\"of. The theorem itself is older: Cauchy had proved it for differentiable right-hand sides, and R.~Lipschitz in 1876 under the condition that bears his name. Picard gave the proof by successive approximations. New in Lindel\"of's note of February 1894, and here, is the interval: the approximations converge as far as \(x_0\) plus the smaller of \(a\) and \(b/M\), where Picard had needed the bound \(1/k\) as well. For existence alone continuity is enough, as G.~Peano had shown in 1890, but then there can be more than one solution. W.~F.~Osgood found in 1898 that uniqueness, too, holds under a weaker condition (\href{https://doi.org/10.1007/bf01707876}{\emph{Monatsh.\ Math.\ Phys.} 9, 331--345}).}
\Subhead{The principle of Phragm\'en and Lindel\"of}
\KSym{LI08a-382}{2, p.~382}{The general principle}{An analytic function in an angle that stays bounded on the two sides either stays bounded inside by the same number or grows at least as fast as the angle prescribes. Phragm\'en had found a first form in 1904 (\href{https://doi.org/10.1007/bf02418391}{\emph{Acta Math.} 28, 351--368}). The principle bears both names today and is used in the theory of functions as well as in the theory of partial differential equations.}
\KSym{LI08a-390}{2, p.~390}{\guillemotleft It even seems likely\guillemotright}{The two authors expect a constant \(\eta>0\) with \(M(r)>e^{\eta r^{\alpha}}\) for all large \(r\), but have no proof. It is true. F.~and R.~Nevanlinna showed that a mean value of \(\log|f|\), taken where it is positive, on the arc of radius \(r\) never decreases when it is divided by \(r^{\alpha}\), and this gives such an \(\eta\). L.~V.~Ahlfors proved it again from a differential inequality (\href{https://doi.org/10.1090/s0002-9947-1937-1501888-x}{\emph{Trans.\ Amer.\ Math.\ Soc.} 41 (1937), 1--8}).}
\KSym{LI08a-406}{2, p.~406}{The question at the end}{For every positive order the answer is yes. G.~Valiron constructed for each entire function of finite order a comparison function \(r^{\varrho(r)}\) that \(\log M(r)\) does not exceed and that it reaches for arbitrarily large \(r\) (\href{https://archive.org/details/in.ernet.dli.2015.78063}{\emph{Lectures on the General Theory of Integral Functions}}, 1923, pp.~64--68). L.~S.~Maergoiz showed that such a function can be replaced by an analytic one with the properties of No.~9 (\emph{St.~Petersburg Math.~J.} 12 (2001), 191--232; we know the theorem from \href{https://arxiv.org/abs/1607.08027}{arXiv 1607.08027}). The two theorems together answer the question, with \(A=1\). The order zero is not contained in them.}
\KSym{LI08a-392}{2, p.~392}{The function \(h(\varphi)\)}{The inequalities of Nos.~11 to 16 say that \(h\) lies below the sinusoids that agree with it at two points. Functions with this property are now called trigonometrically convex. G.~P\'olya, who gave \(h\) the name indicator, introduced the indicator diagram of an entire function in a lecture of 1922 and developed it in 1929 (\href{https://doi.org/10.1007/bf01180553}{\emph{Math.~Z.} 29, 549--640}).}
\Subhead{The growth of the zeta function}
\KSym{LI08b-346}{3, p.~346}{The bound in the critical interval}{It gives \(\mu(\frac12)\leqq\frac14\) and is now called the convexity bound. A long line of work made the number smaller; J.~Bourgain reached \(\frac{13}{84}\) in 2017 (\href{https://doi.org/10.1090/jams/860}{\emph{J.~Amer.\ Math.\ Soc.} 30, 205--224}).}
\KSym{LI08b-349}{3, p.~349}{Properties of \(\mu(\sigma)\)}{Lindel\"of states them without proof. The proofs stand in G.~H.~Hardy and M.~Riesz, \emph{The General Theory of Dirichlet's Series} (1915), pp.~16--18.}
\KSym{LI08b-355}{3, p.~355}{Does \(|\zeta(s)|\) stay bounded?}{Lindel\"of asks whether \(|\zeta(s)|\) stays below a finite bound for \(\sigma\geqq\frac12+\varepsilon\). H.~Bohr showed in 1910 that it does not: \(\zeta(s)\) is not bounded even for \(\sigma>1\), however far one goes up. Landau tells of it in his address of 1912, which stands in our edition of his papers. So the second case of p.~356 is the true one, with \(\sigma'=1\). Bohr and Landau drew the conclusion of that page in 1910; in the next year Bohr showed that \(\zeta(s)\) takes every value except 0 already in the strip \(1<\sigma<1+\delta\). What is now called Lindel\"of's hypothesis is the weaker statement that \(\mu(\sigma)=0\) for \(\sigma\geqq\frac12\) (\Go{en-f-LI08b-356}{3, p.~356}). J.~E.~Littlewood derived it in 1912 from Riemann's hypothesis, and that was proved in November 2026 by L.~Alp\"oge with the AI model Claude (\href{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}{report of the Lean community}); so it is a theorem now.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10}, \Go{g-11}{11}, \Go{g-13}{13}, \Go{g-28}{28}}
\GRef{2}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}}
\GRef{3}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~II, \emph{Differential Equations}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1917).\enspace\href{https://archive.org/details/differentialequa028961mbp}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-3}{3}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-14}{14}, \Go{g-23}{23}}
\GRef{5}{G.~H.~Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series} (Cambridge: University Press, 1915).\enspace\href{https://archive.org/details/generaltheoryofd029816mbp}{\sffamily\footnotesize [Online]}}{\Go{g-37}{37}}
\GRef{6}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}, \Go{g-9}{9}, \Go{g-11}{11}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}}
\GRef{7}{E.~L.~Ince, \emph{Ordinary Differential Equations} (London: Longmans, Green, 1926).\enspace\href{https://archive.org/details/in.ernet.dli.2015.476224}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-5}{5}}
\GRef{8}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-39}{39}}
\GRef{9}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-39}{39}}
\GRef{10}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-36}{36}, \Go{g-37}{37}}
\GRef{11}{E.~C.~Titchmarsh, \emph{The Theory of Functions} (Oxford: Clarendon Press, 1932).\enspace\href{https://archive.org/details/in.ernet.dli.2015.206150}{\sffamily\footnotesize [Online]}}{\Go{g-12}{12}, \Go{g-30}{30}}
\GRef{12}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-8}{8}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds three papers by Ernst Lindel\"of. The first, of 1894, gives the proof by successive approximations that a system of differential equations whose right-hand sides are continuous and satisfy Lipschitz's condition has one and only one solution with given initial values. The second, written with Edvard Phragm\'en in 1908, contains the principle that is named after both. In the third, of the same year, Lindel\"of applies it to the zeta function and asks the question from which Lindel\"of's hypothesis comes.\par
\Subhead{The author}
\noindent Ernst Lindel\"of was born in Helsinki on 7~March 1870. He studied there, in Stockholm in 1891, and in Paris in 1893 and 1894; from 1903 to 1938 he was professor in Helsinki, where Lars Ahlfors and Rolf Nevanlinna were among his students. He died there on 4~June 1946. Edvard Phragm\'en, born in \"Orebro on 2~September 1863, followed Sofia Kovalevskaya as professor in Stockholm in 1892, left the chair in 1904 and worked in insurance; he died on 14~March 1937.\par
\Subhead{Earlier translations}
\noindent We have found no earlier translation of these papers. Their content has long been told in English. E.~Goursat's \href{https://archive.org/details/differentialequa028961mbp}{\emph{Differential Equations}}, translated by E.~R.~Hedrick and O.~Dunkel (1917, pp.~61--64 and 98), and E.~L.~Ince's \href{https://archive.org/details/in.ernet.dli.2015.476224}{\emph{Ordinary Differential Equations}} (1926, pp.~66--69) give the method of 1894 and name Lindel\"of for the larger interval. E.~C.~Titchmarsh's \href{https://archive.org/details/in.ernet.dli.2015.206150}{\emph{Theory of Functions}} (1932, pp.~176--185) follows the second paper closely. The lemma and the main theorem of the third stand in Landau's \emph{Handbuch} (1909, \S\S~237 and 240), and G.~H.~Hardy and M.~Riesz (1915) prove what Lindel\"of states there without proof. We have compared our translation with these accounts; they confirm it, and the reviews in the \emph{Jahrbuch \"uber die Fortschritte der Mathematik} helped with our notes. A chapter on the history of the principle in L.~G\aa{}rding, \emph{Some Points of Analysis and Their History} (1997), was not within our reach. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Lindel\"of refers to a formula or a section of the same paper, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows the first printings in the \emph{Journal de math\'ematiques pures et appliqu\'ees}, \emph{Acta mathematica} and the \emph{Bulletin des sciences math\'ematiques}.\par
\noindent The text is an AI transcription of 54 printed pages. Two AI models read each page independently of each other. On 39 pages the two readings were the same, apart from different ways of writing the same print; the 71 differences on the other 15 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of five others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides one difference from the print, in the spacing of a word. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 30 in all, and besides them 2 uncertain places.
\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Lindel\"of, who is clear and unhurried and puts what he wants before the calculation. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, eight words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in one run, made the first reading, Claude Sonnet 5.6 at effort low, in one run, the second. Claude Opus 5.6 at effort medium decided the differences, in one run. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in two runs, read the English beside the original; besides the words changed on purpose these readers had six suggestions, of which five were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in two runs. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from \href{http://www.numdam.org}{Numdam} and the \href{https://archive.org}{Internet Archive}. The text was newly transcribed and typeset from them. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/lindelof-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}